\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns,decorations.pathreplacing}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=green!40!black,urlcolor=blue!55!black]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\hypersetup{pdftitle={Edge-Weighted Online Matching in Random Order: 1-1/e Is Achievable, but Not by Greedy}}

\usepackage{aliascnt}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedthm}[3][plain]{% [style]{env}{Name}
  \theoremstyle{#1}%
  \newaliascnt{#2}{theorem}%
  \newtheorem{#2}[#2]{#3}%
  \aliascntresetthe{#2}%
  \crefname{#2}{#3}{#3s}%
}
\sharedthm{lemma}{Lemma}
\sharedthm{proposition}{Proposition}
\sharedthm{corollary}{Corollary}
\sharedthm{claim}{Claim}
\sharedthm{fact}{Fact}
\sharedthm[definition]{definition}{Definition}
\sharedthm[remark]{remark}{Remark}
\crefname{corollary}{Corollary}{Corollaries}
\numberwithin{equation}{section}

\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\PM}{\mathrm{PM}}                  % posterior matching
\newcommand{\Greedy}{\textnormal{\textsc{Greedy}}}
\newcommand{\Ranking}{\textnormal{\textsc{Ranking}}}
\newcommand{\ind}[1]{\mathbf{1}\!\left[#1\right]}
\newcommand{\pos}[1]{\left(#1\right)^{+}}
\newcommand{\calG}{\mathcal{G}}

\newcommand{\calI}{\mathcal{I}}
\newcommand{\calX}{\mathcal{X}}      % item descriptions
\newcommand{\cH}{\mathcal{H}}        % histories
\newcommand{\sprec}{\prec}            % x \sprec y: x precedes y in the priority order
\newcommand{\Tl}[1]{T^{\ell}_{#1}}    % arrival time of the light item of pair i
\newcommand{\Th}[1]{T^{h}_{#1}}       % arrival time of the heavy item of pair i
\newcommand{\Tz}[1]{T^{z}_{#1}}       % arrival time of the a-item of pair i
\newcommand{\dd}{\mathrm{d}}
\newcommand{\cn}{c_n}                 % 1-(1-1/n)^n
\newcommand{\Ec}{\E^{\circ}}          % the experiment with and without the target
\newcommand{\fp}{f^{+}}
\newcommand{\fm}{f^{-}}
\newcommand{\cs}{\bar s}              % 1-s
\newcommand{\ct}{\bar t}              % 1-t
\newcommand{\kap}{\kappa}             % the constant 3/4
\newcommand{\om}{\omega}              % (r-1)/D_s(r) in Appendix B
\newcommand{\cR}{\mathcal{R}}         % the scalar quantity
\definecolor{unitc}{RGB}{27,103,107}
\definecolor{lightc}{RGB}{201,125,36}
\colorlet{resc}{unitc!42}              % edges of weight 1-eps
\definecolor{partc}{RGB}{94,84,158}       % partners and the items that serve them (Appendix D)
\definecolor{badc}{RGB}{176,58,46}         % blocked / stranded / lost (Appendix D)
\colorlet{wastec}{black!9}
\edef\checkurl{\detokenize{https://kalenpatton.github.io/files/Edge_weighted_matching_random_order/check}}
\newcommand{\checkscript}[1]{\href{\checkurl/\detokenize{#1}}{\texttt{check/\detokenize{#1}}}}
\edef\leanurl{\detokenize{https://kalenpatton.github.io/files/Edge_weighted_matching_random_order/lean}}
\newcommand{\leanfile}[1]{\href{\leanurl/\detokenize{#1}}{\texttt{lean/\detokenize{#1}}}}

\title{\textbf{Edge-Weighted Online Matching in Random Order:\\ $1-1/e$ Is Achievable, but Not by Greedy}}
\author{Kalen Patton}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Online edge-weighted bipartite matching with free disposal (Display Ads) and its generalization, online submodular welfare maximization, are among the most basic online allocation problems.
We study them in the random-order model.
Here the best known algorithm has been \Greedy{}, which is $0.5096$-competitive, and it has been a prominent open question, posed by Korula, Mirrokni, and Zadimoghaddam (2018) and reiterated by Udwani and Wajc (2026), whether \Greedy{} is in fact $(1-1/e)$-competitive, as it is on unweighted graphs.
We give two answers.

\emph{There is a $(1-1/e)$-competitive algorithm.}
We show that for edge-weighted matching in random order, some online algorithm is $(1-1/e)$-competitive.
More generally, this holds for online welfare maximization whenever every valuation is a sum of concave functions of additive loads, a class that contains budget-additive valuations (AdWords without the small-bids assumption), concave returns, and coverage valuations; for this class the ratio $1-1/e$ is best possible by a recent result of Udwani and Wajc.
The algorithm is \emph{posterior matching} against a prior that is supplied by the minimax theorem.
Its analysis reduces to a statement about posterior probabilities that involves no matchings at all, the \emph{hidden-target lemma}: if $n$ objects are revealed in uniformly random order, and each is flagged with the current posterior probability that it is a hidden target, then no flag is raised with probability at most $(1-1/n)^n<1/e$, no matter how the objects are correlated with the target.

\emph{It is not \Greedy.}
We show that random-order \Greedy{} is at most $(1-1/e-10^{-7})$-competitive for edge-weighted matching, for every tie-breaking rule.
The instance is the classical upper-triangular instance with a sparse set of planted two-vertex gadgets and weights in $\{\eps,1-\eps,1\}$; it exploits the fact that with edge weights the state reached by \Greedy{} is not monotone in the set of arrived items.
A more elaborate construction along the same lines brings the ratio of \Greedy{} below $3/5$.
Hence \Greedy{} is strictly suboptimal in the random-order model.
\end{abstract}

\section*{AI Usage}
The results of this paper were found through ChatGPT Astra: An initial hard instance for \Greedy{} was found using ChatGPT, and the author used Claude to subsequently refine the instance for ease of presentation. The positive $1-1/e$ competitive results were found with ChatGPT Astra 6.3.
Claude was used to draft this manuscript and write the scripts that check the calculations in \cref{app:scalar,app:strong}. During this preparation, the author only provided high-level organizational direction and small presentation edits.

\section{Introduction}\label{sec:intro}

Online bipartite matching and its weighted generalizations are among the most thoroughly studied problems in online algorithms, with internet advertising as the canonical application~\cite{KVV90,Meh13,HTW24}.
In the \emph{edge-weighted} problem with \emph{free disposal}, also known as the Display Ads problem~\cite{FKMMP09}, one side of a weighted bipartite graph is known in advance and the vertices of the other side arrive one at a time.
Each arriving online vertex (an \emph{item}) must immediately and irrevocably be assigned to one of the offline vertices (the \emph{buyers}); a buyer may receive several items, but only the heaviest edge assigned to it counts.
This is the special case of \emph{online submodular welfare maximization} (online SWM), in which the buyers have arbitrary monotone submodular valuations over the items~\cite{LLN06,KPV13}, where every valuation is unit-demand.

The most natural algorithm for these problems is \Greedy: assign each arriving item to the buyer whose value increases the most.
Under adversarial arrivals \Greedy{} is $1/2$-competitive~\cite{FNW78,LLN06}, and for online SWM no algorithm does better, neither in polynomial time~\cite{KPV13} nor, as was shown very recently, with unbounded computation~\cite{UW26}.
A standard way to move beyond worst-case arrival sequences is the \emph{random-order model}: the instance is still chosen adversarially, but the items arrive in a uniformly random order.

For unweighted graphs the performance of \Greedy{} in this model is completely understood.
With a fixed tie-breaking order over the buyers, random-order \Greedy{} is the \Ranking{} algorithm of Karp, Vazirani, and Vazirani~\cite{KVV90} with the roles of the two sides exchanged, and is therefore exactly $(1-1/e)$-competitive~\cite{KVV90,GM08}.
Goel and Mehta~\cite{GM08} extended the $1-1/e$ guarantee to budgeted allocation with small bids, and a standard argument extends it to weights on the offline vertices.
For edge weights, and for online SWM in general, the picture has been far less clear.
Korula, Mirrokni, and Zadimoghaddam~\cite{KMZ18} showed that random-order \Greedy{} is $0.5052$-competitive for online SWM, the first guarantee above $1/2$ for these problems without large-capacity assumptions, and Buchbinder, Feldman, Filmus, and Garg~\cite{BFFG20} later gave a simpler analysis with the slightly better constant $0.5096$.
To our knowledge, this has remained the best guarantee of any algorithm, for online SWM and for edge-weighted matching alike.
No upper bound below $1-1/e$ was known for \Greedy{}, and Korula et al.\ explicitly asked for the truth~\cite[Section~5]{KMZ18}:
\begin{quote}
\emph{``A natural question is whether the Greedy algorithm does in fact achieve a ratio of $1-1/e$ in the random order model.
A hardness result showing that this ratio is impossible would be extremely interesting, yielding one of the first provable separations between the random order and i.i.d.\ models.''}
\end{quote}
The question has recently gained further weight.
Udwani and Wajc~\cite{UW26} proved that no online algorithm for SWM is better than $(1-1/e)$-competitive even under i.i.d.\ arrivals, and hence also in the random-order model.
A positive answer to the question of Korula et al.\ would therefore have established that \Greedy{} is optimal in the random-order model as well.
Udwani and Wajc call this ``a tantalizing open question'', as the random-order model is the only classical arrival model whose optimal competitive ratio remains open.

In this paper we give two answers.
The ratio $1-1/e$ \emph{can} be achieved in the random-order model, for edge-weighted matching and for a large class of submodular valuations.
But it is \emph{not} achieved by \Greedy{}, already for edge-weighted matching.

\subsection{Our results}\label{sec:results}

\paragraph{A $(1-1/e)$-competitive algorithm.}
Our first result concerns edge-weighted matching.

\begin{theorem}[Edge-weighted matching]\label{thm:match}
For online edge-weighted bipartite matching with free disposal in the random-order model, there is a randomized online algorithm that is $(1-1/e)$-competitive.
More precisely, on every instance with $n$ items it obtains, in expectation, at least a $1-(1-1/n)^n$ fraction of the optimum.
\end{theorem}

The same holds for a class of valuations that contains several of the allocation problems studied in the online matching literature.

\begin{theorem}[Concave functions of additive loads]\label{thm:welfare}
Consider online welfare maximization in the random-order model in which the valuation of every buyer $i$ has the form
\[
  v_i(S)\;=\;\sum_{\ell\in L_i}c_\ell\Bigl(\sum_{j\in S}a_{\ell j}\Bigr),
\]
where the functions $c_\ell$ are nondecreasing and concave with $c_\ell(0)=0$ and are known in advance, and the loads $a_{\ell j}\ge0$ of item $j$ are revealed when it arrives.
There is a randomized online algorithm that is $(1-1/e)$-competitive; on instances with $n$ items its ratio is at least $1-(1-1/n)^n$.
\end{theorem}

The class of \cref{thm:welfare} is defined formally in \cref{sec:welfare}.
It contains budget-additive valuations, that is, the AdWords problem~\cite{MSVV07} \emph{without} the assumption that bids are small compared with budgets; online matching with concave returns~\cite{DJ12}; and weighted coverage valuations.
Edge-weighted matching is the limiting case in which the sum over the components $\ell$ is an integral, and edge-weighted matching with capacities, the original formulation of Display Ads~\cite{FKMMP09}, is covered in the same way (\cref{rem:scope}).

For all of these problems, the best previously known guarantee in the random-order model was, to our knowledge, the $0.5096$ of \Greedy{}~\cite{BFFG20}, except under large-capacity assumptions.
For comparison, with adversarial arrivals the best known ratios are $0.5563$ for edge-weighted matching~\cite{FHTZ22,HPYZ26} and $0.5016$ for AdWords with general bids~\cite{HZZ20}, and $1/2$ is optimal for online SWM~\cite{KPV13,UW26}.
\Cref{thm:welfare} is tight: the hard instances of Udwani and Wajc~\cite{UW26} for i.i.d.\ arrivals have coverage valuations, so no algorithm is better than $(1-1/e)$-competitive for the class of \cref{thm:welfare} in the random-order model (\cref{rem:tight-welfare}).
For this class, the optimal competitive ratio in the random-order model is therefore exactly $1-1/e$, the same as in the i.i.d.\ model.
For edge-weighted matching we do not know whether $1-1/e$ is optimal; for unweighted matching in random order, \Ranking{} is $0.696$-competitive~\cite{MY11}.

Two caveats apply to \cref{thm:match,thm:welfare}.
First, the algorithm is not explicit.
It is obtained from the minimax theorem, and we make no claim about its running time; like the impossibility results of~\cite{UW26}, our positive results are information-theoretic.
Second, the algorithm uses the number $n$ of items, which is a standard assumption in the random-order model.

\paragraph{It is not \Greedy.}
Our second set of results shows that the algorithm in \cref{thm:match} cannot be \Greedy{}, which answers the question of Korula et al.\ in the negative.

\begin{theorem}[\Greedy{} is not $(1-1/e)$-competitive]\label{thm:greedy}
In the random-order model, \Greedy{} is at most $(1-1/e-10^{-7})$-competitive for online edge-weighted bipartite matching with free disposal, no matter how it breaks ties.
\end{theorem}

The instances behind \cref{thm:greedy} are small modifications of the classical upper-triangular instance, which is the tight example for the unweighted problem~\cite{KVV90}.
We introduce a tiny constant fraction of defects into a large triangular instance, and all edge weights lie in $\{\eps,1-\eps,1\}$ for an arbitrarily small $\eps>0$.
The instance is nearly unweighted in a strong sense: the weights depend only on the buyer except on a few edges of negligible weight, two for every $10{,}000$ vertices on either side, and without these edges \Greedy{} is $(1-1/e)$-competitive on the instance.
The light edges contribute virtually nothing to the objective; their only effect is to change which of two otherwise equally attractive buyers a later item of weight about $1$ prefers.
This instance is simple enough to be analyzed completely in a few pages.
A more elaborate construction along the same lines gives a much larger gap.

\begin{theorem}[Below $3/5$]\label{thm:greedy-strong}
In the random-order model, the competitive ratio of \Greedy{} for online edge-weighted bipartite matching with free disposal is at most $0.5998$, no matter how it breaks ties.
\end{theorem}

For \cref{thm:greedy} we give a complete proof.
For \cref{thm:greedy-strong} we describe the construction and derive the ratio of \Greedy{} in the limit of large instances; the argument that finite instances attain this limit follows the same principles as the proof of \cref{thm:greedy} but is considerably longer, and in this version of the paper it is only outlined (\cref{app:strong}).

Since edge-weighted matching with free disposal is online SWM with unit-demand valuations, both theorems apply to \Greedy{} for online SWM.
We briefly comment on what they imply.

\emph{\Greedy{} is suboptimal.}
Together with \cref{thm:match}, \cref{thm:greedy,thm:greedy-strong} show that \Greedy{} is not an optimal algorithm for edge-weighted matching in the random-order model: its competitive ratio lies in $[0.5096,\,0.5998]$, whereas the optimal ratio is at least $1-1/e\approx0.632$.

\emph{Random order versus i.i.d.}
Kapralov, Post, and Vondr\'ak~\cite{KPV13} showed that \Greedy{} is $(1-1/e)$-competitive for online SWM when the items are drawn i.i.d.\ from an unknown distribution.
\Greedy{} is therefore strictly worse in the random-order model than in the i.i.d.\ model, which is the separation anticipated in the quote above.
\Cref{thm:welfare} shows that this is a separation for \Greedy{}, and not necessarily one for the models: for the class of \cref{thm:welfare}, the optimal competitive ratio is $1-1/e$ in the random-order model as well as in the i.i.d.\ model.
Whether the two models can be separated, in terms of the optimal ratio, for general submodular valuations remains open~\cite{UW26}.

\subsection{Techniques}\label{sec:techniques}

\paragraph{Priors and posterior matching.}
By the minimax theorem, in the form of Yao's principle~\cite{Yao77}, it suffices to design, for every probability distribution $\mu$ over instances, an algorithm that knows $\mu$ and is $(1-1/e)$-competitive in expectation when the instance is drawn from $\mu$ and presented in an independent uniformly random order (\cref{lem:minimax}).
This reduction is the starting point of the recent framework of Kesselheim, Molinaro, Patton, and Singla~\cite{KMPS26}, who use it to design online algorithms for a range of problems with adversarial arrivals.
They also propose a general recipe for the Bayesian problem, \emph{posterior matching}: imitate the hindsight-optimal solution as closely as the available information permits.
In our setting this is the following algorithm.
\begin{quote}
\emph{When an item arrives, draw an instance from the posterior distribution of $\mu$ given everything that has been seen so far, and assign the item to the buyer that receives it in an optimal allocation of the sampled instance.}
\end{quote}
The algorithm never looks at its own earlier decisions, and the samples of different steps are independent.
In this respect it is the opposite of \Greedy{}: it ignores the current state of the buyers entirely, and relies on the prior instead.

\paragraph{The hidden-target lemma.}
The analysis of posterior matching in the random-order model rests on the following statement about Bayesian updating, in which no matching appears.
It is the main technical contribution behind \cref{thm:match,thm:welfare}.

\begin{lemma}[Hidden target]\label{lem:hidden}
Let $X_1,\dots,X_n$ and $T\in[n]$ be random variables with finitely many values and an arbitrary joint law: object $j$ carries the data $X_j$, and $T$ is the \emph{target}.
The objects are revealed in the order $\pi_1,\dots,\pi_n$ of a uniformly random permutation that is independent of $(X,T)$; at step $k$ the observer learns the name $\pi_k$ and the data $X_{\pi_k}$.
Let
\[
  p_k\;:=\;\Pr\bigl[\,T=\pi_k\;\big|\;\pi_1,X_{\pi_1},\dots,\pi_k,X_{\pi_k}\bigr]
\]
be the posterior probability, at step $k$, that the object just revealed is the target.
Then
\[
  \E\prod_{k=1}^{n}(1-p_k)\;\le\;\Bigl(1-\frac1n\Bigr)^{\!n}\;<\;\frac1e .
\]
\end{lemma}

Picture an observer who flags each object at the moment it is revealed, with probability $p_k$ and with independent coins.
A flag is a guess that the object is the target, made with exactly the right probability.
One flag is raised on average, since $\E\sum_kp_k=\sum_k\Pr[T=\pi_k]=1$, and $\E\prod_k(1-p_k)$ is the probability that none is raised.
The lemma says that this probability is largest when the data are uninformative, in which case $p_k=1/n$ for all $k$.
If $\sum_kp_k$ were equal to $1$ on every sample path, the bound $1/e$ would follow from $1-x\le e^{-x}$.
But the $p_k$ are posteriors computed at different times, and only the expectation of their sum is~$1$.
For a random sum Jensen's inequality points the wrong way, $\E\,e^{-\sum_kp_k}\ge1/e$, so the lemma cannot be a convexity argument: what the fluctuation of $\sum_kp_k$ costs has to be paid for by the slack in $1-x\le e^{-x}$.

Informative data can help the observer: if $X_j$ reveals whether $j$ is the target, the product is~$0$.
The content of the lemma is that correlations can never hurt, however intricate they are.
For example, name the objects $0,\dots,n-1$, let the $X_j$ be independent uniform residues modulo $n$, and let $T=\sum_jX_j\bmod n$.
Every proper prefix is useless, so $p_k=1/n$ for $k<n$, while the last step identifies the target, and the expectation is again $(1-1/n)^n$: learning the target late does not help the adversary.
The random order is essential.
If the objects are revealed in a fixed order, the adversary can arrange that the observer learns, with every object, whether the target has already been passed, and then no flag is raised with probability close to $\tfrac12$ (see \cref{sec:warmup}).

\paragraph{From the lemma to matching.}
Consider unweighted matching, fix a prior $\mu$ and a buyer $i$, and let the target be the item to which a fixed maximum matching of the instance matches $i$.
Posterior matching proposes the $k$-th item to $i$ with probability exactly $p_k$, the posterior probability that this item is the target of $i$, and it does so independently over the steps once the instance and the order are fixed.
The buyer is matched unless no step proposes to it, which by the lemma has probability at most $1/e$.
So every buyer that the optimum matches is matched with probability at least $1-1/e$, up to the minor point that the target may not exist.
This is the entire analysis for the unweighted problem (\cref{sec:warmup}), and it is quite different from the known analyses of \Ranking{} and \Greedy{}, which follow one random run of the algorithm and rely on monotonicity properties that are specific to matching without edge weights.
Here the only property of the problem that is used is that the optimum designates, for every buyer, a \emph{witness}: one item whose assignment to the buyer secures the buyer's value.

This is why the argument extends.
With edge weights and free disposal, there is one witness for every buyer $i$ and every threshold $\theta$, namely the item that the optimum assigns to $i$ if its weight is at least $\theta$, and integrating over $\theta$ gives \cref{thm:match}.
For a concave function of an additive load there is no single witness, and we use a \emph{fractional} target instead: a random item of the optimal bundle, drawn with probabilities proportional to the loads.
The algorithm does not know these probabilities, but the load of an item is visible when it arrives, and this suffices to compare the algorithm with the flags of the lemma (\cref{sec:welfare}).

\paragraph{Proving the lemma.}
We do not know a short proof of \cref{lem:hidden}; the proof in \cref{sec:lemma} is elementary but technical.
It has been checked in the proof assistant Lean (\cref{sec:formal}).
For a set $S$ of objects, let $f(S)$ be the probability that no flag is raised when the objects of $S$ are revealed in random order, normalized by $(1-1/n)^{|S|}$; this is a function of the data of $S$.
The lemma states that the average of $f$ over all $n$ objects is at most $1$.
A first-step analysis expresses the slack as $\sum_kH_k$, where $H_k$ is the amount by which the absence of the target from a random set of $k$ objects raises the expectation of $f$.
It is tempting to prove that each $H_k$ is nonnegative, since an observer facing objects none of which is the target should raise fewer flags, but the observer does not know that the target is absent, and we do not know whether $H_k\ge0$ holds for every $k$.
Instead, a second identity rewrites the sum as a weighted sum, over the levels $k$, of the expectation of $(\tfrac kn-q)\cdot Y$, where $q$ is the posterior probability that the target is among the $k$ objects revealed and $Y$ measures how much $f$ changes when single objects are deleted.
This expectation is that of a square, and hence nonnegative, if deleting an object never changes $f$.
In general it can be negative, and we compensate with a potential function of the \emph{deletion ratio of the target}, the factor by which $f$ changes when the target is deleted from the set.
The potential vanishes at both ends, its increments are controlled by convexity, and what remains is an explicit inequality in four real variables, which is proved by calculus in \cref{app:scalar}.

\paragraph{Why \Greedy{} fails.}
The proofs that \Greedy{} is $(1-1/e)$-competitive without edge weights rely on \emph{monotonicity}: adding an item to the input never lowers the final value of a buyer.
With edge weights and free disposal this is false.
Our basic gadget has two buyers $a,b$, a heavy item $h$ of weight $1$ on both, and a light item $\ell$ of weight $\eps$ on both.
If $h$ arrives before $\ell$, then $h$ fills $a$ and $\ell$ marks $b$, and a buyer at level $\eps$ is slightly less attractive to all later items than an empty buyer.
If these later items have an alternative that is as good, $b$ is \emph{stranded} at level $\eps$ forever, although its optimal partner $h$ was spent on a buyer that later items would have filled anyway.
To turn this local anomaly into a loss against $1-1/e$, we plant a sparse set of such pairs into the upper-triangular instance, which supplies everything the gadget needs: items that leave the pairs alone until a fixed time and fill them afterwards, an alternative for these items, and a precise account of what an item is worth to the triangle at each point in time (\cref{sec:greedy}).
In the limit of large instances the loss of \Greedy{} against $(1-1/e)\cdot\OPT$ is an explicit positive constant per pair.
The analysis only needs a law of large numbers for the triangle that tolerates the history-dependent interference of the pairs, which we obtain from an elementary counting argument.
The instances behind \cref{thm:greedy-strong} replace the single light item by a gadget that strands $b$ whenever $h$ arrives early, and plant about one pair for every two buyers of the triangle (\cref{sec:below}).

\subsection{Further related work}\label{sec:related}

\paragraph{Adversarial arrivals.}
For unweighted and vertex-weighted online bipartite matching the optimal competitive ratio is $1-1/e$~\cite{KVV90,AGKM11}.
For edge-weighted matching, free disposal is necessary for any constant ratio, and $1-1/e$ is achievable under a large-capacity assumption~\cite{FKMMP09}; the same holds for budgeted allocation with small bids~\cite{MSVV07} and for concave returns~\cite{DJ12}.
Without such assumptions, beating the $1/2$ of \Greedy{} for edge-weighted matching was a long-standing open problem resolved by Fahrbach, Huang, Tao, and Zadimoghaddam~\cite{FHTZ22} via online correlated selection.
The ratio was subsequently improved to $0.5368$~\cite{SA21,GHHNYZ22,BC22} and, in two recent concurrent works, to $0.556195$ by Farhadi and Hajiaghayi~\cite{FH26} and to $0.556297$ by Huang, Patton, Yang, and Zhao~\cite{HPYZ26}.
For online SWM, in contrast, $1/2$ is optimal~\cite{KPV13,UW26}, although suitable fractional relaxations admit $(1-1/e)$-competitive algorithms~\cite{HJPSZ24,Pat26}.

\paragraph{Random-order and stochastic arrivals.}
For unweighted matching in random order, \Ranking{} is $0.696$-competitive~\cite{KMT11,MY11}, and no algorithm is better than $0.823$-competitive~\cite{MOS12}.
For vertex weights, a generalization of \Ranking{} is $0.662$-competitive~\cite{HTWZ19,JW21}.
Without free disposal, the optimal competitive ratio for edge-weighted matching in random order is $1/e$~\cite{KRTV13}.
Under large-capacity assumptions, $(1-\eps)$-competitive algorithms are known for a wide range of random-order allocation problems~\cite{DH09,FHKMS10,AWY14,KTRV14}.
For online SWM with i.i.d.\ arrivals, \Greedy{} is $(1-1/e)$-competitive~\cite{KPV13} and this is optimal~\cite{KPV13,UW26}; for matching problems with i.i.d.\ arrivals, ratios above $1-1/e$ are possible, starting with~\cite{FMMM09}.

\paragraph{\Greedy{} in random order.}
Besides~\cite{KMZ18,BFFG20}, Dobzinski and Mor~\cite{DM15} analyze random-order \Greedy{} for combinatorial auctions with vertex-cover valuations.
Korula et al.\ also proposed, in the conference version of~\cite{KMZ18}, a conjectured inequality that would have implied a competitive ratio of $0.567$ for \Greedy; this inequality was recently refuted~\cite{WCA26} (see also~\cite[Footnote~2]{UW26}).
That refutation concerns a proof strategy and gives no upper bound on the competitive ratio of \Greedy.
Buchbinder et al.~\cite{BFFG20} showed that \Greedy{} is at most $19/33<0.576$-competitive for the more general problem of maximizing a monotone submodular function over a partition matroid whose parts arrive in random order, but they left the question open for SWM itself.
The valuations in our hard instances are unit-demand, and they also belong to the class of second-order supermodular valuations, for which~\cite{KMZ18} prove the slightly better lower bound $0.5104$.

\paragraph{The triangular instance.}
The upper-triangular instance is the classical tight example for \Ranking{} and for random-order \Greedy{}~\cite{KVV90}, and Feige~\cite{Fei19} determined the expected size of the matching that \Ranking{} finds on it up to an additive error of $O(1/n!)$.
Processes of this kind are usually analyzed through their fluid limits~\cite{Kur70,Wor95}.
We need such a limit for a triangle that is perturbed by the planted pairs in a history-dependent way, and obtain it from an elementary counting lemma.

\subsection{Open problems}\label{sec:open}

\emph{An explicit algorithm.}
The algorithm of \cref{thm:match,thm:welfare} is posterior matching against a prior that exists by the minimax theorem.
Is there an explicit, and efficient, $(1-1/e)$-competitive algorithm for edge-weighted matching in random order?
Our hard instances fool \Greedy{} because it resolves negligible differences in marginal gain in a consistent and therefore exploitable way; whether a suitably randomized or smoothed variant of \Greedy{} achieves $1-1/e$ is open.

\emph{General submodular valuations.}
By~\cite{BFFG20,UW26}, the optimal competitive ratio for online SWM in the random-order model lies in $[0.5096,\,1-1/e]$, and \cref{thm:welfare} closes the gap for sums of concave functions of additive loads.
Matroid rank valuations are a natural next case.

\emph{Beyond $1-1/e$ for matching.}
For unweighted and vertex-weighted matching, random order admits ratios above $1-1/e$~\cite{MY11,HTWZ19}.
For edge-weighted matching in random order, the optimal ratio now lies between $1-1/e$ and $0.823$.

\emph{The hidden-target lemma.}
It would be very interesting to find a conceptual proof of \cref{lem:hidden}, and to decide whether the stronger statement $H_k\ge0$ for all $k$ holds (\cref{rem:equality}).

\subsection{Machine-checked proofs}\label{sec:formal}

Two parts of this paper consist of long calculations that are hard to check by hand.
We have formalized them in the proof assistant Lean~4~\cite{MU21}, on top of the library Mathlib~\cite{Mathlib20}; the formalization accompanies the paper, see \leanfile{README.md}.

\emph{The hidden-target lemma.}
\Cref{lem:hidden} is formalized in full, that is, \cref{sec:lemma} together with \cref{app:scalar}.
In the formal statement, the joint law of $(X,T)$ is an arbitrary nonnegative function of total mass~$1$ on the pairs that consist of a data vector with entries in a finite set and of a target in $[n]$, and $\E\prod_k(1-p_k)$ is a finite sum over these pairs and over the $n!$ orders.

\emph{The profile behind \cref{thm:greedy-strong}.}
For the explicit profile $\mu^*$ of \cref{sec:d-profile} we have formalized parts~\ref{it:d-a} and~\ref{it:d-c} of \cref{prop:d-profile}, and in particular the bounds $0.599764<R(\mu^*)<0.599765$, where $x(1)$ is given by the formula of \cref{lem:d-perpair}.
We have not formalized \cref{lem:d-perpair}, part~\ref{it:d-b} of \cref{prop:d-profile}, or the passage to finite instances (\cref{thm:d-real}), which this version of the paper only outlines.
So the formalization certifies the constant of \cref{thm:greedy-strong}, as a statement about explicit integrals, and not the theorem itself.

The formal statements are six theorems, listed in the file \leanfile{Challenge.lean}.
Together with two short files of definitions, this file is all that a reader has to inspect: the proofs are checked by the kernel of Lean, and they depend on no axioms other than the three standard axioms of Lean with classical logic.

\subsection{Organization}

\Cref{sec:prelim} contains definitions and the reduction to priors.
\Cref{sec:warmup} presents the approach for unweighted matching, assuming the hidden-target lemma, and \cref{sec:welfare} extends it to edge weights and to concave functions of additive loads, which proves \cref{thm:match,thm:welfare}.
\Cref{sec:lemma} proves the hidden-target lemma, up to a scalar inequality whose proof is in \cref{app:scalar}.
\Cref{sec:greedy} presents the hard instance for \Greedy{} and derives \cref{thm:greedy} from a statement about the limit of large instances, which is proved in \cref{app:greedy}; \cref{app:strong} is devoted to \cref{thm:greedy-strong}.
\Cref{app:minimax} contains the proof of the reduction to priors.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Online welfare maximization.}
There are a finite set $I$ of \emph{buyers} and $n$ \emph{items}; both $I$ and $n$ are known in advance.
Buyer $i$ has a monotone valuation $v_i\colon2^{[n]}\to\R_{\ge0}$ with $v_i(\emptyset)=0$.
The items arrive one at a time.
When an item arrives, its \emph{description} is revealed, and the item must immediately and irrevocably be assigned to one buyer, or be discarded.
What the description consists of depends on the problem and is specified in each case; the descriptions of all $n$ items determine the valuations.
If buyer $i$ ends up with the set $S_i$ of items, the \emph{welfare} is $\sum_{i\in I}v_i(S_i)$.
We write $\ALG$ for the welfare of an online algorithm and $\OPT$ for the maximum welfare of a partition of the items among the buyers.

In \emph{online edge-weighted bipartite matching with free disposal}, the description of item $j$ is its vector of weights $(w_{ij})_{i\in I}$, with $w_{ij}\ge0$ and $w_{ij}=0$ standing for a missing edge, and $v_i(S)=\max_{j\in S}w_{ij}$.
Thus a buyer may receive several items but collects only the heaviest of its edges, and $\OPT$ is the weight of a maximum-weight matching.
The \emph{unweighted} problem is the special case $w_{ij}\in\{0,1\}$.
The second class of valuations that we study is introduced in \cref{sec:welfare}.

\paragraph{Random order.}
In the random-order model the instance is fixed by an adversary, and the items arrive in a uniformly random order.
An online algorithm is \emph{$c$-competitive} if $\E[\ALG]\ge c\cdot\OPT$ on every instance, where the expectation is over the arrival order and the internal randomness of the algorithm.
The \emph{competitive ratio} of an algorithm is the largest such $c$.

It is convenient to let the items carry the names $1,\dots,n$, which are revealed on arrival.
An instance is then a vector $x=(x_1,\dots,x_n)\in\calX^n$, where $x_j$ is the description of item $j$ and $\calX$ is the set of possible descriptions, and the arrival order is a uniformly random permutation $\pi=(\pi_1,\dots,\pi_n)$ of $[n]$: at step $k$ the algorithm sees the name $\pi_k$ and the description $x_{\pi_k}$.
We write
\[
  \cH_k\;:=\;\bigl(\pi_1,x_{\pi_1},\dots,\pi_k,x_{\pi_k}\bigr)
\]
for the \emph{history} at step $k$.
Nothing is lost by the names: an algorithm for named items can be run on unnamed ones by handing out the names in a uniformly random order of its own.
This amounts to running it on a uniformly random naming of the instance, with an arrival order that is uniform and independent of the naming, and the guarantee holds for every naming.

\paragraph{From priors to the worst case.}
Our algorithms are designed against a known distribution over instances.
The following consequence of the minimax theorem then removes the distribution; this is the ``hard'' direction of Yao's principle~\cite{Yao77}.
The same reduction, for general online problems and with a correlated prior over arrival sequences, is the starting point of the framework of Kesselheim, Molinaro, Patton, and Singla~\cite{KMPS26}.
For completeness we give a self-contained proof for our setting in \cref{app:minimax}.

\begin{lemma}[Priors suffice]\label{lem:minimax}
Fix the buyers $I$, the number of items $n$, the set $\calX$ of item descriptions, and $c\in[0,1]$.
Suppose that for every probability distribution $\mu$ on $\calX^n$ with finite support there is an online algorithm $\ALG_\mu$ such that
\[
  \E_{x\sim\mu}\bigl[\ALG_\mu(x)\bigr]\;\ge\;c\cdot\E_{x\sim\mu}\bigl[\OPT(x)\bigr],
\]
where the left-hand side is also in expectation over the random order and the randomness of the algorithm.
Then there is a randomized online algorithm that is $c$-competitive.
\end{lemma}

The algorithm provided by \cref{lem:minimax} is not explicit, and we make no claim about its running time.
All our positive results are of this information-theoretic kind.

\paragraph{The greedy algorithm.}
\Greedy{} assigns every arriving item to a buyer whose value increases the most.
For edge-weighted matching, it maintains for every buyer $i$ its current value, which we call the \emph{level} of $i$ and which is initially $0$; the \emph{marginal gain} of an arriving item $j$ at a buyer $i$ of level $\lambda_i$ is $\pos{w_{ij}-\lambda_i}$.
If the largest marginal gain is positive, \Greedy{} assigns $j$ to a buyer attaining it, whose level becomes $w_{ij}$; otherwise $j$ is discarded.
This specifies \Greedy{} up to the choice among several buyers attaining the largest positive marginal gain.
Under \emph{priority tie-breaking}, a linear order $\sprec$ on the buyers is fixed in advance and \Greedy{} chooses the $\sprec$-first such buyer.

\paragraph{Notation.}
Throughout the paper,
\[
  \gamma:=1-\frac1e\qquad\text{and}\qquad \cn:=1-\Bigl(1-\frac1n\Bigr)^{\!n}\;>\;\gamma .
\]
We write $x^+:=\max\{x,0\}$ and $[n]:=\{1,\dots,n\}$.

\section{Warm-Up: Unweighted Matching}\label{sec:warmup}

We first show how the three ingredients of our approach, namely the minimax theorem, posterior matching, and the hidden-target lemma, give a $(1-1/e)$-competitive algorithm for \emph{unweighted} online bipartite matching in random order.
The result itself is classical: random-order \Greedy{} is $(1-1/e)$-competitive on unweighted graphs~\cite{KVV90,GM08}, and \Ranking{} does even better~\cite{KMT11,MY11}.
The point of this section is the method, which does not rely on any monotonicity property of the algorithm and will carry over to edge weights and beyond with only notational changes.

In the unweighted problem an instance is a bipartite graph $G$ between the buyers $I$ and the items $[n]$, the description of item $j$ is its neighborhood $N(j)\subseteq I$, and an arriving item may be matched to a neighbor that is still unmatched.
The objective is the number of matched buyers, and $\OPT(G)$ is the size of a maximum matching.

\subsection{Posterior matching}\label{sec:pm}

By \cref{lem:minimax} we may assume that the graph is drawn from a known distribution $\mu$, and that the arrival order $\pi$ is uniformly random and independent of it.
Fix, for every graph $G$, a maximum matching $M^\star(G)$.
An online algorithm cannot follow $M^\star(G)$, because it does not know $G$.
Posterior matching follows it as closely as its information permits: every decision of the optimum is imitated with exactly the probability that the optimum makes it, given what has been seen.

\begin{center}
\fbox{\begin{minipage}{0.93\linewidth}
\textbf{Algorithm $\PM_\mu$ (posterior matching, unweighted).}
When the $k$-th item $\pi_k$ arrives, and the history is $\cH_k$, let
\[
  p_k^i\;:=\;\Pr_{G\sim\mu}\bigl[\,(i,\pi_k)\in M^\star(G)\;\big|\;\cH_k\,\bigr]\qquad\text{for every buyer }i\in I.
\]
Choose at most one buyer, namely buyer $i$ with probability $p_k^i$, using fresh randomness, and \emph{propose} $\pi_k$ to it.
If this buyer is unmatched, match $\pi_k$ to it; otherwise leave $\pi_k$ unmatched.
\end{minipage}}
\end{center}

\noindent
The probabilities $p_k^i$, $i\in I$, sum to at most $1$ because $M^\star(G)$ is a matching, and $p^i_k>0$ only if $i\in N(\pi_k)$, because the conditional distribution is supported on graphs that agree with what has been seen.
An equivalent description is: draw a graph $G'$ from $\mu$ conditioned on $\cH_k$, and propose $\pi_k$ to its partner in $M^\star(G')$.
Note that the proposal at step $k$ ignores all earlier proposals.
In particular, given the graph and the arrival order, the proposals of different steps are independent.

\subsection{A target that may not exist}\label{sec:optional}

In the hidden-target lemma (\cref{lem:hidden}), exactly one of the $n$ objects is the target.
In the application the target of a buyer will be the item that the optimum assigns to it, and a buyer may be unmatched in the optimum.
The following variant covers this.

\begin{corollary}[Optional target]\label{cor:optional}
Let $X_1,\dots,X_n$ be random variables with finitely many values, and let $T\in[n]\cup\{\bot\}$ be a random variable with an arbitrary joint law with them, where $T=\bot$ means that there is no target.
Let $\pi$ be a uniformly random permutation of $[n]$ that is independent of $(X,T)$, and let
\[
  p_k\;:=\;\Pr\bigl[\,T=\pi_k\;\big|\;\pi_1,X_{\pi_1},\dots,\pi_k,X_{\pi_k}\bigr] .
\]
Then
\[
  1-\E\prod_{k=1}^n(1-p_k)\;\ge\;\cn\cdot\Pr[T\ne\bot].
\]
\end{corollary}

\begin{proof}
Let $A:=\{T\ne\bot\}$, and assume $\Pr[A]>0$.
On $A$, let $J$ be the step at which the target arrives, so that $\{T=\pi_k\}=A\cap\{J=k\}$.
Write $\cH_k$ for what has been observed through step $k$, and expand
$1-\prod_k(1-p_k)=\sum_kp_k\prod_{s<k}(1-p_s)$.
The product $\prod_{s<k}(1-p_s)$ is a function of $\cH_k$, and $p_k$ is the conditional probability of $A\cap\{J=k\}$ given $\cH_k$.
Taking expectations term by term,
\begin{equation}\label{eq:first-hit}
  1-\E\prod_{k=1}^n(1-p_k)\;=\;\E\Bigl[\mathbf 1_A\prod_{s<J}(1-p_s)\Bigr].
\end{equation}
In words: if every object is flagged with probability $p_k$, some flag is raised exactly as often as the target exists and arrives before any flag has been raised.

Now let $p_k^\star:=\Pr[T=\pi_k\mid\cH_k,A]$.
Then $p_k=\Pr[A\mid\cH_k]\cdot p_k^\star\le p_k^\star$, so the right-hand side of~\eqref{eq:first-hit} is at least $\Pr[A]\cdot\E\bigl[\prod_{s<J}(1-p^\star_s)\,\big|\,A\bigr]$.
Conditioned on $A$, the target exists with certainty, the permutation $\pi$ is still uniform and independent of $(X,T)$, and the $p^\star_k$ are the posterior probabilities of \cref{lem:hidden}.
Applying~\eqref{eq:first-hit} in this conditional world, and then the lemma,
\[
  \E\Bigl[\prod_{s<J}(1-p^\star_s)\,\Big|\,A\Bigr]\;=\;1-\E\Bigl[\prod_{k=1}^n(1-p^\star_k)\,\Big|\,A\Bigr]\;\ge\;1-\Bigl(1-\frac1n\Bigr)^{\!n}.\qedhere
\]
\end{proof}

\subsection{Analysis}\label{sec:warmup-analysis}

\begin{proposition}\label{prop:warmup}
Let $\mu$ be a distribution over graphs with buyers $I$ and $n$ items.
If $G\sim\mu$ and the arrival order is uniformly random and independent of $G$, then
\[
  \E\bigl[\PM_\mu(G)\bigr]\;\ge\;\cn\cdot\E\bigl[\OPT(G)\bigr].
\]
\end{proposition}

\begin{proof}
Fix a buyer $i$.
Let $T\in[n]\cup\{\bot\}$ be the item to which $M^\star(G)$ matches $i$, with $T=\bot$ if $i$ is unmatched in $M^\star(G)$.
Then $T$ is a function of $G$, and the probability with which step $k$ proposes to $i$ is
\[
  p^i_k\;=\;\Pr\bigl[\,T=\pi_k\;\big|\;\cH_k\,\bigr] ,
\]
the posterior probability that the item that has just arrived is the target of buyer $i$.
We are in the setting of \cref{cor:optional}: the objects are the items, the data of item $j$ is its neighborhood $N(j)$, and the target is $T$.

Buyer $i$ is matched by the algorithm if and only if at least one step proposes to it: the first proposal to $i$ finds it unmatched and is carried out.
Given $G$ and $\pi$, the proposals of different steps are independent, so $i$ receives no proposal with probability $\prod_k(1-p^i_k)$.
Therefore, by \cref{cor:optional},
\[
  \Pr\bigl[i\text{ is matched by }\PM_\mu\bigr]\;=\;1-\E\prod_{k=1}^n\bigl(1-p^i_k\bigr)\;\ge\;\cn\cdot\Pr[T\ne\bot]\;=\;\cn\cdot\Pr\bigl[i\text{ is matched by }M^\star(G)\bigr].
\]
Summing over all buyers proves the claim.
\end{proof}

Since $\cn>1-1/e$, \cref{prop:warmup,lem:minimax} give a randomized online algorithm for unweighted bipartite matching that is $(1-1/e)$-competitive in the random-order model.

\paragraph{What the argument uses.}
It is instructive to see where each ingredient enters.
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item \emph{A witness.}
For every buyer the optimum designates at most one item, the target, whose assignment to the buyer secures the buyer's value.
This is the only property of matchings that was used.
\item \emph{Posterior matching} assigns the arriving item to the buyer with exactly the posterior probability that it is the buyer's target.
A proposal need not be the true target; it suffices that the item \emph{could} be the target, in the sense that it is the target in a graph that is consistent with what has been seen.
This is why posterior probabilities appear, and it is the reason why the algorithm succeeds without knowing where the true target is.
\item \emph{Independence across steps.}
Because every step resamples, the buyer fails to be matched with probability exactly $\E\prod_k(1-p_k^i)$, and no correlation between the steps has to be controlled.
The algorithm makes no attempt to react to its own earlier decisions.
\item \emph{Random order} is used only inside the hidden-target lemma.
For a fixed order the lemma fails, and the expectation of $\prod_k(1-p_k)$ can be close to $\tfrac12$.\footnote{Reveal the objects in the order $1,\dots,n$, let the target be uniform, and let the data of object $k$ tell whether one of the objects $1,\dots,k-1$ is the target. Then $p_k=1/(n-k+1)$ as long as the target has not been passed and $p_k=0$ afterwards, so that $\prod_k(1-p_k)=(n-T)/n$ and $\E\prod_k(1-p_k)=(n-1)/(2n)$.}
\end{itemize}
In the next section the witness becomes a threshold-specific or fractional target, and everything else stays as it is.

\section{Edge Weights and Concave Functions of Additive Loads}\label{sec:welfare}

We now prove \cref{thm:match,thm:welfare}.
The algorithm is again posterior matching, and the analysis repeats that of \cref{sec:warmup} once we know what plays the role of the target.
For edge weights, there is one target for every buyer and every threshold.
For concave functions of additive loads the optimum does not designate a single item, and the target is \emph{fractional}: it is drawn at random among the items of the optimal bundle, with probabilities proportional to their loads.

\subsection{The class of valuations}\label{sec:class}

\begin{definition}\label{def:class}
A valuation $v\colon2^{[n]}\to\R_{\ge0}$ is a \emph{sum of concave functions of additive loads} if there are a finite set $L$ of \emph{components} and, for every $\ell\in L$, a nondecreasing concave function $c_\ell\colon\R_{\ge0}\to\R_{\ge0}$ with $c_\ell(0)=0$ and \emph{loads} $a_{\ell j}\ge0$, $j\in[n]$, such that
\[
  v(S)\;=\;\sum_{\ell\in L}c_\ell\Bigl(\sum_{j\in S}a_{\ell j}\Bigr)\qquad\text{for all }S\subseteq[n].
\]
In the online problem for this class, buyer $i$ has a valuation $v_i$ of this form with components $L_i$.
The components and their functions $c_\ell$ are known in advance, and the description of item $j$ consists of its loads $a_{\ell j}$ on all components of all buyers.
\end{definition}

Every such valuation is monotone and submodular, so this is a special case of online submodular welfare maximization.
It contains the following well-studied problems.
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item \emph{Budget-additive valuations} (AdWords~\cite{MSVV07}): $v_i(S)=\min\{B_i,\sum_{j\in S}b_{ij}\}$, with one component per buyer.
The budget $B_i$ is known and the bids $b_{ij}$ are revealed with the item.
We do not need the bids to be small compared with the budgets.
\item \emph{Concave returns}~\cite{DJ12}: $v_i(S)=c_i(\sum_{j\in S}b_{ij})$ for a concave function $c_i$.
\item \emph{Weighted coverage}: buyer $i$ has a ground set $E_i$ with weights $\omega_e\ge0$, item $j$ covers a set $C_{ij}\subseteq E_i$ that is revealed with the item, and $v_i(S)$ is the total weight of $\bigcup_{j\in S}C_{ij}$.
Here the components are the elements $e\in E_i$, with $c_e(y)=\omega_e\min\{1,y\}$ and $a_{ej}=\ind{e\in C_{ij}}$.
\end{itemize}
Unit-demand valuations, and hence edge-weighted matching, are of the same form with a continuum of components:
\begin{equation}\label{eq:layer}
  \max_{j\in S}w_{ij}\;=\;\int_0^\infty\min\Bigl\{1,\;\sum_{j\in S}\ind{w_{ij}\ge\theta}\Bigr\}\,\dd\theta .
\end{equation}
The component with index $\theta$ has the function $y\mapsto\min\{1,y\}$ and the loads $\ind{w_{ij}\ge\theta}$, which are revealed together with the weights of item $j$.
Our arguments treat one component at a time and apply to integrals as well as to sums, and this is how we obtain \cref{thm:match}; see also \cref{rem:scope}.

\subsection{Posterior matching}\label{sec:pm-general}

Let $\mu$ be a distribution with finite support over instances $x\in\calX^n$, where $x_j$ is the description of item $j$.
Fix, for every instance $x$, a welfare-maximizing allocation $O(x)=(O_i(x))_{i\in I}$, where the sets $O_i(x)\subseteq[n]$ are disjoint.

\begin{center}
\fbox{\begin{minipage}{0.93\linewidth}
\textbf{Algorithm $\PM_\mu$ (posterior matching).}
When the $k$-th item $\pi_k$ arrives, and the history is $\cH_k$, let
\[
  p_k^i\;:=\;\Pr_{x\sim\mu}\bigl[\,\pi_k\in O_i(x)\;\big|\;\cH_k\,\bigr]\qquad\text{for every buyer }i\in I.
\]
Assign $\pi_k$ to buyer $i$ with probability $p_k^i$, using fresh randomness, and discard it with the remaining probability.
\end{minipage}}
\end{center}

\noindent
Equivalently, draw an instance $x'$ from $\mu$ conditioned on $\cH_k$ and assign $\pi_k$ as $O(x')$ does.
Let $R_i$ be the set of items that $\PM_\mu$ assigns to buyer $i$.
As in \cref{sec:warmup}, the steps use independent randomness and ignore earlier decisions, so:
\begin{equation}\label{eq:indep}
  \text{given $x$ and $\pi$, the events $\{\pi_k\in R_i\}$, $k\in[n]$, are independent and have probabilities $p^i_k$.}
\end{equation}

\subsection{One capped component}\label{sec:cap}

The heart of the matter is a single component whose function is a cap, $y\mapsto\min\{1,y\}$.

\begin{proposition}[One cap]\label{prop:cap}
Let $x\sim\mu$, let the arrival order be uniformly random and independent of $x$, and let $R_i$ be the set of items that $\PM_\mu$ assigns to buyer $i$.
Let $z\colon\calX\to[0,1]$ be any function, and write $z_j:=z(x_j)$.
Then
\[
  \E\Bigl[\min\Bigl\{1,\sum_{j\in R_i}z_j\Bigr\}\Bigr]\;\ge\;\cn\cdot\E\Bigl[\min\Bigl\{1,\sum_{j\in O_i(x)}z_j\Bigr\}\Bigr].
\]
\end{proposition}

The number $z_j$ is the load of item $j$ on the component, normalized by the cap.
What matters is that it is \emph{visible}: it is a function of the description of the item and thus known when the item arrives.

\begin{proof}
Write $O:=O_i(x)$, $R:=R_i$, and $p_k:=p_k^i$.

\smallskip\noindent\emph{A fractional target.}
Given the instance $x$, choose numbers $u_j\ge0$, $j\in[n]$, such that
\begin{equation}\label{eq:frac}
  u_j\;\le\;z_j\cdot\ind{j\in O}\quad\text{for all }j,\qquad\text{and}\qquad\sum_{j=1}^nu_j\;=\;\min\Bigl\{1,\sum_{j\in O}z_j\Bigr\} ;
\end{equation}
for instance, scale the numbers $z_j\ind{j\in O}$ down by a common factor if their sum exceeds $1$.
Now draw a target $T\in[n]\cup\{\bot\}$ with $\Pr[T=j\mid x]=u_j$ and $\Pr[T=\bot\mid x]=1-\sum_ju_j$, independently of $\pi$.
The target is a randomly chosen item of the optimal bundle of buyer $i$, and it exists with probability $\E\min\{1,\sum_{j\in O}z_j\}$.
Let $q_k:=\Pr[T=\pi_k\mid\cH_k]$.
By \cref{cor:optional}, applied with the items as objects and their descriptions as data,
\begin{equation}\label{eq:cap-1}
  1-\E\prod_{k=1}^n(1-q_k)\;\ge\;\cn\cdot\Pr[T\ne\bot]\;=\;\cn\cdot\E\Bigl[\min\Bigl\{1,\sum_{j\in O}z_j\Bigr\}\Bigr].
\end{equation}

\smallskip\noindent\emph{The algorithm dominates the target.}
Since $z_{\pi_k}$ is a function of $\cH_k$, the first part of~\eqref{eq:frac} gives
\[
  q_k\;=\;\E\bigl[u_{\pi_k}\,\big|\,\cH_k\bigr]\;\le\;z_{\pi_k}\cdot\Pr\bigl[\pi_k\in O\,\big|\,\cH_k\bigr]\;=\;z_{\pi_k}\,p_k .
\]
On the other hand, by~\eqref{eq:indep},
\[
  \E\Bigl[\,\prod_{j\in R}(1-z_j)\;\Big|\;x,\pi\Bigr]\;=\;\prod_{k=1}^n\bigl(1-z_{\pi_k}\,p_k\bigr)\;\le\;\prod_{k=1}^n(1-q_k).
\]
Finally, $\min\{1,\sum_{j\in R}z_j\}\ge1-\prod_{j\in R}(1-z_j)$ for numbers $z_j\in[0,1]$.
Taking expectations and combining the last two displays with~\eqref{eq:cap-1} proves the proposition.
\end{proof}

In the warm-up, $z_j=1$ for all $j$, the optimal bundle has at most one item, and the proof reduces to that of \cref{prop:warmup}.
In general the algorithm does not know the numbers $u_j$, which depend on the entire instance, and it does not need to: it is enough that the visible load $z_{\pi_k}$ bounds the conditional probability that $\pi_k$ is the target, given that it belongs to the optimal bundle.

\subsection{Proofs of \texorpdfstring{\cref{thm:match,thm:welfare}}{the two theorems}}\label{sec:proofs-pos}

\begin{proof}[Proof of \cref{thm:match}]
By \cref{lem:minimax} it suffices to show that $\E[\PM_\mu(x)]\ge\cn\cdot\E[\OPT(x)]$ for every distribution $\mu$ with finite support over weight matrices $x=(w_{ij})$.
Fix a buyer $i$ and a threshold $\theta>0$, and apply \cref{prop:cap} with $z_j:=\ind{w_{ij}\ge\theta}$.
Since $\min\{1,\sum_{j\in S}z_j\}=\ind{\max_{j\in S}w_{ij}\ge\theta}$ for every set $S$, this gives
\[
  \Pr\Bigl[\max_{j\in R_i}w_{ij}\ge\theta\Bigr]\;\ge\;\cn\cdot\Pr\Bigl[\max_{j\in O_i(x)}w_{ij}\ge\theta\Bigr].
\]
Integrating over $\theta\in(0,\infty)$, as in~\eqref{eq:layer}, and summing over $i\in I$ yields $\E\sum_i\max_{j\in R_i}w_{ij}\ge\cn\cdot\E\sum_i\max_{j\in O_i(x)}w_{ij}$.
The left-hand side is the expected welfare of $\PM_\mu$ under free disposal, and the right-hand side is $\cn\cdot\E[\OPT(x)]$.
\end{proof}

\begin{proof}[Proof of \cref{thm:welfare}]
Again by \cref{lem:minimax}, fix a distribution $\mu$ with finite support over instances.
Fix a buyer $i$ and a component $\ell\in L_i$, write $c:=c_\ell$, and let $a(S):=\sum_{j\in S}a_{\ell j}$ be the load of a set $S$, which depends on the instance.
We claim that
\begin{equation}\label{eq:component}
  \E\bigl[c\bigl(a(R_i)\bigr)\bigr]\;\ge\;\cn\cdot\E\bigl[c\bigl(a(O_i(x))\bigr)\bigr].
\end{equation}
Summing~\eqref{eq:component} over $\ell\in L_i$ and $i\in I$ gives $\E[\PM_\mu(x)]\ge\cn\cdot\E[\OPT(x)]$, as required.

\smallskip\noindent\emph{Caps.}
Since $\mu$ has finite support, the loads $a(S)$, over all sets $S$ and all instances in the support, take finitely many values; let $0=\lambda_0<\lambda_1<\dots<\lambda_m$ be these values together with $0$.
Let $\sigma_r:=\bigl(c(\lambda_r)-c(\lambda_{r-1})\bigr)/(\lambda_r-\lambda_{r-1})$ for $r\in[m]$ be the slopes of the chords of $c$, and $\sigma_{m+1}:=0$.
As $c$ is concave and nondecreasing, $\sigma_1\ge\sigma_2\ge\dots\ge\sigma_{m+1}=0$, and
\begin{equation}\label{eq:caps}
  c(\lambda)\;=\;\sum_{r=1}^m(\sigma_r-\sigma_{r+1})\cdot\min\{\lambda,\lambda_r\}\qquad\text{for all }\lambda\in\{\lambda_0,\dots,\lambda_m\} :
\end{equation}
both sides vanish at $\lambda=0$, and between $\lambda_{k-1}$ and $\lambda_k$ the right-hand side is linear with slope $\sum_{r\ge k}(\sigma_r-\sigma_{r+1})=\sigma_k$.
So on the loads that can occur, $c$ is a nonnegative combination of caps.

\smallskip\noindent\emph{One cap.}
Fix $r\in[m]$ and let $z_j:=\min\{1,a_{\ell j}/\lambda_r\}$, which is a function of the description of item $j$.
For every set $S$,
\[
  \min\{\lambda_r,a(S)\}\;=\;\lambda_r\cdot\min\Bigl\{1,\sum_{j\in S}z_j\Bigr\} :
\]
if $a_{\ell j}\ge\lambda_r$ for some $j\in S$ then both sides equal $\lambda_r$, and otherwise $\sum_{j\in S}z_j=a(S)/\lambda_r$.
Hence \cref{prop:cap} gives $\E\min\{\lambda_r,a(R_i)\}\ge\cn\cdot\E\min\{\lambda_r,a(O_i(x))\}$.
Multiplying by $\sigma_r-\sigma_{r+1}\ge0$, summing over $r$, and using~\eqref{eq:caps} for $\lambda=a(R_i)$ and for $\lambda=a(O_i(x))$ proves~\eqref{eq:component}.
\end{proof}

\begin{remark}[Tightness]\label{rem:tight-welfare}
The ratio $1-1/e$ in \cref{thm:welfare} cannot be improved, even by algorithms with unbounded computation.
Udwani and Wajc~\cite{UW26} show that no online algorithm for submodular welfare maximization is better than $(1-1/e)$-competitive when the items are drawn i.i.d.\ from a known distribution, and the valuations in their hard instances are (unweighted) coverage functions.
Conditioned on the multiset of items that are drawn, an i.i.d.\ sequence is in uniformly random order, and an algorithm for the i.i.d.\ instance, which knows the valuations, can present every arriving item together with its coverage sets.
A $c$-competitive algorithm for the random-order problem of \cref{def:class} is therefore $c$-competitive on these instances, so $c\le1-1/e$.
For matching, in contrast, the best known upper bound in the random-order model is $0.823$~\cite{MOS12}, and we do not know whether $1-1/e$ is optimal for edge-weighted matching.
\end{remark}

\begin{remark}[Scope]\label{rem:scope}
The proof of \cref{thm:welfare} uses the valuations only through a decomposition into caps of additive loads whose normalized loads are visible on arrival, and it treats the caps one at a time.
It therefore applies verbatim when the sum over the components is an integral, as in~\eqref{eq:layer}.
For example, $\int_0^\infty\min\{b_i,\sum_{j\in S}\ind{w_{ij}\ge\theta}\}\,\dd\theta$ is the total weight of the $b_i$ heaviest edges of $S$ at buyer $i$, which gives the extension of \cref{thm:match} to buyers with capacities $b_i$, the original formulation of Display Ads~\cite{FKMMP09}.
Assignment valuations, in which the value of a set is the weight of a maximum matching between its items and private \emph{slots} of the buyer, reduce to \cref{thm:match} with the slots in the role of the buyers, provided that the weights of an item to all slots are revealed on arrival.
We do not know whether a $(1-1/e)$-competitive algorithm exists for all monotone submodular valuations in the value-oracle model; matroid rank functions are a natural test case that is not covered by \cref{def:class}.
\end{remark}

\section{Proof of the Hidden-Target Lemma}\label{sec:lemma}

We prove \cref{lem:hidden}.
For $n=1$ the product is $0$, so let $n\ge2$ and $\rho:=1-\tfrac1n$.
The notation of this section is local.
We normalize the probability of raising no flag so that the benchmark $(1-1/n)^n$ becomes $1$, and write $M_k$ for its normalized average after $k$ steps (defined in \cref{sec:setup}); the lemma is the inequality $M_n\le1$.
The proof has four steps, which combine as follows:
\begin{equation}\label{eq:roadmap}
\begin{aligned}
  (n-1)\,(1-M_n)\;&\overset{\text{Step 1}}{=}\;\sum_{k=1}^{n-1}H_k
  \;\overset{\text{Step 2}}{=}\;\sum_{k=1}^{n}\frac nk\,\E\bigl[(t-q)\,Y\bigr]\\
  &\overset{\text{Step 4}}{\ge}\;\sum_{k=1}^{n}\frac nk\,\E\bigl[f\cdot\mathcal B\bigr]
  \;\overset{\text{Step 3}}{\ge}\;n\sum_{k=1}^{n}\bigl(\Pi_k-\Pi_{k-1}\bigr)\;=\;0 .
\end{aligned}
\end{equation}
Steps~1 and~2 are identities.
They express the slack in the lemma through a comparison of the observer's world with two modified ones, in which the target is removed from, or added to, what has been revealed.
Step~3 introduces a potential $\Pi_k$ that vanishes at both ends, and Step~4 is an inequality in four real variables.
Steps~1--3 are carried out in this section, and the calculus behind Step~4 is deferred to \cref{app:scalar}.
The whole proof, including \cref{app:scalar}, has been formalized in Lean (\cref{sec:formal}); the file \leanfile{README.md} relates the steps below to the formal development.

\subsection{Set-up}\label{sec:setup}

\paragraph{Nondegeneracy.}
Replace $T$ by a target that equals $T$ with probability $1-\eps$ and is otherwise uniform on $[n]$ and independent of everything else.
Every posterior probability $p$ that some object is the target becomes $(1-\eps)\,p+\eps/n\in(0,1)$, and $\E\prod_k(1-p_k)$ changes continuously with $\eps$.
So we may assume that $0<\Pr[T=j\mid X_S]<1$ for all $j\in[n]$ and all $S\subseteq[n]$, where $X_S:=(X_j)_{j\in S}$.

\paragraph{Sets instead of orders.}
For $S\subseteq[n]$ and $j\in S$ let
\[
  p_j(S):=\Pr[T=j\mid X_S],\qquad q(S):=\sum_{j\in S}p_j(S)=\Pr[T\in S\mid X_S].
\]
These are functions of the data $X_S$.
Because $\pi$ is independent of $(X,T)$, the order inside a prefix carries no information about the target, and therefore $p_k=p_{\pi_k}(\{\pi_1,\dots,\pi_k\})$.
Let $m(S)$ be the probability that no flag is raised while the objects of $S$ are revealed in a uniformly random order; that is, $m(S)$ is the average of $\prod_{i}\bigl(1-p_{j_i}(\{j_1,\dots,j_i\})\bigr)$ over the $|S|!$ orders $(j_1,\dots,j_{|S|})$ of $S$, and $m(\emptyset)=1$.
We normalize by the benchmark:
\[
  f(S)\;:=\;\rho^{-|S|}\,m(S)\;>\;0 .
\]
Conditioning on the last object of the order gives the recursion
\begin{equation}\label{eq:rec}
  k\,\rho\,f(S)\;=\;\sum_{j\in S}\bigl(1-p_j(S)\bigr)\,f(S\setminus j)\qquad\text{for }|S|=k\ge1 .
\end{equation}

\paragraph{Deletion ratios.}
For $j\in S$ let $r_j(S):=f(S\setminus j)/f(S)>0$ be the factor by which the normalized no-flag probability changes when object $j$ is deleted.
Two further functions of a set and its data will be used throughout:
\begin{equation}\label{eq:Y}
  Y(S)\;:=\;\sum_{j\in S}\bigl(f(S)-f(S\setminus j)\bigr),\qquad L(S)\;:=\;\frac{Y(S)}{f(S)}\;=\;\frac kn-\sum_{j\in S}p_j(S)\,r_j(S)\;\le\;\frac kn ,
\end{equation}
where $k=|S|$; the middle equality is~\eqref{eq:rec} divided by $f(S)$ and rearranged, using $k(1-\rho)=k/n$.

\paragraph{Levels.}
For $0\le k\le n$ let $S_k:=\{\pi_1,\dots,\pi_k\}$, a uniformly random $k$-subset of $[n]$ that is independent of $(X,T)$, and let $M_k:=\E\,f(S_k)$.
Then $M_0=1$ and
\[
  \E\prod_{k=1}^n(1-p_k)\;=\;\E\,m([n])\;=\;\rho^n\,M_n ,
\]
so the lemma is equivalent to $M_n\le1$.
With a level $k\ge1$ we associate the two numbers
\[
  t:=\frac kn\qquad\text{and}\qquad s:=\frac{k-1}n ,
\]
and we write $\ct:=1-t$ and $\cs:=1-s$.
When the level is clear from the context, $f$, $q$, $p_j$, $r_j$, $Y$, $L$ without arguments are evaluated at $S_k$.
Note that $\E\,q(S_k)=\Pr[T\in S_k]=t$.

\subsection{With and without the target}\label{sec:experiment}

Fix a level $k\in[n]$.
Let $S^-$ be a uniformly random $(k-1)$-subset of $[n]\setminus\{T\}$, drawn independently of $X$ given $T$, and let $S^+:=S^-\cup\{T\}$.
We write $\Ec_k$ for expectations in this experiment.
The set $S^+$ with its data is distributed as what the observer sees at step $k$ given that the target has arrived, and $S^-$ with its data as what the observer sees at step $k-1$ given that the target has not arrived.
Since the observer's posterior probabilities for these two events are $q$ and $1-q$, we obtain two translation rules: for every function $F$ of a set, its data and one of its elements, and every function $G$ of a set and its data,
\begin{align}
  \E\sum_{j\in S_k}p_j(S_k)\,F(S_k,j)\;&=\;t\cdot\Ec_k\,F(S^+,T),\label{eq:plus}\\
  \E\bigl[\bigl(1-q(S_{k-1})\bigr)\,G(S_{k-1})\bigr]\;&=\;\cs\cdot\Ec_k\,G(S^-).\label{eq:minus}
\end{align}
Indeed, the left-hand sides of~\eqref{eq:plus} and~\eqref{eq:minus} are $\E[\ind{T\in S_k}F(S_k,T)]$ and $\E[\ind{T\notin S_{k-1}}G(S_{k-1})]$, respectively.
In~\eqref{eq:minus}, a quantity such as $f(S^-)$ is computed by an observer who sees $S^-$ and does not know that the target is missing.

\subsection{Steps 1 and 2: two identities}\label{sec:identities}

For $0\le k<n$ let
\[
  H_k\;:=\;\E\bigl[f(S_k)\,\big|\,T\notin S_k\bigr]-\E\,f(S_k)\;=\;\frac{1}{\ct}\,\E\bigl[(t-q)\,f\bigr] ,
\]
where the second expression follows from $\E[f\,\ind{T\notin S_k}]=\E[f\,(1-q)]$ and $\Pr[T\notin S_k]=\ct$.
So $H_k$ is the amount by which a missing target makes ``no flag so far'' more likely; $H_0=0$.

\paragraph{Step 1.}
\emph{For $1\le k\le n$ we have $M_k=M_{k-1}-H_{k-1}/(n-1)$, and therefore $(n-1)(1-M_n)=\sum_{k=1}^{n-1}H_k$.}

\smallskip\noindent
Take expectations in~\eqref{eq:rec} for $S=S_k$.
Deleting a uniformly random element of $S_k$ gives a uniformly random $(k-1)$-set, so $\E\sum_{j\in S_k}f(S_k\setminus j)=k\,M_{k-1}$.
By~\eqref{eq:plus} with $F(S,j)=f(S\setminus j)$, we have $\E\sum_{j\in S_k}p_j\,f(S_k\setminus j)=t\,\Ec_kf(S^-)=t\,(M_{k-1}+H_{k-1})$.
Hence $k\rho\,M_k=k\,M_{k-1}-\tfrac kn\,(M_{k-1}+H_{k-1})$, and dividing by $k\rho$ gives the claim because $n\rho=n-1$.

\smallskip
In terms of flags, Step~1 says that a first flag is raised at step $k$ exactly as often as the target arrives at step $k$ after a flag-free prefix, which is~\eqref{eq:first-hit} again.
If the absence of the target had no influence on the flags of the prefix, we would have $H_k=0$ for all $k$, and the lemma would hold with equality.
The lemma thus asserts that, on average over the levels, the absence of the target makes a flag-free prefix more likely.

\paragraph{Step 2.}
\emph{For $1\le k<n$ we have $\E\bigl[(t-q)\,Y\bigr]=k\,\ct\,(H_k-H_{k-1})$, and $(t-q)\,Y=0$ for $k=n$. Therefore}
\begin{equation}\label{eq:sum}
  \sum_{k=1}^{n}\frac nk\;\E\bigl[(t-q)\,Y\bigr]\;=\;\sum_{k=1}^{n-1}H_k\;=\;(n-1)\,(1-M_n).
\end{equation}

\noindent
For the proof, write $Y(S_k)=k\,f(S_k)-\sum_{j\in S_k}f(S_k\setminus j)$.
By the definition of $H_k$, $\E[(t-q)\,k\,f(S_k)]=k\,\ct\,H_k$.
For the second term, the last object $\pi_k$ is a uniformly random element of $S_k$, so $\E[(t-q(S_k))\sum_{j\in S_k}f(S_k\setminus j)]=k\,\E[(t-q(S_k))\,f(S_{k-1})]$.
Now, given the history at step $k-1$, the target has not arrived by step $k$ with probability $(1-q(S_{k-1}))\cdot\ct/\cs$, because a target that is still missing is equally likely to be any of the $n-k+1$ remaining objects.
That is, $(1-q(S_k))/\ct$ is a martingale in $k$, and so is $(t-q(S_k))/\ct$, which differs from it by $1$.
Hence $\E[(t-q(S_k))\,f(S_{k-1})]=\tfrac{\ct}{\cs}\,\E[(s-q(S_{k-1}))\,f(S_{k-1})]=\ct\,H_{k-1}$, which proves the first claim.
For $k=n$ we have $q([n])=1=t$.
Finally, since $\tfrac nk\cdot k\,\ct=n-k$, the left-hand side of~\eqref{eq:sum} equals $\sum_{k=1}^{n-1}(n-k)(H_k-H_{k-1})$, and summation by parts, with $H_0=0$, gives $\sum_{k=1}^{n-1}H_k$.

\paragraph{What is left.}
By~\eqref{eq:Y}, the summand in~\eqref{eq:sum} is
\[
  \E\bigl[(t-q)\,Y\bigr]\;=\;\E\Bigl[f\cdot(t-q)\cdot\Bigl(t-\sum_{j\in S_k}p_j\,r_j\Bigr)\Bigr].
\]
The factor $t-q$ measures how much less likely than a priori the observer finds it that the target has arrived.
If deleting an object never changed the normalized no-flag probability, that is, if $r_j\equiv1$, the last factor would be $t-q$ as well, the summand would be the expectation of $f\cdot(t-q)^2$, and we would be done.
In general the last factor is $t-q\,\bar r$, where $\bar r:=\sum_j(p_j/q)\,r_j$ is the observer's estimate of the deletion ratio of the target, given that the target has arrived.
The summand can be negative, for instance when the target seems to be absent ($q<t$) and yet, if it is present, deleting it would raise the no-flag probability considerably ($\bar r>t/q$).
The remedy is a potential that keeps track of the deletion ratio of the target.

\subsection{Step 3: a potential for the deletion ratio of the target}\label{sec:potential}

\paragraph{The comparison function.}
For $v\in[0,1]$ and $r\ge0$ let
\begin{equation}\label{eq:psi}
  \psi_v(r)\;:=\;\frac{(r-1)^2}{D_v(r)},\qquad
  D_v(r)\;:=\;\begin{cases}
    \tfrac23+2v, & r\le1,\\[3pt]
    2+\tfrac43v+\bigl(\tfrac32-\tfrac{13}{14}v\bigr)(r-1), & r>1,
  \end{cases}
\end{equation}
and let $\chi_v(r):=\psi_v(r)-r\,\psi_v'(r)$, where the prime denotes the derivative in $r$.
Thus $\psi_v$ is a quadratic penalty for deletion ratios below $1$, and a quadratic divided by an affine function for deletion ratios above $1$; the two pieces have value $0$ and slope $0$ where they meet.
The specific constants are discussed in \cref{rem:choice}.

\begin{lemma}\label{lem:psi}
For every $v\in[0,1]$, the function $\psi_v$ is convex and continuously differentiable on $[0,\infty)$, and $\chi_v$ is nonincreasing.
Consequently $\Phi_v(a,b):=a\,\psi_v(b/a)$ is convex and differentiable on $\{a>0,\ b\ge0\}$, with partial derivatives $\partial_a\Phi_v=\chi_v(b/a)$ and $\partial_b\Phi_v=\psi_v'(b/a)$.
\end{lemma}

\paragraph{The potential.}
In the experiment of \cref{sec:experiment} at level $k$, write
\[
  \fp:=f(S^+),\qquad \fm:=f(S^-),\qquad r:=\fm/\fp=r_T(S^+),\qquad Y^{\pm}:=Y(S^\pm).
\]
So $r$ is the deletion ratio of the target.
Let $\lambda_v:=v(1-v)$ and define
\[
  \Pi_k\;:=\;\lambda_t\cdot\Ec_k\bigl[\fp\,\psi_t(r)\bigr]\quad\text{for }k\in[n],\qquad \Pi_0:=0 .
\]
Since $\lambda_1=0$, also $\Pi_n=0$.
We bound the increments of $\Pi$ from above.
Let
\[
  \Delta_k(r)\;:=\;\frac{\lambda_t\,\psi_t(r)-\lambda_s\,\psi_s(r)}{t-s}\;=\;n\,\bigl(\lambda_t\,\psi_t(r)-\lambda_s\,\psi_s(r)\bigr).
\]

\begin{claim}\label{claim:step}
For every $k\in[n]$,
\begin{equation}\label{eq:onestep}
  n\,(\Pi_k-\Pi_{k-1})\;\le\;\Ec_k\Bigl[\fp\,\Delta_k(r)+\cs\,\chi_s(r)\,\bigl(Y^+-\fp+\fm\bigr)+\cs\,\psi_s'(r)\,Y^-\Bigr].
\end{equation}
\end{claim}

\begin{proof}
For $k=1$ we have $s=0$ and $S^-=\emptyset$, so $\lambda_s=0$, $Y^-=0$ and $Y^+=\fp-\fm$, and~\eqref{eq:onestep} holds with equality by the definition of $\Pi_1$.
Let $k\ge2$.
Delete the same uniformly random element $J$ of $S^-$ from both sets.
The pair $(S^+\setminus J,\,S^-\setminus J)$ is distributed as the pair of sets of the experiment at level $k-1$, so with $\fp_J:=f(S^+\setminus J)$ and $\fm_J:=f(S^-\setminus J)$ we have $\Pi_{k-1}=\lambda_s\,\Ec_k[\Phi_s(\fp_J,\fm_J)]$.
By \cref{lem:psi}, convexity gives
\[
  \Phi_s(\fp,\fm)-\Phi_s(\fp_J,\fm_J)\;\le\;\chi_s(r)\,\bigl(\fp-\fp_J\bigr)+\psi_s'(r)\,\bigl(\fm-\fm_J\bigr).
\]
Average over the $k-1$ choices of $J$.
By the definition~\eqref{eq:Y} of $Y$, the average of $\fm-\fm_J$ is $Y^-/(k-1)$, and the average of $\fp-\fp_J$ is $(Y^+-\fp+\fm)/(k-1)$, because the sum that defines $Y^+$ has the additional term $j=T$, which equals $\fp-\fm$.
Therefore
\[
  \lambda_s\,\Ec_k\bigl[\Phi_s(\fp,\fm)\bigr]-\Pi_{k-1}\;\le\;\frac{\lambda_s}{k-1}\,\Ec_k\Bigl[\chi_s(r)\,\bigl(Y^+-\fp+\fm\bigr)+\psi_s'(r)\,Y^-\Bigr],
\]
and $n\lambda_s/(k-1)=\cs$.
Adding $\Pi_k-\lambda_s\,\Ec_k[\Phi_s(\fp,\fm)]=\tfrac1n\,\Ec_k[\fp\,\Delta_k(r)]$ proves the claim.
\end{proof}

\subsection{Step 4: decoupling, and a comparison for one object}\label{sec:scalar}

The first two terms on the right-hand side of~\eqref{eq:onestep} are functions of $(S^+,T)$, so~\eqref{eq:plus} expresses them through what the observer sees.
The third is not: $\psi_s'(r)$ involves the target, whereas $Y^-$ is evaluated without it.
We separate the two by an inequality of Young type.
Let $\kap:=\tfrac34$, and for $v\in[0,1]$ define
\begin{equation}\label{eq:young-def}
\begin{aligned}
  \alpha_v(u)\;&:=\;\frac{(1-b)\,u^2}{1-b\,u}\quad(u\le1),\qquad\text{where }b=b_v(u):=\begin{cases}v/(\kap+v),&u<0,\\ \tfrac13,&u\ge0,\end{cases}\\[4pt]
  \beta_v(g)\;&:=\;\begin{cases}\dfrac{(\kap+v)\,g^2}{\bigl(\sqrt{\kap}+\sqrt{\kap+vg}\,\bigr)^2},&g<0\text{ and }\kap+vg\ge0,\\[10pt]\tfrac38\,g^2,&g\ge0.\end{cases}
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:young}
For every $v\in[0,1]$, the function $\alpha_v$ is convex on $(-\infty,1]$, and
\begin{equation}\label{eq:young}
  g\,u\;\le\;\alpha_v(u)+\beta_v(g)\qquad\text{for all }u\le1\text{ and all }g\text{ with }\kap+vg\ge0 .
\end{equation}
Moreover, $\kap+v\,\psi_v'(r)\ge0$ for all $r\ge0$.
\end{lemma}

\paragraph{Decoupling.}
Let $k\ge2$.
By~\eqref{eq:Y}, $Y^-=\fm\cdot L(S^-)$ and $L(S^-)\le s$.
Applying~\eqref{eq:young} with $v=s$, $g=\psi_s'(r)$ and $u=L(S^-)/s$ gives
\[
  \cs\,\psi_s'(r)\,Y^-\;\le\;s\,\cs\,\fm\,\alpha_s\bigl(L(S^-)/s\bigr)\;+\;s\,\cs\,\fm\,\beta_s\bigl(\psi_s'(r)\bigr).
\]
The first term on the right is a function of $S^-$ and is translated by~\eqref{eq:minus}; it becomes a term at level $k-1$.
The second is a function of $(S^+,T)$ and is translated by~\eqref{eq:plus}, like the first two terms of~\eqref{eq:onestep}.
Under~\eqref{eq:plus}, the quantities $(\fp,\fm,r,Y^+)$ become $(f,\,r_jf,\,r_j,\,fL)$.
Summing~\eqref{eq:onestep} over $k\in[n]$, using $\Pi_0=\Pi_n=0$, and collecting the terms of each level, we arrive at
\begin{equation}\label{eq:chain}
  0\;\le\;\sum_{k=1}^n\frac nk\;\E\bigl[f\cdot\mathcal B\bigr],\qquad\text{where}\qquad
  \mathcal B\;:=\;t^2\,(1-q)\,\alpha_t\bigl(L/t\bigr)+\sum_{j\in S_k}p_j\;C_k(r_j,L)
\end{equation}
and
\begin{equation}\label{eq:C}
  C_k(r,L)\;:=\;\Delta_k(r)+\cs\,\chi_s(r)\,\bigl(L-1+r\bigr)+r\,s\,\cs\,\beta_s\bigl(\psi_s'(r)\bigr).
\end{equation}
(The term with $\alpha_t$ at level $k$ comes from step $k+1$; at level $n$ it vanishes because $q([n])=1$.
At level $1$ only the term $\Delta_1$ of $C_1$ is present, in accordance with \cref{claim:step}: the last term of~\eqref{eq:C} vanishes because $s=0$, and the middle one because $L=1-r_j$ for a set with a single element $j$.)

\paragraph{Reduction to one object.}
By~\eqref{eq:sum} and~\eqref{eq:chain}, the lemma follows once we show that $(t-q)\,L\ge\mathcal B$ for every nonempty set $S$ and every value of its data.
Both sides are reduced to a single object.
Fix $S$ with $|S|=k$, and let $L_j:=t-q\,r_j$ for $j\in S$, so that $L=\sum_j\tfrac{p_j}{q}\,L_j$ is an average with the weights $p_j/q$.
Then:
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item $\alpha_t(L/t)\le\sum_j\tfrac{p_j}q\,\alpha_t(L_j/t)$, by Jensen's inequality;
\item $\sum_j\tfrac{p_j}q\,\chi_s(r_j)\,L\le\sum_j\tfrac{p_j}q\,\chi_s(r_j)\,L_j$, by Chebyshev's sum inequality, because $\chi_s(r_j)$ and $L_j$ are both nonincreasing functions of $r_j$.
\end{itemize}
So $\mathcal B$ does not decrease when $L$ is replaced by $L_j$ in the terms that belong to object $j$, and we obtain
\begin{equation}\label{eq:reduce}
  (t-q)\,L-\mathcal B\;\ge\;\sum_{j\in S}\frac{p_j}{q}\;\cR_k\bigl(q,r_j\bigr),
\end{equation}
where, for $q\in(0,1]$ and $r>0$,
\begin{equation}\label{eq:R}
  \cR_k(q,r)\;:=\;(t-q)\,t\,u-t^2\,(1-q)\,\alpha_t(u)-q\,C_k(r,t\,u),\qquad u:=1-\frac{q\,r}{t}.
\end{equation}

\begin{lemma}[Scalar inequality]\label{lem:scalar}
Let $n\ge2$.
For $2\le k\le n$ we have $\cR_k(q,r)\ge0$ for all $q\in(0,1]$ and all $r>0$.
For $k=1$ we have $\cR_1(q,r)\ge0$ for all $q\in(0,1)$ and $r=(1-t)/(1-q)$.
\end{lemma}

For a set $S=\{j\}$ with a single element, \eqref{eq:rec} gives $r_j=\rho/(1-q)=(1-t)/(1-q)$, so \cref{lem:scalar} covers all cases that occur in~\eqref{eq:reduce}.
With \cref{lem:scalar}, the chain~\eqref{eq:roadmap} is complete: the term $\mathcal B$ in~\eqref{eq:roadmap} is the one defined in~\eqref{eq:chain}, Step~4 is~\eqref{eq:reduce}, and Step~3 is~\eqref{eq:chain}.
This proves \cref{lem:hidden}, up to the proofs of \cref{lem:psi,lem:young,lem:scalar}, which are given in \cref{app:scalar}.\qed

\begin{remark}[On the choice of the functions]\label{rem:choice}
At $q=t$ and $r=1$, where the observer cannot tell whether the target has arrived and deleting it changes nothing, every term of $\cR_k$ vanishes to second order.
Uninformative data, for which the lemma is tight, has $q=t$ and $r_j=1$ throughout, so nothing can be given away near this point: the functions $\psi_v$, $\alpha_v$, $\beta_v$ have to keep the second-order part of $\cR_k$ nonnegative for all $t$, and $\cR_k\ge0$ far from the point as well, including as $r\to0$ and as $r\to\infty$.
The two regimes $r<1$ and $r>1$ pull in different directions, which is why $\psi_v$ and the pair $(\alpha_v,\beta_v)$ are defined piecewise; within each regime the proof of \cref{lem:scalar} is a sequence of elementary estimates.
The constants are not canonical.
We also note that the argument has a continuous-time version, with independent uniform arrival times in place of the levels $k/n$, in which the sums over levels become integrals over time.
It gives the bound $1/e$, which is all that the competitive ratio $1-1/e$ requires; we chose the discrete version because it gives the exact bound for every $n$.
\end{remark}

\begin{remark}[Equality]\label{rem:equality}
If $q(S)=|S|/n$ almost surely for every set $S$, then~\eqref{eq:rec} gives $f\equiv1$ by induction on $|S|$, and the lemma holds with equality.
This is the case for uninformative data, and also in the following example, in which the target is determined by the data: name the objects $0,\dots,n-1$, let the $X_j$ be independent and uniform modulo $n$, and let $T:=\sum_jX_j\bmod n$.
We do not know whether $H_k\ge0$ holds for every $k$ separately; our proof only shows that $\sum_kH_k\ge0$.
\end{remark}

\section{\texorpdfstring{\Greedy{}}{Greedy} Falls Short of \texorpdfstring{$1-1/e$}{1-1/e}}\label{sec:greedy}

We now show that the algorithm of \cref{thm:match} cannot be replaced by \Greedy{}: we prove \cref{thm:greedy}.
This section explains the instance and the calculation behind it, and states the main technical result, \cref{thm:deficit}, from which \cref{thm:greedy} follows.
The proof of \cref{thm:deficit}, which shows that the calculation is correct in the limit of large instances, is given in \cref{app:greedy}.
At the end of the section we discuss the stronger bound of \cref{thm:greedy-strong}.
The notation of this section and of \cref{app:greedy,app:strong} is independent of that of \cref{sec:warmup,sec:welfare,sec:lemma}.

\paragraph{Conventions.}
It is convenient to generate the random order by giving every item $x$ an independent \emph{arrival time} $T_x$ that is uniform in $[0,1]$; the items arrive in increasing order of their arrival times, which are almost surely distinct.
Recall that the \emph{level} of a buyer is its current value.
In our instances the edges are either \emph{heavy}, with a weight of $1$ or $1-\eps$, or \emph{light}, with weight $\eps$, and a buyer is \emph{empty}, \emph{marked}, or \emph{full} when it has received nothing, only a light edge, or a heavy edge.
Throughout,
\[
  g(t)\;:=\;e^{t-1}\qquad\text{for }t\in[0,1],
\]
so that $g'=g$, $g(1)=1$, $\int_t^1g(u)\,\dd u=1-g(t)$, and in particular $\int_0^1g(u)\,\dd u=\gamma$.
Asymptotic notation such as $o(P)$ refers to the limit in which the size parameter $P$ of our instances tends to infinity.

\subsection{Monotonicity, and how edge weights break it}\label{sec:gadget}

\paragraph{Why \Greedy{} achieves $1-1/e$ without edge weights.}
The following argument, in the style of the randomized primal--dual method~\cite{DJK13,EFFS21}, is the natural starting point.
Whenever an item arriving at time $t$ raises the level of a buyer by $\Delta$, credit $g(t)\Delta$ to the item and $(1-g(t))\Delta$ to the buyer, so that the credits sum to the value of \Greedy.
Suppose that the weights depend only on the buyers, write $w_i$ for the weight of buyer $i$, and fix an edge $(j,i)$ of the optimal matching together with the arrival times of all items other than~$j$.
Let $\theta$ be the time at which $i$ would be matched if $j$ were absent.
If $j$ arrives at a time $t<\theta$, then $i$ is still available, so $j$ is matched to a buyer at least as heavy as~$i$ and earns at least $g(t)\,w_i$.
Moreover, inserting $j$ can only enlarge the set of matched buyers at every later time, so $i$ is matched by time $\theta$ in any case and earns at least $(1-g(\theta))\,w_i$.
The expected total credit of $j$ and $i$ is therefore at least $w_i\bigl(\int_0^\theta g(t)\,\dd t+1-g(\theta)\bigr)=(1-1/e)\,w_i$, whatever the value of $\theta$, and summing over the optimal matching gives the claim.

\paragraph{Where edge weights break the argument.}
The step that fails is \emph{monotonicity}: with edge weights and free disposal, inserting an item can lower the final level of a buyer.
The smallest example is the gadget shown in \cref{fig:orders}.
It has three buyers, with tie-breaking order $a\sprec o\sprec b$, and three kinds of items.
The \emph{heavy} item $h$ has weight $1$ to $a$ and to $b$, and the \emph{light} item $\ell$ has weight $\eps$ to $a$ and to $b$.
All other items are heavy items that we call \emph{supplies}: a supply has weight $1$ to $a$ and to $b$, and weight $1-\eps$ to $o$, its \emph{outside option}.
For this discussion we assume that $o$ is empty whenever a supply arrives; in our instance, every supply will have a fresh outside option.
A supply thus has gain $1$ at an empty $a$ or $b$, and gain $1-\eps$ at $o$ and at a marked $a$ or $b$.
If neither $a$ nor $b$ is empty, it faces a tie between $o$ and the marked buyers, and the tie-breaking order decides: a marked $a$ wins against $o$, but a marked $b$ loses.
In short, supplies fill a marked $a$, but never a marked $b$.

Now suppose that $h$ and $\ell$ arrive before all supplies.
If $\ell$ arrives first, it marks $a$; then $h$ prefers the empty buyer $b$ (gain~$1$) to the marked buyer $a$ (gain~$1-\eps$), and the first supply fills $a$.
Both buyers end up full.
If $h$ arrives first, it fills $a$, and then $\ell$ marks $b$.
From then on every supply goes to its outside option, and $b$ is \emph{stranded} at level $\eps$ forever.
Compare this with the run in which $h$ is absent: $\ell$ marks $a$, the first supply fills the empty buyer $b$, and the second fills $a$.
So the arrival of $h$, the optimal partner of $b$, lowers the final level of $b$ from $1$ to~$\eps$.
In the argument above, applied to the optimal edge $(h,b)$, the item $h$ still earns its credit, but the buyer $b$ does not: it is not filled by time $\theta$, nor ever.
The underlying reason is that the gain of an item at a buyer now depends on the buyer's level, and not only on whether the buyer is matched.
The light item is nearly worthless, yet by marking one buyer rather than the other it determines which of them the supplies are still willing to fill.

\begin{figure}[t]
\centering
% Figure 1: the pair gadget as a small bipartite graph, under the two arrival orders of h and l.
% Left: buyers a, o, b from top to bottom in priority order; o is the outside option
%       (in the instance: the next empty buyer of the triangle, to which a supply has weight 1-eps).
% Right: items h (weight 1), l (weight eps) and a supply s (weight 1 to a and b, weight 1-eps to o).
\begin{tikzpicture}[
  x=1cm,y=1cm,
  buyer/.style={circle,draw=black!65,line width=0.5pt,minimum size=6.2mm,inner sep=0pt,font=\small},
  st0/.style={buyer,fill=white},
  st1/.style={buyer,fill=lightc!45},
  st2/.style={buyer,fill=unitc,text=white},
  ob0/.style={st0,draw=black!50,dashed},
  ob2/.style={buyer,fill=resc,draw=black!50,dashed,font=\scriptsize},
  item/.style={rectangle,rounded corners=1.5pt,draw=black!70,line width=0.5pt,minimum size=5.4mm,inner sep=0pt,font=\small,fill=white},
  arriving/.style={item,draw=black,line width=1.1pt,fill=black!12},
  pending/.style={item,draw=black!35,dashed,text=black!40},
  e1/.style={unitc!55,line width=0.6pt},                     % weight-1 edge, not used
  eE/.style={lightc!70,line width=0.6pt},                    % weight-eps edge, not used
  eR/.style={resc,line width=0.9pt},                         % weight-(1-eps) edge, not used
  p1/.style={unitc!35,line width=0.6pt,densely dotted},      % weight-1 edge, item not yet arrived
  pE/.style={lightc!50,line width=0.6pt,densely dotted},     % weight-eps edge, item not yet arrived
  pR/.style={resc,line width=0.6pt,densely dotted},          % weight-(1-eps) edge, item not yet arrived
  m1/.style={unitc,line width=2.2pt},                        % assignment of a weight-1 edge
  mE/.style={lightc,line width=2.2pt},                       % assignment of a weight-eps edge
  mR/.style={resc,line width=2.2pt},                         % assignment of a weight-(1-eps) edge
  dE/.style={lightc!75,line width=1.3pt,dash pattern=on 2.5pt off 1.6pt}, % discarded (free disposal)
  hdr/.style={font=\small\bfseries},
  ptitle/.style={font=\small},
  arr/.style={-{Stealth[length=2mm]},line width=0.6pt,black!55}]
% Nodes of one panel: styles/texts of a, b, o, then the styles of h, l, s.
\newcommand{\gnodes}[9]{%
  \node[#1] (a) at (0,0.75) {#2};
  \node[#5] (o) at (0,-0.05) {#6};
  \node[#3] (b) at (0,-0.95) {#4};
  \node[font=\small,anchor=east] at (-0.36,0.75) {$a$};
  \node[font=\small,anchor=east,text=black!60] at (-0.36,-0.05) {$o$};
  \node[font=\small,anchor=east] at (-0.36,-0.95) {$b$};
  \node[#7] (h) at (1.9,0.75) {$h$};
  \node[#8] (l) at (1.9,-0.05) {$\ell$};
  \node[#9] (s) at (1.9,-0.95) {$s$};
}
% row backgrounds
\fill[lightc!10,rounded corners=3pt] (-2.75,-1.42) rectangle (11.0,1.72);
\fill[unitc!9,rounded corners=3pt] (-2.75,-4.92) rectangle (11.0,-1.78);
% column headers
\node[hdr] at (0.8,2.1) {first arrival};
\node[hdr] at (5.2,2.1) {second arrival};
\node[hdr] at (9.6,2.1) {a supply arrives};
% row labels
\node[font=\small,anchor=east] at (-0.95,0.15) {$h$ before $\ell$};
\node[font=\small,anchor=east] at (-0.95,-3.35) {$\ell$ before $h$};
%
% ---------------- top row: h arrives before l ----------------
\begin{scope}[shift={(0,0)}]
  \gnodes{st2}{$1$}{st0}{$0$}{ob0}{$0$}{arriving}{pending}{pending}
  \draw[m1] (h)--(a); \draw[e1] (h)--(b);
  \draw[pE] (l)--(a); \draw[pE] (l)--(b);
  \draw[p1] (s)--(a); \draw[p1] (s)--(b); \draw[pR] (s)--(o);
  \node[ptitle] at (0.8,1.38) {$h$ fills $a$};
\end{scope}
\begin{scope}[shift={(4.4,0)}]
  \gnodes{st2}{$1$}{st1}{$\eps$}{ob0}{$0$}{item}{arriving}{pending}
  \draw[m1] (h)--(a); \draw[e1] (h)--(b);
  \draw[eE] (l)--(a); \draw[mE] (l)--(b);
  \draw[p1] (s)--(a); \draw[p1] (s)--(b); \draw[pR] (s)--(o);
  \node[ptitle] at (0.8,1.38) {$\ell$ marks $b$};
\end{scope}
\begin{scope}[shift={(8.8,0)}]
  \gnodes{st2}{$1$}{st1}{$\eps$}{ob2}{$1{-}\eps$}{item}{item}{arriving}
  \draw[m1] (h)--(a); \draw[e1] (h)--(b);
  \draw[eE] (l)--(a); \draw[mE] (l)--(b);
  \draw[e1] (s)--(a); \draw[e1] (s)--(b); \draw[mR] (s)--(o);
  \node[ptitle] at (0.8,1.38) {$s$ goes to $o$};
\end{scope}
\draw[arr] (2.45,0.35) -- (3.45,0.35);
\draw[arr] (6.85,0.35) -- (7.85,0.35);
%
% ---------------- bottom row: l arrives before h ----------------
\begin{scope}[shift={(0,-3.5)}]
  \gnodes{st1}{$\eps$}{st0}{$0$}{ob0}{$0$}{pending}{arriving}{pending}
  \draw[p1] (h)--(a); \draw[p1] (h)--(b);
  \draw[mE] (l)--(a); \draw[eE] (l)--(b);
  \draw[p1] (s)--(a); \draw[p1] (s)--(b); \draw[pR] (s)--(o);
  \node[ptitle] at (0.8,1.38) {$\ell$ marks $a$};
\end{scope}
\begin{scope}[shift={(4.4,-3.5)}]
  \gnodes{st1}{$\eps$}{st2}{$1$}{ob0}{$0$}{arriving}{item}{pending}
  \draw[e1] (h)--(a); \draw[m1] (h)--(b);
  \draw[mE] (l)--(a); \draw[eE] (l)--(b);
  \draw[p1] (s)--(a); \draw[p1] (s)--(b); \draw[pR] (s)--(o);
  \node[ptitle] at (0.8,1.38) {$h$ fills $b$};
\end{scope}
\begin{scope}[shift={(8.8,-3.5)}]
  \gnodes{st2}{$1$}{st2}{$1$}{ob0}{$0$}{item}{item}{arriving}
  \draw[e1] (h)--(a); \draw[m1] (h)--(b);
  \draw[dE] (l)--(a); \draw[eE] (l)--(b);
  \draw[m1] (s)--(a); \draw[e1] (s)--(b); \draw[eR] (s)--(o);
  \node[ptitle] at (0.8,1.38) {$s$ fills $a$};
\end{scope}
\draw[arr] (2.45,-3.15) -- (3.45,-3.15);
\draw[arr] (6.85,-3.15) -- (7.85,-3.15);
%
% ---------------- legend ----------------
\begin{scope}[shift={(0,-5.45)}]
  \node[st0] at (-1.9,0) {$0$}; \node[font=\small,anchor=west] at (-1.55,0) {empty};
  \node[st1] at (0.2,0) {$\eps$}; \node[font=\small,anchor=west] at (0.55,0) {marked};
  \node[st2] at (2.45,0) {$1$}; \node[font=\small,anchor=west] at (2.8,0) {full};
  \node[arriving] at (4.6,0) {}; \node[font=\small,anchor=west] at (4.9,0) {arriving item};
  \node[pending] at (7.45,0) {}; \node[font=\small,anchor=west] at (7.75,0) {not yet arrived};
  \draw[e1,line width=0.9pt] (-2.15,-0.6) -- (-1.6,-0.6); \node[font=\small,anchor=west] at (-1.55,-0.6) {weight $1$};
  \draw[eR,line width=1.2pt] (0.0,-0.6) -- (0.55,-0.6); \node[font=\small,anchor=west] at (0.6,-0.6) {weight $1-\eps$};
  \draw[eE,line width=0.9pt] (2.75,-0.6) -- (3.3,-0.6); \node[font=\small,anchor=west] at (3.35,-0.6) {weight $\eps$};
  \draw[m1] (5.0,-0.6) -- (5.55,-0.6); \node[font=\small,anchor=west] at (5.6,-0.6) {assigned};
  \draw[dE] (7.2,-0.6) -- (7.75,-0.6); \node[font=\small,anchor=west] at (7.8,-0.6) {discarded (free disposal)};
\end{scope}
\end{tikzpicture}
\caption{The pair gadget as a bipartite graph, with the buyers on the left, listed from top to bottom in the tie-breaking order $a\sprec o\sprec b$, and the items on the right; each panel shows the assignment after one more arrival, and the number in a buyer is its level. Besides $a$ and $b$, the supply $s$ can go to an outside option $o$, an empty buyer to which it has weight only $1-\eps$; in the instance, $o$ is the next empty buyer of the triangle. Top: if $h$ arrives first, then $\ell$ marks $b$. The supply has gain $1-\eps$ at both $o$ and $b$, and the tie is broken in favor of $o$, so $b$ remains at level~$\eps$. Bottom: if $\ell$ arrives first, it marks $a$, and the heavy item takes the empty buyer $b$. The supply has gain $1-\eps$ at both $a$ and $o$, and the tie is broken in favor of $a$, which then discards $\ell$.}
\label{fig:orders}
\end{figure}

\subsection{The instance}\label{sec:instance}

To turn the gadget into a counterexample we need three things: supplies that are unavailable while $h$ and $\ell$ arrive and abundant afterwards, although the adversary has no control over the arrival times; an outside option of marginal value exactly $1-\eps$ that always lies between the $a$'s and the $b$'s in the priority order; and, since an early heavy item also fills a buyer of its pair ``for free'', precise knowledge of what a supply is worth elsewhere at each point in time.
A single classical instance provides all three: the upper-triangular instance that is tight for \Ranking{}~\cite{KVV90}.
It consists of buyers $v_1,\dots,v_P$, prioritized by increasing index, and items $u_1,\dots,u_P$, where $u_r$ has weight $1$ to $v_1,\dots,v_r$.
The full buyers always form a prefix $v_1,\dots,v_{F(t)}$, and $u_r$ succeeds in filling a buyer, namely $v_{F+1}$, exactly if $r>F$ at its arrival.
As $P\to\infty$, the law of large numbers takes over: the items fill buyers at rate $P-F(t)$, so that $F'=P-F$ and $F(t)/P$ converges to the deterministic curve $1-e^{-t}$; see the left panel of \cref{fig:curves}.
The optimum matches every $u_r$ to $v_r$, while \Greedy{} ends with $F(1)\approx(1-1/e)\,P$ full buyers.

We plant $m$ pairs $(a_i,b_i)$ into this instance, where $m$ is a small constant fraction of $P$, by inserting them into the priority order: the buyers $a_1,\dots,a_m$ directly behind the first quarter of the triangle, and the buyers $b_1,\dots,b_m$ directly behind its first three quarters.
As in the triangle, every buyer has its own item, which is adjacent to the buyer itself and to all buyers that precede it.
Then we make just two changes: the item of $b_i$ loses all of its edges except those to $a_i$ and $b_i$, and thereby becomes the heavy item $h_i$ of the pair; and we add the light item $\ell_i$ of the pair.
Formally, the construction has three parameters: an integer $P$, the number of pairs $m$, where $1\le m\le P/20$, and the \emph{light weight} $\eps\in(0,\tfrac14]$.
Let
\[
  d:=\Bigl\lfloor\frac{P+m}{4}\Bigr\rfloor,\qquad V:=P+2m,\qquad \tau:=\ln(4/3)\approx0.2877 ,
\]
and note that $3d\le P$.
The instance $\calI=\calI(P,m,\eps)$ is defined as follows; see \cref{fig:instance}.

\begin{figure}[t]
\centering
% Figure: adjacency structure of the instance I(P,m,eps).
% Rows: groups of items; columns: groups of buyers in the priority order.
% The first five rows are the buyers' own items, in the priority order; the last row holds the added light items.
% The two groups of rows that deviate from the triangular instance (heavy items, light items) are set in bold.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
% column boundaries
\def\xa{0}\def\xb{2.4}\def\xc{3.7}\def\xd{6.4}\def\xe{7.7}\def\xf{10.2}
% row boundaries (main block, then the separate row of light items)
\def\ya{0}\def\yb{-0.95}\def\yc{-1.67}\def\yd{-2.87}\def\ye{-3.59}\def\yf{-4.59}
\def\yg{-4.83}\def\yh{-5.55}
% ---- filled cells ----
% row 1: items u_1..u_d
\fill[unitc] (\xa,\ya) -- (\xa,\yb) -- (\xb,\yb) -- cycle;
% row 2: a-items z_1..z_m
\fill[unitc] (\xa,\yb) rectangle (\xb,\yc);
\fill[unitc] (\xb,\yb) -- (\xb,\yc) -- (\xc,\yc) -- cycle;
% row 3: items u_{d+1}..u_{3d}
\fill[unitc] (\xa,\yc) rectangle (\xc,\yd);
\fill[resc] (\xc,\yc) -- (\xc,\yd) -- (\xd,\yd) -- cycle;
% row 5: final items u_{3d+1}..u_P
\fill[unitc] (\xa,\ye) rectangle (\xc,\yf);
\fill[resc] (\xc,\ye) rectangle (\xd,\yf);
\fill[unitc] (\xd,\ye) rectangle (\xe,\yf);
\fill[resc] (\xe,\ye) -- (\xe,\yf) -- (\xf,\yf) -- cycle;
% ---- grids ----
\foreach \y in {\ya,\yb,\yc,\yd,\ye,\yf} {\draw[black!45,line width=0.4pt] (\xa,\y) -- (\xf,\y);}
\foreach \x in {\xa,\xb,\xc,\xd,\xe,\xf} {\draw[black!45,line width=0.4pt] (\x,\ya) -- (\x,\yf);}
\foreach \y in {\yg,\yh} {\draw[black!45,line width=0.4pt] (\xa,\y) -- (\xf,\y);}
\foreach \x in {\xa,\xb,\xc,\xd,\xe,\xf} {\draw[black!45,line width=0.4pt] (\x,\yg) -- (\x,\yh);}
% ---- diagonals: heavy items (row 4) and light items (last row) ----
\draw[unitc,line width=1.8pt,line cap=round] (\xb+0.07,\yd-0.07) -- (\xc-0.07,\ye+0.07);
\draw[unitc,line width=1.8pt,line cap=round] (\xd+0.07,\yd-0.07) -- (\xe-0.07,\ye+0.07);
\draw[lightc,line width=1.8pt,line cap=round] (\xb+0.07,\yg-0.07) -- (\xc-0.07,\yh+0.07);
\draw[lightc,line width=1.8pt,line cap=round] (\xd+0.07,\yg-0.07) -- (\xe-0.07,\yh+0.07);
% ---- column headers ----
\node[font=\footnotesize] at (1.2,0.38) {$v_1,\dots,v_d$};
\node[font=\footnotesize] at (3.05,0.38) {$a_1..a_m$};
\node[font=\footnotesize] at (5.05,0.38) {$v_{d+1},\dots,v_{3d}$};
\node[font=\footnotesize] at (7.05,0.38) {$b_1..b_m$};
\node[font=\footnotesize] at (8.95,0.38) {$v_{3d+1},\dots,v_P$};
\node[font=\small\bfseries] at (1.2,0.92) {gate};
\node[font=\small\bfseries] at (3.05,0.92) {$a$-buyers};
\node[font=\small\bfseries] at (5.05,0.92) {reserve};
\node[font=\small\bfseries] at (7.05,0.92) {$b$-buyers};
\node[font=\small\bfseries] at (8.95,0.92) {reserve};
% priority arrow
\draw[-{Stealth[length=2mm]},black!60,line width=0.5pt] (\xa,1.5) -- (\xf,1.5);
\node[font=\footnotesize,fill=white,inner sep=2pt] at (5.1,1.5) {priority order $\prec$ (highest priority on the left)};
% ---- row labels ----
\node[anchor=east] at (-0.15,-0.475) {items $u_1,\dots,u_d$};
\node[anchor=east] at (-0.15,-1.31) {$a$-items $z_1,\dots,z_m$};
\node[anchor=east] at (-0.15,-2.27) {items $u_{d+1},\dots,u_{3d}$};
\node[anchor=east,font=\small\bfseries] at (-0.15,-3.23) {heavy items $\boldsymbol{h_1,\dots,h_m}$};
\node[anchor=east] at (-0.15,-4.09) {final items $u_{3d+1},\dots,u_P$};
\node[anchor=east,font=\small\bfseries] at (-0.15,-5.19) {light items $\boldsymbol{\ell_1,\dots,\ell_m}$};
% ---- legend ----
\fill[unitc] (0.3,\yh-0.62) rectangle (0.65,\yh-0.38);
\node[anchor=west] at (0.72,\yh-0.5) {weight $1$};
\fill[resc] (3.3,\yh-0.62) rectangle (3.65,\yh-0.38);
\node[anchor=west] at (3.72,\yh-0.5) {weight $1-\eps$};
\fill[lightc] (6.7,\yh-0.62) rectangle (7.05,\yh-0.38);
\node[anchor=west] at (7.12,\yh-0.5) {weight $\eps$};
\end{tikzpicture}
\caption{The instance $\calI$. Rows are groups of items and columns are groups of buyers. The columns and the first five rows are in the priority order~\eqref{eq:priority}, so that the $k$th of these rows belongs to the $k$th column. A filled cell means that every item of the row is adjacent to every buyer of the column, a triangle that an item is adjacent to its own buyer and to the preceding buyers of the column, and a diagonal that the item with index $i$ is adjacent to the buyer with index $i$ only. The two bold groups of rows are the only deviations from the triangular instance: the heavy items have lost their edges to all preceding buyers other than $a_i$, and the light items have been added. Column widths are not to scale.}
\label{fig:instance}
\end{figure}

\paragraph{Buyers.}
There are $V$ buyers: the \emph{ordinary buyers} $v_1,\dots,v_P$, and $m$ \emph{pairs} $(a_i,b_i)$, $i\in[m]$.
The ordinary buyers $v_1,\dots,v_d$ form the \emph{gate}, and $v_{d+1},\dots,v_P$ form the \emph{reserve}.
\Greedy{} breaks ties according to the \emph{priority order}
\begin{equation}\label{eq:priority}
  v_1\sprec\dots\sprec v_d\;\sprec\; a_1\sprec\dots\sprec a_m\;\sprec\; v_{d+1}\sprec\dots\sprec v_{3d}\;\sprec\; b_1\sprec\dots\sprec b_m\;\sprec\; v_{3d+1}\sprec\dots\sprec v_P ,
\end{equation}
in which the $a$-buyers are inserted directly behind the gate, and the $b$-buyers directly behind $v_{3d}$.

\paragraph{Items.}
Every buyer has its own item: the \emph{ordinary item} $u_r$ of $v_r$ for $r\in[P]$, and the \emph{$a$-item} $z_i$ of $a_i$ and the \emph{heavy item} $h_i$ of $b_i$ for $i\in[m]$.
In addition there is a \emph{light item} $\ell_i$ for every pair.
\begin{itemize}[leftmargin=*,itemsep=1pt,topsep=3pt]
  \item $u_r$ is adjacent to $v_r$ and to all buyers that precede $v_r$: to $v_1,\dots,v_r$, to all $a$-buyers if $r>d$, and to all $b$-buyers if $r>3d$.
  We call $u_r$ a \emph{final item} if $r>3d$.
  \item $z_i$ is adjacent to $a_i$ and to all buyers that precede $a_i$: to the gate buyers and to $a_1,\dots,a_i$.
  \item $h_i$ is adjacent to $a_i$ and $b_i$ only.
  \item $\ell_i$ is adjacent to $a_i$ and $b_i$ only.
\end{itemize}

\paragraph{Weights.}
The $2m$ edges of the light items are \emph{light} and have weight $\eps$.
All other edges are \emph{heavy}; a heavy edge has weight $1$ if it leads to a gate buyer or to a pair buyer, and weight $1-\eps$ if it leads to a reserve buyer.
We write $w_y\in\{1-\eps,1\}$ for the common weight of the heavy edges into a buyer $y$.

\medskip
Since no edge into a buyer $y$ is heavier than $w_y$, and every buyer is joined to its own item by a heavy edge, matching every buyer to its own item is optimal:
\begin{equation}\label{eq:opt}
  \OPT(\calI)\;=\;\sum_yw_y\;=\;V-\eps\,(P-d).
\end{equation}
Note also that the weight of every heavy edge is determined by its buyer.
Without the $m$ light items, $\calI$ would be an instance with weights on the buyers, on which \Greedy{} is $(1-1/e)$-competitive by the argument of \cref{sec:gadget}.

\subsection{The calculation}\label{sec:calc}

We study the instance in the limit $P\to\infty$ with $m=\alpha P$ for a small constant $\alpha>0$.
In this limit the triangle follows a deterministic trajectory, and all statements of this subsection are to be read up to lower-order terms.

\paragraph{Timing.}
The gate has priority over all pair buyers, and every item adjacent to a pair buyer, other than $h_i$ and $\ell_i$, is adjacent to the entire gate.
The pairs are thus shielded until the gate is full.
Until then, the items $u_r$ and the items of the $a$-buyers fill the gate exactly as the items of a triangular instance with $P+m$ buyers would.
Since $d=(P+m)/4$, the gate is full at time $\tau=\ln(4/3)$, the solution of $1-e^{-\tau}=\tfrac14$.
From this \emph{release time} on, every arriving item $u_r$ with $r>d$ is a supply for the $a$'s, and those with $r>3d$ are supplies for the $b$'s as well.
The latter arrive at a rate of about $P/4$, and there are only $2m=2\alpha P$ pair buyers, so everything that the supplies are willing to fill is filled during a \emph{window} of length at most $10\alpha$ after the release, which is short when the pairs are sparse.

\paragraph{The outside option}
of a supply $u_r$ is the next empty buyer $v_{F+1}$ of the triangle.
After the release, $F\ge d$, and $F$ never reaches $3d$ because $F(1)\approx0.63\,P$; hence $v_{F+1}$ always lies between the $a$'s and the $b$'s in the priority order.
It has the right marginal value, because the edges into the reserve have weight $1-\eps$.
A supply therefore prefers an empty pair buyer, then a marked $a$, then the triangle, and it never chooses a marked~$b$.

\paragraph{Accounting.}
Filling one additional buyer of the triangle at time $t$ lowers the rate $P-F$ at which the remaining items succeed, so the advantage decays and is worth only $e^{-(1-t)}=g(t)$ at time $1$.
Likewise, a supply that is diverted from the triangle to a pair at time $t$ costs the triangle only $g(t)$.
In the limit,
\begin{equation}\label{eq:bank-heuristic}
  F(1)\;=\;\Bigl(1-\frac1e\Bigr)P+\sum_k\pm\, g(t_k)+o(P),
\end{equation}
where the sum ranges over the units added to or removed from $F$ at times $t_k$ by events other than the usual successes of the items $u_r$.

\paragraph{The deficit of a pair.}
Suppose first that the pairs are so sparse that the window can be neglected, i.e., that all pair buyers that supplies are willing to fill are filled at time $\tau$.
Consider one pair, and compare \Greedy{} with the benchmark $(1-1/e)\cdot\OPT$, to which the two buyers of the pair contribute $2\gamma$.
The buyer $b_i$ is stranded with probability $\Pr[T_{h_i}<T_{\ell_i}<\tau]=\tau^2/2$, so the pair ends with $2-\tau^2/2$ full buyers in expectation.
With probability $\tau$ the heavy item arrives before the release and fills one of them; the remaining $2-\tau^2/2-\tau$ are filled by supplies diverted from the triangle at time $\tau$, each at a cost of $g(\tau)$ by~\eqref{eq:bank-heuristic}.
Finally, the item $z_i$ of $a_i$ fills a buyer of the gate if it arrives before $\tau$, contributing $\int_0^\tau g$ in expectation, and is wasted otherwise: the optimum needs it for $a_i$, but \Greedy{} has already filled $a_i$ with the heavy item or with a supply.
The deficit per pair is therefore
\begin{align}
  D(\tau)\;&:=\;2\gamma-\int_0^\tau g(t)\,\dd t-\bigl(1-g(\tau)\bigr)\Bigl(2-\frac{\tau^2}{2}\Bigr)-\tau\,g(\tau)\label{eq:D-alt}\\
  &\;=\;\underbrace{\frac{\tau^2}{2}\bigl(1-g(\tau)\bigr)}_{\text{loss from stranded buyers}}\;-\;\underbrace{\int_0^\tau t\,g(t)\,\dd t}_{\text{gain from early heavy items}}\notag\\
  &\;=\;\frac{\tau^2}{2}\Bigl(1-\frac{4}{3e}\Bigr)-\frac{4\tau-1}{3e}\;=\;0.0025998\ldots,\label{eq:D}
\end{align}
where the first equality uses $\int_0^\tau g(t)\,\dd t=g(\tau)-e^{-1}$ and $\int_0^\tau t\,g(t)\,\dd t=(\tau-1)\,g(\tau)+e^{-1}$, and the second uses $g(\tau)=\tfrac{4}{3e}$.
The factor $1-g(\tau)$ reflects that a stranded buyer also frees a supply, which recovers $g(\tau)$ in the triangle.
Both terms are of order $\tau^2$; as a function of the release time, $D(\tau)=\tfrac{\tau^2}{2}(1-\tfrac2e)+O(\tau^3)$ is positive for small $\tau$ and is maximized near $\tau=\tfrac14$ (see the right panel of \cref{fig:curves}).
For our release time the two terms are approximately $0.02108$ and $0.01848$, so \Greedy{} loses $D(\tau)\approx0.0026$ per pair against $(1-1/e)\cdot\OPT$.

\begin{figure}[t]
\centering
% Figure: (left) the trajectory of the triangle and the positions of the pairs;
%         (right) the two terms of the per-pair deficit and D as a function of the release time.
\begin{tikzpicture}
\begin{axis}[
  name=tri,
  width=6.6cm,height=5.6cm,
  xmin=0,xmax=1,ymin=0,ymax=1,
  xlabel={arrival time $t$},ylabel={rank $r/P$},
  xtick={0,0.2877,0.5,0.75,1},xticklabels={$0$,$\tau$,$0.5$,$0.75$,$1$},
  ytick={0,0.25,0.6321,0.75,1},yticklabels={$0$,$\tfrac14$,$1-\tfrac1e$,$\tfrac34$,$1$},
  tick label style={font=\footnotesize},label style={font=\small},
  axis on top,clip=false]
  \addplot[draw=none,fill=unitc!14,domain=0:1,samples=80] {1-exp(-x)} -- (axis cs:1,1) -- (axis cs:0,1) -- cycle;
  \addplot[unitc,line width=1.1pt,domain=0:1,samples=80] {1-exp(-x)};
  % positions of the pair buyers in the priority order
  \draw[lightc,line width=1.2pt] (axis cs:0,0.25) -- (axis cs:1,0.25);
  \draw[lightc,line width=1.2pt] (axis cs:0,0.75) -- (axis cs:1,0.75);
  \node[font=\footnotesize,anchor=west,lightc!80!black] at (axis cs:1.02,0.25) {$a$-buyers};
  \node[font=\footnotesize,anchor=west,lightc!80!black] at (axis cs:1.02,0.75) {$b$-buyers};
  \draw[densely dashed,black!60] (axis cs:0.2877,0.25) -- (axis cs:0.2877,0);
  \fill[black] (axis cs:0.2877,0.25) circle (1.4pt);
  \node[font=\footnotesize,align=center] at (axis cs:0.27,0.56) {$u_r$ fills\\a buyer};
  \node[font=\footnotesize,align=center] at (axis cs:0.68,0.12) {$u_r$ is blocked};
  \node[font=\footnotesize,anchor=west,unitc] at (axis cs:0.63,0.40) {$F(t)/P$};
\end{axis}
\begin{axis}[
  at={(tri.east)},anchor=west,xshift=3.0cm,
  width=7.3cm,height=5.6cm,
  xmin=0,xmax=0.42,ymin=-0.006,ymax=0.046,
  xlabel={release time $\tau$},
  xtick={0,0.1,0.2,0.2877,0.4},xticklabels={$0$,$0.1$,$0.2$,$\ln\frac43$,$0.4$},
  ytick={0,0.01,0.02,0.03,0.04},
  scaled y ticks=false,
  yticklabel style={/pgf/number format/fixed,/pgf/number format/precision=2},
  tick label style={font=\footnotesize},label style={font=\small},
  legend style={font=\footnotesize,at={(0.03,0.97)},anchor=north west,draw=black!30,legend cell align=left},
  axis on top]
  \addplot[lightc,line width=1.1pt,domain=0:0.42,samples=60] {x^2/2*(1-exp(x-1))};
  \addlegendentry{stranded buyers}
  \addplot[unitc,line width=1.1pt,densely dashed,domain=0:0.42,samples=60] {x*exp(x-1)-exp(x-1)+exp(-1)};
  \addlegendentry{early heavy items}
  \addplot[black,line width=1.3pt,domain=0:0.42,samples=60] {x^2/2*(1-exp(x-1))-(x*exp(x-1)-exp(x-1)+exp(-1))};
  \addlegendentry{$D(\tau)$}
  \draw[black!40,line width=0.4pt] (axis cs:0,0) -- (axis cs:0.42,0);
  \draw[densely dotted,black!60] (axis cs:0.2877,-0.006) -- (axis cs:0.2877,0.0211);
  \fill[black] (axis cs:0.2877,0.0026) circle (1.4pt);
\end{axis}
\end{tikzpicture}
\caption{Left: the triangle. An item $u_r$ arriving at time $t$ fills a buyer if and only if the point $(t,r/P)$ lies above the current filled fraction $F(t)/P\approx1-e^{-t}$. The $a$-buyers are inserted behind the first quarter of the buyers, which is full at time $\approx\tau=\ln(4/3)$, and the $b$-buyers behind the first three quarters, a position that the filled prefix never reaches. Right: the loss from stranded buyers and the gain from early heavy items, which are the two terms of the per-pair deficit~\eqref{eq:D}, and their difference $D(\tau)$, as functions of the release time.}
\label{fig:curves}
\end{figure}

\paragraph{The window.}
The window changes this calculation only slightly.
The pair buyers that are filled without diverting a supply are those filled by the items $h_i$ and $z_i$ of the pairs themselves.
Before the release these are the buyers filled by the early heavy items, as above.
Later there can be more of them, but at most one for each of the items $h_i$, $\ell_i$, and $z_i$ that arrive during the window.
There are about $3\cdot10\alpha$ such items per pair, each of which saves \Greedy{} at most $g(\tau)$, so the loss per pair is at least $D(\tau)-30\alpha\,g(\tau)=D(\tau)-40\alpha/e$.
For $\alpha=10^{-4}$, that is, one pair for every $10{,}000$ buyers of the triangle, \Greedy{} loses more than $0.0011$ per pair, and since $\OPT\approx(1+2\alpha)\,P$, it falls short of $(1-1/e)\cdot\OPT$ by a fraction of $1.1\cdot10^{-7}$.

\subsection{The deficit theorem and the proof of \texorpdfstring{\cref{thm:greedy}}{the theorem}}\label{sec:deficit}

Let $F(t)$ denote the number of full ordinary buyers at time $t$, and let $U$ be the number of full pair buyers at time~$1$, so that $F(1)+U$ is the final number of full buyers.

\begin{theorem}[Deficit]\label{thm:deficit}
Let $0<\alpha\le\tfrac1{20}$, and consider \Greedy{} with the priority order~\eqref{eq:priority} on the instances $\calI(P,m,\eps)$ with $m=\lfloor\alpha P\rfloor$ pairs.
Then
\[
  \liminf_{P\to\infty}\;\frac{\gamma V-\E\bigl[F(1)+U\bigr]}{m}\;\ge\;D(\tau)-\frac{40\,\alpha}{e} .
\]
\end{theorem}

In words: in the limit of large instances, the expected number of full buyers falls short of $\gamma V$ by at least $D(\tau)-40\alpha/e$ per pair.
The right-hand side is positive for $\alpha<1.7\cdot10^{-4}$.

\begin{proof}[Proof of \cref{thm:greedy}]
Let $\alpha:=10^{-4}$, so that $D(\tau)-40\alpha/e>0.001128$ by~\eqref{eq:D}, and fix an arbitrary $\eps\in(0,10^{-9}]$.
Consider the instances $\calI=\calI(P,m,\eps)$ with $m=\lfloor\alpha P\rfloor$, and note that $m/V\to\alpha/(1+2\alpha)>0.9998\cdot10^{-4}$ as $P\to\infty$.
By \cref{thm:deficit}, for all sufficiently large $P$ we have $\E[F(1)+U]\le(\gamma-1.12\cdot10^{-7})\,V$ for \Greedy{} with the priority order~\eqref{eq:priority}.
A full buyer has level at most $1$, and a buyer that is not full has level $0$ or $\eps$, the latter only if it is one of the at most $m$ buyers that hold a light item.
Hence
\[
  \E[\ALG(\calI)]\;\le\;\E\bigl[F(1)+U\bigr]+\eps m\;\le\;\bigl(\gamma-1.12\cdot10^{-7}\bigr)V+\eps m .
\]
To deal with arbitrary tie-breaking rules, we perturb the weights of $\calI$ slightly, so that the weights themselves enforce the priority order.
\Cref{lem:ties} in \cref{app:ties} provides an instance $\tilde\calI$ on the same graph, with weights at least as large as those of $\calI$, on which \Greedy{} never faces a tie between two positive marginal gains and, whatever its tie-breaking rule, assigns every item to the same buyer as \Greedy{} with the priority order does on $\calI$; moreover, $\ALG(\tilde\calI)\le\ALG(\calI)+\eps V/2$.
Since $m\le V/2$, and since $\OPT(\tilde\calI)\ge\OPT(\calI)\ge(1-\eps)\,V$ by~\eqref{eq:opt}, we obtain
\[
  \frac{\E[\ALG(\tilde\calI)]}{\OPT(\tilde\calI)}\;\le\;\frac{\gamma-1.12\cdot10^{-7}+\eps}{1-\eps}\;\le\;\gamma-1.12\cdot10^{-7}+3\eps\;<\;\gamma-10^{-7}
\]
for every tie-breaking rule and all sufficiently large $P$.
\end{proof}

Note that the light weight $\eps$ can be any sufficiently small constant, and that $\OPT(\tilde\calI)\to\infty$ as $P\to\infty$, so the bound is not an artifact of small instances.
On the other hand, the argument is asymptotic, and we made no attempt to quantify how large $P$ has to be.

\paragraph{Making the calculation rigorous.}
The calculation of \cref{sec:calc} takes the limit for granted, and the limit is all we need: since the number of pairs is proportional to $P$, so is the loss, and errors of order $o(P)$ are immaterial.
The only subtlety is that $F$ is not the path of the plain triangle.
The pairs perturb it, at times that depend on the entire history, so $F$ is not a simple function of the arrival times of the items $u_r$ to which a standard law of large numbers would apply.
In \cref{app:greedy} we therefore prove a law of large numbers that holds for all paths simultaneously: with high probability, for \emph{every} nondecreasing path $H$ and every time $t$, the number of items $u_r$ that arrive by time $t$ at a moment at which $r$ exceeds $H$ is $\int_0^t(P-H(u))\,\dd u+o(P)$ (\cref{lem:counting}).
The reason is simple.
The points $(T_{u_r},r/P)$ are evenly spread over the unit square, in the sense that every cell of a fine grid contains its share of them, and the region above a monotone path is a union of grid cells up to a few cells along the path.
Applied to $H=F$, this turns the heuristic $F'=P-F$ into an integral equation for the actual path $F$, perturbations included, whose solution is~\eqref{eq:bank-heuristic} with an error of $o(P)$, whatever the pairs do (\cref{lem:bank}).
The rest of the proof is counting: the pairs that are stranded before the release, the items $z_i$ that arrive before it, and the items $h_i$, $\ell_i$, and $z_i$ that arrive during the window are sums of independent indicator variables.
Our only probabilistic tools are the inequalities of Markov and Chebyshev.

\subsection{Below \texorpdfstring{$3/5$}{3/5}}\label{sec:below}

The gap of $10^{-7}$ in \cref{thm:greedy} is small for two reasons, and neither is inherent.
First, a single pair costs \Greedy{} little.
A buyer is stranded only if the one light item of its pair arrives after the heavy item and before the release, which has probability $\tau^2/2$, and the resulting loss is of the same order as the gain from early heavy items: $D(\tau)$ never exceeds $0.0029$.
Second, the pairs must be sparse, because they wait behind one gate, are released at the same moment, and are filled during a window whose length is proportional to their density.
The instances behind \cref{thm:greedy-strong} keep the two ingredients, a triangle and pairs, and change three things.
\begin{enumerate}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item \emph{A test that works every time.}
The single light item is replaced by a gadget of many light items that, at a prescribed time $s$, writes onto $b$ whether $a$ is already full, and then protects what it wrote.
Now $b$ is stranded whenever $h$ arrives before time $s$.
This has probability $s$ instead of $s^2/2$, and the deficit of a pair becomes $s\,(1-g(s))-\int_0^st\,g(t)\,\dd t$, which is as large as $0.14$.
The difficulty is to build such a test from items that arrive in random order and are assigned greedily; the gadget uses light items with increasing weights whose order of arrival is enforced, with high probability, by auxiliary buyers that act as clocks.
\item \emph{Pairs everywhere, each served just in time.}
Every pair has its own service time $s$.
Its buyer $a$ is no longer an additional buyer: it is the buyer of the triangle that the filled prefix reaches at time $s$.
Its buyer $b$ is served at time $s$ by a calibrated slice of the triangle's own items, which sweep over the $b$-buyers in the order of their service times.
A triangle with $N$ buyers then carries about $N/2$ pairs instead of $N/10^4$.
\item \emph{More options for the items of a pair.}
The heavy item of a pair may be given an earlier buyer of the triangle, or may act as an ordinary item of the triangle for a while, so that the unit it contributes is booked earlier in~\eqref{eq:bank-heuristic}, when it is worth less.
And the item that the optimum matches to $a$ loses some of its edges, so that an early $h$ costs \Greedy{} an item as well as a buyer.
\end{enumerate}
In the limit of large instances, the ratio of \Greedy{} on such an instance is, up to a small correction, $\gamma$ minus the number of pairs per unit of $\OPT$ times their average deficit.
What limits the number of pairs is that the triangle must supply the items that fill them, and choosing the pairs subject to this constraint is essentially a linear program.
An explicit feasible solution gives a ratio below $0.5998$.
\Cref{app:strong} describes the construction, derives the limiting ratio, and outlines the argument that finite instances attain it.

\bibliographystyle{alpha}
\bibliography{refs}

\appendix
\crefalias{section}{appendix}
\crefalias{subsection}{appendix}
\section{From Priors to the Worst Case}\label{app:minimax}

We prove \cref{lem:minimax}.
The argument is standard: the minimax theorem handles every finite family of instances, and a compactness argument passes to all instances.
The same two steps appear, for general online problems, in~\cite{KMPS26}.

\begin{proof}[Proof of \cref{lem:minimax}]
Fix $I$, $n$, $\calX$, and $c$.
A \emph{deterministic policy} $\delta$ maps every history $\cH_k=(\pi_1,x_{\pi_1},\dots,\pi_k,x_{\pi_k})$, $k\in[n]$, to a buyer or to ``discard''.
For an instance $x\in\calX^n$ let
\[
  u(\delta,x)\;:=\;\E_\pi\bigl[\ALG_\delta(x)\bigr]-c\cdot\OPT(x),
\]
where $\ALG_\delta(x)$ is the welfare of $\delta$ on $x$ and the expectation is over the uniformly random arrival order.
A randomized online algorithm is a mixture of deterministic policies: conditioned on its internal randomness, its decisions are a function of the history.
It is $c$-competitive if and only if its expected payoff is nonnegative on every instance.

\smallskip\noindent\emph{Finite families.}
Let $\mathcal W\subseteq\calX^n$ be a finite set of instances.
Only finitely many histories can occur on $\mathcal W$, so on $\mathcal W$ there are finitely many deterministic policies to consider.
Consider the finite zero-sum game in which the adversary picks $x\in\mathcal W$, the algorithm picks $\delta$, and the payoff to the algorithm is $u(\delta,x)$.
Let $\mu$ be any mixed strategy of the adversary; this is a distribution on $\calX^n$ with finite support.
By assumption, some online algorithm $\ALG_\mu$ has nonnegative expected payoff against $\mu$, and since $\ALG_\mu$ is a mixture of deterministic policies, so has some deterministic policy.
By von Neumann's minimax theorem, there is a mixture $\lambda$ of deterministic policies such that
\[
  \E_{\delta\sim\lambda}\bigl[u(\delta,x)\bigr]\;\ge\;0\qquad\text{for all }x\in\mathcal W\text{ simultaneously.}
\]

\smallskip\noindent\emph{All instances.}
An \emph{extended history} is a history together with the algorithm's own decisions at the earlier steps.
A \emph{behavioural policy} $\sigma$ assigns to every extended history a probability distribution over $I\cup\{\text{discard}\}$, from which the decision at this step is drawn.
The set of behavioural policies is a product of simplices, one for each extended history, and hence compact in the product topology by Tychonoff's theorem.
For a fixed instance $x$, the expected payoff $u(\sigma,x)$ of a behavioural policy depends only on the finitely many coordinates of $\sigma$ that belong to extended histories that can occur on $x$, and it is a polynomial in them.
So the set
\[
  K_x\;:=\;\{\sigma:\ u(\sigma,x)\ge0\}
\]
is closed.
A mixture $\lambda$ of deterministic policies is realized by a behavioural policy with the same expected payoff on every instance: at an extended history, play the conditional law of the action of $\delta$, given that $\delta\sim\lambda$ is consistent with the earlier decisions (and play arbitrarily at extended histories that $\lambda$ cannot reach).
By the first step, therefore, any finitely many of the sets $K_x$, $x\in\calX^n$, have a common point.
By compactness, all of them have a common point $\sigma$.
The algorithm that draws its decisions step by step, with fresh randomness, from the distributions prescribed by $\sigma$ is $c$-competitive.
\end{proof}

The lemma and its proof do not use any property of the welfare objective beyond the fact that, on a fixed instance, the outcome is determined by finitely many decisions.
They do use that the number $n$ of items is known: the uniformly random order is part of the model, and the policy may depend on $n$.

\section{The Scalar Inequality}\label{app:scalar}

This appendix proves \cref{lem:psi,lem:young,lem:scalar}, and thereby completes the proof of the hidden-target lemma.
It consists of calculus in a few real variables; no probability is involved.
Every identity between rational functions that is stated below without a derivation has been checked in exact arithmetic by the script \checkscript{verify_lemma.py} that accompanies this paper; the script is not part of the proof.
Independently of the script, \cref{lem:psi,lem:young,lem:scalar} have been formalized in Lean (\cref{sec:formal}); there the polynomial inequalities on the triangle $t/2\le s\le t\le1$ that occur below are proved by explicit positivity certificates.

\paragraph{Notation.}
Recall $\kap=\tfrac34$, $\lambda_v=v(1-v)$, and the function $D_v$ from~\eqref{eq:psi}.
On each of the two sides $r\le1$ and $r>1$ we write $D_v(r)=W_v+U_v\,(r-1)$ and $V_v:=W_v-U_v$, so that $D_v(r)=U_v\,r+V_v$:
\[
\begin{array}{llll}
  \text{lower side }(r\le1):\quad & U_v=0, & W_v=\tfrac23+2v, & V_v=\tfrac23+2v;\\[3pt]
  \text{upper side }(r>1):\quad & U_v=\tfrac32-\tfrac{13}{14}v, & W_v=2+\tfrac43v, & V_v=\tfrac12+\tfrac{95}{42}v.
\end{array}
\]
All of these are positive, except that $U_v=0$ on the lower side.
With $\om:=(r-1)/D_v(r)$, differentiation gives, on each side,
\begin{equation}\label{eq:psi-der}
  \psi_v'(r)=\om\,(2-U_v\,\om),\qquad \chi_v(r)=\psi_v(r)-r\,\psi_v'(r)=-\om\,(2+V_v\,\om),\qquad \psi_v''(r)=\frac{2\,W_v^2}{D_v(r)^3} .
\end{equation}

\subsection{Proofs of \texorpdfstring{\cref{lem:psi,lem:young}}{the two auxiliary lemmas}}

\begin{proof}[Proof of \cref{lem:psi}]
By~\eqref{eq:psi-der}, $\psi_v''>0$ on each side, and at $r=1$ both pieces have value $0$ and derivative $0$.
So $\psi_v$ is continuously differentiable and convex.
The function $\chi_v$ is continuous, and $\chi_v'=-r\,\psi_v''\le0$ for $r\ne1$, so it is nonincreasing.
The function $\Phi_v$ is the perspective of the convex function $\psi_v$ and hence convex; its partial derivatives are obtained from the chain rule.
\end{proof}

\begin{proof}[Proof of \cref{lem:young}]
\emph{Convexity of $\alpha_v$.}
On each of the two sides $u<0$ and $0\le u\le1$ we have $b\in[0,1)$ and $1-bu>0$, hence $\alpha_v''=2(1-b)/(1-bu)^3>0$, and at $u=0$ both pieces have value $0$ and derivative $0$.

\smallskip\noindent\emph{The inequality~\eqref{eq:young}.}
Both $\alpha_v$ and $\beta_v$ are nonnegative, so the inequality is clear if $g\,u\le0$.
If $g,u>0$, then $\alpha_v(u)=\tfrac23u^2/(1-\tfrac u3)\ge\tfrac23u^2$, and $g\,u\le\tfrac23u^2+\tfrac38g^2$.
If $g,u<0$, then $b=v/(\kap+v)$ and $\alpha_v(u)=\kap\,u^2/(\kap+v-vu)$, and with $\sigma:=\sqrt{\kap}+\sqrt{\kap+vg}$ one checks that
\[
  (\kap+v-vu)\cdot\bigl(\alpha_v(u)+\beta_v(g)-g\,u\bigr)\;=\;\Bigl(\sqrt{\kap+vg}\;u-\frac{(\kap+v)\,g}{\sigma}\Bigr)^{2}\;\ge\;0 ;
\]
the identity uses $\sigma^2+vg=2\sigma\sqrt{\kap+vg}$.

\smallskip\noindent\emph{The range of $\psi_v'$.}
For $r\ge1$ we have $\psi_v'(r)\ge0$.
For $r<1$, \eqref{eq:psi-der} gives $\psi_v'(r)=-3(1-r)/(1+3v)$, and since $3v/(1+3v)\le\tfrac34=\kap$ for $v\le1$,
\begin{equation}\label{eq:range}
  \kap+v\,\psi_v'(r)\;\ge\;\kap-\kap\,(1-r)\;=\;\kap\,r\;\ge\;0\qquad(r\le1).\qedhere
\end{equation}
\end{proof}

\subsection{The first step}

We prove \cref{lem:scalar} for $k=1$.
Here $t=\tfrac1n\le\tfrac12$, $s=0$, and $r=(1-t)/(1-q)$, so that $t\,u=t-q\,r=1-r$ and $C_1(r,t\,u)=\Delta_1(r)=\ct\,\psi_t(r)$.
Substituting $t-q=\ct\,(1-r)/r$ and $1-q=\ct/r$ into~\eqref{eq:R}, we get, with $b=b_t(u)$,
\[
  \cR_1\;=\;\ct\,(1-r)^2\Bigl[\frac1r-\frac{1-b}{r\,(1-bu)}-\frac{q}{D_t(r)}\Bigr]\;=\;q\,\ct\,(1-r)^2\Bigl[\frac{1}{t/b+r-1}-\frac1{D_t(r)}\Bigr],
\]
where we used $\frac1r-\frac{1-b}{r(1-bu)}=\frac{b\,(1-u)}{r\,(1-bu)}=\frac{b\,q}{t\,(1-bu)}$ and $t\,(1-bu)/b=t/b+r-1$.
If $r\le1$, then $u\ge0$ and $b=\tfrac13$, and $0<2t\le3t+r-1\le3t\le\tfrac23+2t=D_t(r)$, because $r\ge1-t$ and $t\le\tfrac23$.
If $r>1$, then $u<0$ and $b=t/(\kap+t)$, and $0<\kap+t+r-1\le W_t+U_t\,(r-1)=D_t(r)$, because $W_t\ge\kap+t$ and $U_t\ge1$ for $t\le\tfrac12$.
In both cases the bracket is nonnegative.

\subsection{A rewriting for \texorpdfstring{$k\ge2$}{k >= 2}}

For the rest of the appendix $k\ge2$, so that
\[
  \tfrac12\,t\;\le\;s\;<\;t\;\le\;1 ,
\]
and these are the only properties of $s$ and $t$ that we use.
We abbreviate
\[
  D:=D_s(r),\quad U:=U_s,\quad V:=V_s,\quad W:=W_s,\quad \om:=\frac{r-1}{D},\quad b:=b_t(u),\quad \beta:=\beta_s\bigl(\psi_s'(r)\bigr),
\]
with $U,V,W$ taken on the side of $r$, and we write $D_1$ and $D_t$ for $D_1(r)$ and $D_t(r)$.
We claim that
\begin{equation}\label{eq:rewrite}
  \frac{\cR_k}{t\,q}\;=\;\om^2\Bigl(\frac{D_1\,D}{D_t}+\frac{\cs\,r\,W}{t}\Bigr)-\frac{s\,\cs\,r}{t}\,\beta+\om\,\bigl[D+\cs\,(2+V\om)\bigr]\,u+\frac{(1-b)\,t+b\,r}{1-b\,u}\;u^2 .
\end{equation}
To verify this, use $t/q=r/(1-u)$ to rewrite the first two terms of $\cR_k/(tq)$:
\[
  \frac{(t-q)\,u}{q}-\frac{t\,(1-q)}{q}\,\alpha_t(u)\;=\;(r-1)\,u+\frac{(1-b)\,t+b\,r}{1-b\,u}\;u^2 .
\]
For the remaining term $-C_k(r,t\,u)/t$, note first that $-\psi_s-(r-1)\,\chi_s=r\,W\om^2$ by~\eqref{eq:psi-der}, and that $\cs\,D_t-\ct\,D_s=(t-s)\,D_1$ because $D_v(r)$ is affine in $v$; the latter gives $(\cs\,\psi_s-\ct\,\psi_t)/(t-s)=D_1D\,\om^2/D_t$.
Hence
\[
  -\Delta_k(r)-\cs\,\chi_s(r)\,(r-1)\;=\;t\cdot\frac{\cs\,\psi_s-\ct\,\psi_t}{t-s}+\cs\,r\,W\om^2\;=\;\om^2\Bigl(\frac{t\,D_1D}{D_t}+\cs\,r\,W\Bigr),
\]
and~\eqref{eq:rewrite} follows by inserting this and $(r-1)=\om D$, $\chi_s=-\om(2+V\om)$ into~\eqref{eq:C} and~\eqref{eq:R}.

\paragraph{Reduction to $\om\,u\le0$.}
The coefficient of $u$ in~\eqref{eq:rewrite} has the sign of $\om$: we have $D>0$, and $2+V\om\ge1$ because $V>0$ and, on the lower side, $V\om=r-1\ge-1$.
The coefficient of $u^2$ is nonnegative.
Hence, if the right-hand side of~\eqref{eq:rewrite} is nonnegative at $u=0$, it is nonnegative for all $u$ with $\om\,u>0$.
For $r=1$ we have $\om=0$ and $\beta=0$, and the right-hand side is a nonnegative multiple of $u^2$.
It therefore suffices to prove that the right-hand side of~\eqref{eq:rewrite} is nonnegative in the following two cases, in which $r$ and $u$ are treated as independent variables:
\begin{center}
\emph{the lower side:}\quad $0<r<1$ and $0\le u\le1$;\qquad\qquad \emph{the upper side:}\quad $r>1$ and $u\le0$.
\end{center}
This is where the two branches of $b_t(u)$ are used: on the lower side the range of $u$ is bounded and $b=\tfrac13$, whereas on the upper side $u$ can be negative and arbitrarily large, and $b=t/(\kap+t)$ allows us to minimize over $u$ explicitly.

\subsection{The lower side}

Let $0<r<1$ and $0\le u\le1$.
Then $U=0$ and $D=V=W=\tfrac23+2s$, $D_1=\tfrac83$, $D_t=V_t=\tfrac23+2t$, and $b=\tfrac13$.
Let
\[
  y:=-\om=\frac{1-r}{V}>0\qquad\text{and}\qquad z:=\frac uy\ge0 .
\]

\paragraph{The term with $\beta$.}
Here $\psi_s'(r)=-2y$, and $\kap-2sy\ge\kap\,r$ by~\eqref{eq:range}.
Therefore
\[
  \frac{r\,\beta}{y^2}\;=\;\frac{4\,r\,(\kap+s)}{\bigl(\sqrt\kap+\sqrt{\kap-2sy}\,\bigr)^2}\;\le\;\Bigl(1+\frac{4s}3\Bigr)\frac{4\,r}{(1+\sqrt r)^2}\;\le\;\Bigl(1+\frac{4s}3\Bigr)\sqrt r .
\]
The maximum of $\cs\,(1+\tfrac{4s}3)^2$ over $s\in[0,1]$ is $\tfrac{343}{243}<\tfrac{10}7$, attained at $s=\tfrac5{12}$.
So $\cs\,(1+\tfrac{4s}3)\sqrt r\le\sqrt{\tfrac{10}7\,\cs\,r}\le\tfrac5{21}+\tfrac32\,\cs\,r$ by the AM--GM inequality, and since $s/t\le V/V_t$,
\[
  \frac{s\,\cs\,r}{t}\cdot\frac{\beta}{y^2}\;\le\;\frac{5\,V}{21\,V_t}+\frac{3\,s\,\cs\,r}{2\,t} .
\]
Divide~\eqref{eq:rewrite} by $y^2$.
Since $\tfrac83-\tfrac5{21}=\tfrac{17}7$, $V-\tfrac32s=\tfrac23+\tfrac s2$, $2+V\om=1+r$, and $\tfrac{(1-b)t+br}{1-bu}=\tfrac{2t+r}{3-u}$, it suffices to prove that
\begin{equation}\label{eq:F}
  F\;:=\;A+Q\,r-(V+\cs+\cs\,r)\,z+\frac{2t+r}{3-u}\,z^2\;\ge\;0,\qquad A:=\frac{17\,V}{7\,V_t},\quad Q:=\frac{\cs}{t}\Bigl(\frac23+\frac s2\Bigr),
\end{equation}
for all $r\in[0,1]$ and $z\ge0$ with $u=(1-r)\,z/V\le1$.

\paragraph{A sufficient condition.}
\emph{The inequality~\eqref{eq:F} holds whenever $\tfrac{2t+r}{3-u}\ge\tfrac{1+2t}3$.}
Indeed, by the Cauchy--Schwarz inequality and $r\le1$,
\[
  (V+\cs+\cs\,r)^2\;\le\;(A+Q\,r)\Bigl(\frac{(V+\cs)^2}{A}+\frac{\cs^2\,r}{Q}\Bigr)\;\le\;(A+Q\,r)\Bigl(\frac{(V+\cs)^2}{A}+\frac{\cs\,t}{\frac23+\frac s2}\Bigr),
\]
so it suffices that the last parenthesis is at most $\tfrac43(1+2t)$; then the quadratic $A+Qr-(V+\cs+\cs r)z+\tfrac{1+2t}3z^2$ in $z$ has a nonpositive discriminant.
For fixed $t$ the parenthesis is decreasing in $s$: this is clear for its second term, and the first is a multiple of $(V+\cs)^2/V=(\tfrac V2+\tfrac43)^2/V$, which is decreasing in $V$ for $V\le\tfrac83$.
At $s=\tfrac t2$, with $d:=t-\tfrac13\in[-\tfrac13,\tfrac23]$,
\[
  \frac43\,(1+2t)-\Bigl(\frac{(V+\cs)^2}{A}+\frac{\cs\,t}{\frac23+\frac s2}\Bigr)\;=\;\frac{-567\,d^4+6615\,d^3+9657\,d^2-159\,d+54}{306\,(3t+2)(3t+8)} ,
\]
and the numerator is at least $7200\,d^2-159\,d+54>0$.

\paragraph{Reduction to the boundary.}
Fix $z\ge0$, and let $r$ vary over the interval of all $r\in[0,1]$ with $u=(1-r)z/V\le1$.
The derivative of $r\mapsto\tfrac{2t+r}{3-(1-r)z/V}$ has the sign of $3-(1+2t)\,z/V$, which does not depend on $r$.
If this is nonpositive, the fraction is at least its value $\tfrac{1+2t}3$ at $r=1$, and the sufficient condition applies.
Otherwise the fraction is concave in $r$, since its derivative is a positive constant divided by the square of an increasing positive function.
Then $F$ is concave in $r$, and it suffices to consider the two endpoints of the interval.
At the endpoint $r=1$ the sufficient condition applies.
The other endpoint has $r=0$ or $u=1$.

\paragraph{The boundary $r=0$.}
Here $z=Vu$ with $u\in[0,1]$.
Let $a:=A/V=\tfrac{17}{7V_t}$ and $\Lambda:=V+\cs=\tfrac53+s$.
Then
\[
  P(u)\;:=\;\frac{(3-u)\,F}{V}\;=\;3a-(a+3\Lambda)\,u+(\Lambda+2tV)\,u^2 .
\]
We use that $a\ge2-\tfrac54t$, which is equivalent to $105\,t^2-133\,t+46\ge0$ and holds because the discriminant is negative.

If $t\le\tfrac12$, then $P'(1)=4tV-\Lambda-a\le V-\cs-a\le\tfrac76-\tfrac{11}8<0$, since $V-\cs=3s-\tfrac13\le\tfrac76$ and $a\ge\tfrac{11}8$.
So the convex function $P$ is decreasing on $[0,1]$, and it suffices that $P(1)\ge0$.
Now $\tfrac12P(1)=a-\Lambda+tV=a-\cs-\ct\,V$ is nonincreasing in $s$, because $2t\le1$.
At $s=t$ it is at least $2-\tfrac54t-\ct\,(\tfrac53+2t)=\tfrac13-\tfrac{19}{12}t+2t^2>0$.

If $t\ge\tfrac12$, we show that the discriminant $(3\Lambda-a)^2-24\,a\,t\,V$ of $P$ is negative.
We have $0<3\Lambda-a\le3+3s+\tfrac54t$, so it suffices that $\sqrt{24\,a\,t\,V}>3+3s+\tfrac54t$.
The left-hand side is concave in $(s,t)$: $t\,a$ is a concave function of $t$, $V$ is an affine function of $s$, and the geometric mean is concave and nondecreasing in each argument.
The right-hand side is affine.
So it suffices to check the four vertices $(t,s)\in\{(\tfrac12,\tfrac14),(\tfrac12,\tfrac12),(1,\tfrac12),(1,1)\}$ of the region.
There, even with $a$ replaced by the smaller number $\tfrac{7}{2+6t}$, the squared inequality reads
\[
  \bigl(\tfrac{35}8\bigr)^2<\tfrac{98}5,\qquad\bigl(\tfrac{41}8\bigr)^2<28,\qquad\bigl(\tfrac{23}4\bigr)^2<35,\qquad\bigl(\tfrac{29}4\bigr)^2<56 .
\]

\paragraph{The boundary $u=1$.}
Here $r=1-V/z$ with $z\ge V$, and a direct computation gives
\[
  F\;=\;F\big|_{z=V}+(z-V)\Bigl[\bigl(t+\tfrac12\bigr)\,z+\frac Qz+t\,V-\frac83\Bigr],
\]
where $F|_{z=V}$ is the value of $F$ at $r=0$, $u=1$, which is nonnegative by the previous case.
By the AM--GM inequality the bracket is nonnegative if
\[
  G\;:=\;4\,\bigl(t+\tfrac12\bigr)\,Q-\bigl(\tfrac83-t\,V\bigr)^2\;\ge\;0 ;
\]
note that $\tfrac83-tV\ge0$.
For fixed $t$, $G$ is concave in $s$, because $Q$ is a concave function of $s$ and $tV$ is affine in $s$.
So it suffices to consider $s=t$ and $s=\tfrac t2$.
For $s=t$,
\[
  9\,t\,G\;=\;(1-t)(3t+4)\Bigl[12\,t\,\bigl(t-\tfrac12\bigr)^2+16\,t^2-13\,t+3\Bigr]\;\ge\;0 .
\]
For $s=\tfrac t2$, the inequality $G\ge0$ is equivalent to $\sqrt{8\,\cs\,(\tfrac23+\tfrac s2)}\ge2\sqrt{t/(2t+1)}\,(\tfrac83-tV)$, and we use the bounds
\[
  \sqrt{\frac{t}{2t+1}}\;\le\;\frac38+\frac t4\qquad\text{and}\qquad\sqrt{8\,\cs\,\bigl(\tfrac23+\tfrac s2\bigr)}\;\ge\;\frac{23}{10}-\frac{2t}5 .
\]
The first is the tangent at $t=\tfrac12$ of a concave function.
For the second, the left-hand side is a concave function of $t$, as a geometric mean of two affine functions, and the inequality holds at $t=0$ and at $t=1$.
With $V=\tfrac23+t$ we obtain
\[
  \sqrt{8\,\cs\,\bigl(\tfrac23+\tfrac s2\bigr)}-2\sqrt{\frac{t}{2t+1}}\,\Bigl(\frac83-t\,V\Bigr)\;\ge\;\frac{30\,t^3+65\,t^2-74\,t+18}{60}\;>\;0 ,
\]
where positivity follows from $t^3\ge t^2-\tfrac t4$ and a negative discriminant.
This completes the lower side.

\subsection{The upper side}

Let $r>1$ and $u\le0$.
Write $x:=r-1>0$, so that $D=W+Ux$ and $\om=x/D\in(0,1/U)$, and let
\[
  K:=2+V\om,\qquad m:=\tfrac38\,s\,\cs,\qquad U=\tfrac32-\tfrac{13}{14}s,\qquad W=2+\tfrac43s,\qquad V=W-U .
\]

\paragraph{Minimizing over $u$.}
For $u<0$ we have $b=t/(\kap+t)$.
With $\nu:=-t\,u/(\kap+t)\ge0$ we get $1-bu=1+\nu$ and $(1-b)\,t+b\,r=t\,(\tfrac74+x)/(\kap+t)$, so the two terms of~\eqref{eq:rewrite} that involve $u$ are together
\[
  \frac{\kap+t}{t}\Bigl[\frac{(\tfrac74+x)\,\nu^2}{1+\nu}-\om\,(D+\cs K)\,\nu\Bigr].
\]
For real numbers $a>0$ and $c$ with $a-c>0$, the AM--GM inequality gives, for all $\nu\ge0$,
\[
  \frac{a\,\nu^2}{1+\nu}-c\,\nu\;=\;(a-c)(1+\nu)+\frac a{1+\nu}-2a+c\;\ge\;-\bigl(\sqrt a-\sqrt{a-c}\,\bigr)^2\;=\;-\frac{c^2}{\bigl(\sqrt a+\sqrt{a-c}\,\bigr)^2} .
\]
We apply this with $a:=\tfrac74+x$ and $c:=\om\,(D+\cs K)=x+\cs\,\om\,K$, so that $a-c=\tfrac74-\cs\,\om\,K$.
The identity
\[
  D^2\Bigl[\bigl(\tfrac74+x\bigr)\bigl(\tfrac74-\cs\,\om\,K\bigr)-\bigl(\tfrac74+\tfrac53\,s\,\om\bigr)^2\Bigr]\;=\;x^2\Bigl[\frac{121\,s^2-108\,s+27}{72}+x\;\frac{643\,s^2-598\,s+147}{336}\Bigr],
\]
in which both quadratics have a negative discriminant and are therefore positive, shows that $a-c>0$ and that $\sqrt{a\,(a-c)}\ge\tfrac74+\tfrac53s\,\om$.
Consequently
\[
  \bigl(\sqrt a+\sqrt{a-c}\,\bigr)^2\;=\;2a-c+2\sqrt{a\,(a-c)}\;\ge\;N\;:=\;7+x+\om\,\bigl(W-4\,\cs-\cs\,V\om\bigr),
\]
where we used $\tfrac{10}3s-2\,\cs=W-4\,\cs$.
Moreover $N\ge7$: since $x=\om D$,
\[
  N-7\;=\;\om\,\Bigl[2\,(W-2\,\cs)+\Bigl(U-\frac{\cs\,V}{D}\Bigr)x\Bigr],
\]
and $W-2\,\cs=\tfrac{10}3s\ge0$, while $U-\cs V/D\ge(UW-\cs V)/W$ and $UW-\cs V=W\,(\tfrac12+\tfrac s{14})+\cs\,U>0$.

Since $\psi_s'(r)=\om\,(2-U\om)\ge0$, we have $\beta=\tfrac38\,\om^2\,(2-U\om)^2$.
Inserting this and the bound of the last paragraph into~\eqref{eq:rewrite}, and multiplying by $t/\om^2$, we see that it suffices to prove
\begin{equation}\label{eq:upper}
  (\kap+t)\,\frac{(D+\cs K)^2}{N}+m\,(1+x)\,(2-U\om)^2\;\le\;t\,\frac{D_1\,D}{D_t}+\cs\,(1+x)\,W .
\end{equation}
We bound the left-hand side from above and the right-hand side from below by affine functions of $x$.

\paragraph{The key affine estimate.}
Let $C:=W+2\,\cs$.
We claim that
\begin{equation}\label{eq:affine}
  \frac{(D+\cs K)^2}{N}\;\le\;\frac{C^2}{7}+U^2\,x .
\end{equation}
Let $e:=\cs\,V$, so that $D+\cs K=C+Ux+e\,\om$ and $N=7+x+\om\,(W-4\,\cs-e\,\om)$.
Expanding,
\[
  \Bigl(\frac{C^2}7+U^2x\Bigr)N-(D+\cs K)^2\;=\;\frac{(C-7U)^2}{7}\,x+\Bigl(\frac{C^2}7+U^2x\Bigr)\om\,\bigl(W-4\,\cs-e\,\om\bigr)-e\,\om\,\bigl(2C+2Ux+e\,\om\bigr).
\]
Dividing by $x$ and using $\om/x=1/D=(1-U\om)/W$, the right-hand side becomes
\[
  J(\om)\;:=\;\frac{(C-7U)^2}{7}+\Bigl[\frac{C^2}{7W}(1-U\om)+U^2\om\Bigr]\bigl(W-4\,\cs-e\,\om\bigr)-e\,\Bigl[2\Bigl(\frac CW(1-U\om)+U\om\Bigr)+\frac{e\,\om\,(1-U\om)}{W}\Bigr].
\]
This is a quadratic polynomial in $\om$ with leading coefficient $-e\,U\,(UW-\tfrac17C^2-e)/W$, which is negative because
\[
  UW-\tfrac17\,C^2-e\;=\;\frac{121\,s^2-108\,s+27}{126}\;>\;0 .
\]
So $J$ is concave, and since $0<\om<1/U$ it suffices to check that $J\ge0$ at the two ends of $[0,1/U]$:
\[
  J(0)\;=\;\frac{1438\,s^3+4359\,s^2-5040\,s+1323}{252\,(2s+3)},\qquad J(1/U)\;=\;\frac{1687\,s^2-1578\,s+387}{252} .
\]
Both are positive; for the first numerator use $s^3\ge s^2-\tfrac s4$, and then both numerators are quadratics with a negative discriminant.
This proves~\eqref{eq:affine}.

\paragraph{The other terms.}
Since $U\om\,x=x-W\om$, expanding gives $(1+x)(2-U\om)^2=4+x+(3V-U)\,\om-UV\om^2$, and $3V-U=\tfrac{54}7s$.
Hence
\[
  m\,(1+x)(2-U\om)^2\;\le\;m\,(4+x)+\frac{81}{28}\,s^2\,\cs\;\frac xD\;\le\;m\,(4+x)+s^2\,\cs\,\Bigl(1+\frac x3\Bigr).
\]
The last step uses $3x\le D\,(1+\tfrac x3)$; this inequality is affine in $s$, and at $s=0$ and $s=1$ it reads $\tfrac12x^2-\tfrac56x+2\ge0$ and $\tfrac4{21}x^2-\tfrac{83}{63}x+\tfrac{10}3\ge0$, which hold for all $x$.
Since $s^2\,\cs\le\tfrac4{27}<\tfrac16$, we conclude with~\eqref{eq:affine} that the left-hand side of~\eqref{eq:upper} is at most $Q_0+Q_1\,x$, where
\[
  Q_0:=(\kap+t)\,\frac{C^2}{7}+4m+\frac16,\qquad Q_1:=(\kap+t)\,U^2+m+\frac{s^2\,\cs}{3} .
\]
The right-hand side of~\eqref{eq:upper} is at least $A_0+A_1\,x$, where
\[
  A_0:=\frac{t\,W_1W}{W_t}+\cs\,W,\qquad A_1:=\frac{t\,U_1U}{U_t}+\cs\,W .
\]
Indeed, $U_v/W_v$ is decreasing in $v$ and $s\le t\le1$, so
\[
  \frac{D_1D}{D_t}-\frac{W_1W}{W_t}-x\,\frac{U_1U}{U_t}\;=\;\frac{x\,(W_1U_t-U_1W_t)(U\,W_t-W\,U_t)}{W_t\,U_t\,D_t}\;\ge\;0 .
\]
It remains to show that $A_0\ge Q_0$ and $A_1\ge Q_1$.

\paragraph{The intercept.}
For fixed $s$, the difference $A_0-Q_0$ is concave in $t$, because $t/W_t$ is concave and $Q_0$ is affine in $t$.
So it suffices to consider the two ends of the range $s\le t\le\min\{2s,1\}$.
At $t=s$,
\[
  A_0-Q_0\;=\;\frac{15-69\,s+111\,s^2-8\,s^3}{126}\;\ge\;\frac{15-69\,s+103\,s^2}{126}\;>\;0 .
\]
At $t=1$, which is the upper end if $s\ge\tfrac12$, we have $A_0-Q_0=(s^2+9s-3)/18>0$.
At $t=2s$ with $s\le\tfrac12$, put $y:=4s-1\in[-1,1]$; then
\[
  3024\,W_t\,(A_0-Q_0)\;=\;1100-49\,y-246\,y^2+179\,y^3-4\,y^4\;>\;0 .
\]

\paragraph{The slope.}
For fixed $t$, the difference $A_1-Q_1$ is concave in $s$: $U$ is affine in $s$, and the second derivative in $s$ equals $-\tfrac83-2\,(\kap+t)\bigl(\tfrac{13}{14}\bigr)^2+\tfrac34-\tfrac23+2s<0$.
So it suffices to consider $s=t$ and $s=\tfrac t2$.
At $s=t$,
\[
  A_1-Q_1\;=\;\frac{(1-s)\,(1244\,s^2-749\,s+735)}{2352}\;\ge\;0 .
\]
At $s=\tfrac t2$, use $1/U_t\ge2-U_t$ to get $t/U_t=\tfrac{14}{13}\bigl(\tfrac3{2U_t}-1\bigr)\ge\tfrac32t-\tfrac7{26}$.
With $y:=4s-1\in[-1,1]$ this gives
\[
  A_1-Q_1\;\ge\;\cs\,W+U_1U\,\bigl(3s-\tfrac7{26}\bigr)-Q_1\;=\;\frac{1491+2652\,y+30511\,y^2-10634\,y^3}{489216}\;>\;0 ,
\]
where positivity follows from $y^3\le y^2$ and a negative discriminant.
This proves~\eqref{eq:upper}, and with it \cref{lem:scalar}.\qed

\section{Proof of the Deficit Theorem}\label{app:greedy}

This appendix proves \cref{thm:deficit}, and \cref{lem:ties}, which was used to remove the dependence on the tie-breaking rule.
We use the notation and the conventions of \cref{sec:greedy}.
In addition, for a quantity $Z(t)$ that describes the state after all items with arrival time at most $t$ have been processed, $Z(t^-)$ denotes its left limit, that is, the state just before an arrival at time $t$.
We tacitly restrict attention to the event that all arrival times are distinct and lie in $(0,1)$.

\subsection{How \texorpdfstring{\Greedy{}}{Greedy} behaves}\label{sec:dynamics}

Recall that a buyer is \emph{full} if it has been assigned a heavy edge; its level is then $w_y$ and never changes again.
A pair buyer that is not full is \emph{marked} if it has been assigned a light edge, in which case its level is $\eps$, and \emph{empty} otherwise.
An ordinary buyer that is not full is empty.
The next lemma describes \Greedy{} on $\calI$ completely.
Here and below, ``first'' refers to the priority order~\eqref{eq:priority}.

\begin{lemma}[Dynamics]\label{lem:dynamics}
At all times, the full ordinary buyers are exactly $v_1,\dots,v_F$ for some $F\in\{0,\dots,P\}$.
Moreover, an item that arrives when exactly $F$ ordinary buyers are full acts as follows.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt,topsep=3pt]
  \item\label{dyn:open} \textup{(Gate open.)} If $F<d$, then each of the items $u_r$ with $r>F$ and $z_1,\dots,z_m$ fills $v_{F+1}$.
  \item\label{dyn:supply} \textup{(Gate full.)} If $F\ge d$ and $r>d$, then $u_r$ fills the first empty pair buyer adjacent to it, if there is one.
  Otherwise it fills the first buyer among the marked pair buyers adjacent to it and, in case $r>F$, the buyer $v_{F+1}$; if there is no such buyer, it has no effect.
  \item\label{dyn:blocked} \textup{(Blocked items.)} In the remaining cases, namely if $r\le\min\{F,d\}$, the item $u_r$ has no effect.
  \item\label{dyn:z} \textup{($a$-items.)} If $F\ge d$, then $z_i$ fills the first empty buyer among $a_1,\dots,a_i$ if there is one; otherwise the first marked buyer among them if there is one; otherwise it has no effect.
  \item\label{dyn:heavy} \textup{(Heavy items.)} If $a_i$ is empty, then $h_i$ fills $a_i$. If $a_i$ is marked, then $h_i$ fills $b_i$ if $b_i$ is empty, and $a_i$ otherwise. If $a_i$ is full, then $h_i$ fills $b_i$, unless $b_i$ is full, in which case it has no effect.
  \item\label{dyn:light} \textup{(Light items.)} The item $\ell_i$ marks $a_i$ if $a_i$ is empty; otherwise it marks $b_i$ if $b_i$ is empty; otherwise it has no effect.
\end{enumerate}
\end{lemma}

\begin{proof}
We argue by induction over the arrivals, assuming that the full ordinary buyers are $v_1,\dots,v_F$.
The marginal gain of a heavy edge into a buyer $y$ is $1$ if $y$ is an empty gate buyer or an empty pair buyer, $1-\eps$ if $y$ is an empty reserve buyer or a marked pair buyer, and $0$ if $y$ is full.
The marginal gain of a light edge is $\eps$ if its buyer is empty, and $0$ otherwise.
In~\ref{dyn:open}, $v_{F+1}$ is an empty gate buyer that is joined to the item by a heavy edge; it offers the largest possible gain, and all buyers preceding it are full.
In~\ref{dyn:supply}, the gate is full, so $u_r$ has gain $1$ exactly at the empty pair buyers adjacent to it, and gain $1-\eps$ exactly at the marked pair buyers adjacent to it and at the buyers $v_{F+1},\dots,v_r$, if $r>F$.
In~\ref{dyn:blocked}, all neighbors $v_1,\dots,v_r$ of $u_r$ are full.
In~\ref{dyn:z}, the edges of $z_i$ lead to the gate, which is full, and to $a_1,\dots,a_i$.
In~\ref{dyn:heavy}, $h_i$ has heavy edges of weight $1$ to $a_i\sprec b_i$, with gain $1$ at an empty and $1-\eps$ at a marked buyer.
In~\ref{dyn:light}, $\ell_i$ has light edges to $a_i\sprec b_i$.
In all cases the only ordinary buyer that can be filled is $v_{F+1}$.
\end{proof}

We record four consequences of \cref{lem:dynamics}, in which $F$ denotes the current number of full ordinary buyers.

\begin{corollary}\label{cor:dynamics}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt,topsep=3pt]
  \item\label{cd:counter} $F$ increases by one when an item $u_r$ with $r>F$ arrives and does not fill a pair buyer, and when an item $z_i$ arrives while $F<d$.
  No other arrival changes $F$.
  \item\label{cd:shield} As long as $F<d$, the levels of $a_i$ and $b_i$ are changed only by $h_i$ and $\ell_i$.
  \item\label{cd:strand} As long as $F<3d$, no ordinary item fills a marked $b$-buyer.
  \item\label{cd:stay} As long as $F\ge d$ and some $a$-buyer is not full, no reserve buyer is filled.
\end{enumerate}
\end{corollary}

\begin{proof}
\ref{cd:shield} is read off from the lemma, and so is~\ref{cd:counter}: an item $u_r$ with $r>F$ that does not fill a pair buyer fills $v_{F+1}$, an item $u_r$ with $r\le F$ fills a pair buyer or has no effect, and an item $z_i$ fills $v_{F+1}$ if $F<d$ and no ordinary buyer otherwise.
For~\ref{cd:strand}, an ordinary item adjacent to a $b$-buyer is a final item $u_r$, with $r>3d>F$.
If the gate is open it fills $v_{F+1}$, and otherwise, by~\ref{dyn:supply}, it prefers $v_{F+1}$ to all marked $b$-buyers, because $v_{F+1}$ precedes them.
For~\ref{cd:stay}, only an item $u_r$ with $r>d$ can fill a reserve buyer.
It is adjacent to all $a$-buyers, and by~\ref{dyn:supply} it prefers the empty and the marked ones to $v_{F+1}$.
\end{proof}

Recall that $F(t)$ is the number of full ordinary buyers at time $t$ and $U$ the number of full pair buyers at time~$1$.
Let $\sigma:=\inf\{t:F(t)\ge d\}$ be the \emph{release time}, at which the gate becomes full ($\sigma:=\infty$ if this never happens).

\paragraph{Set-up for the proof.}
For the rest of this appendix we fix $\alpha\in(0,\tfrac1{20}]$ and $\eps$, and consider \Greedy{} with the priority order~\eqref{eq:priority} on $\calI=\calI(P,m,\eps)$, where $m=\lfloor\alpha P\rfloor$ and $P\ge1/\alpha$.
All limits are taken as $P\to\infty$, and since $m\ge\alpha P-1$, a quantity is $o(P)$ if and only if it is $o(m)$.
We write $T_r$ for the arrival time of $u_r$ and, for $i\in[m]$,
\[
  \Tl i:=T_{\ell_i},\qquad \Th i:=T_{h_i},\qquad \Tz i:=T_{z_i}
\]
for the arrival times of the light item, the heavy item, and the $a$-item of pair $i$.
We refer to the ordinary buyers together with the ordinary items as the \emph{triangle}, and to the index $r$ of $u_r$ as its \emph{rank}.
An ordinary item is \emph{diverted} if it fills a pair buyer.

The proof has two parts.
The first concerns the triangle.
We show that, up to an error of $o(P)$, the final number $F(1)$ of full ordinary buyers equals $\gamma P$ plus the value of the units that the pairs add to the triangle, minus the value of the units that they remove from it, where a unit that is added or removed at time $s$ has value $g(s)$.
The second part concerns the pairs: we count these units.

\subsection{The triangle in the limit}\label{sec:triangle}

In the triangular instance, $F$ increases at the arrival of $u_r$ exactly if $r>F$.
The heuristic $F'=P-F$ rests on the fact that the items of every range of ranks arrive at a constant rate, so that about $(P-F(t))\,\dd t$ items of rank larger than $F(t)$ arrive during a short time $\dd t$.
The next lemma makes this precise, simultaneously for all paths that $F$ could take.
For a nondecreasing function $H\colon[0,1]\to[0,P]$ and $t\in[0,1]$, let
\[
  Q_H(t)\;:=\;\bigl|\{r\in[P]:\ T_r\le t,\ r>H(T_r^-)\}\bigr|
\]
be the number of ordinary items that arrive by time $t$ \emph{above the path} $H$.
In the picture of \cref{fig:curves} (left), these are the points $(T_r,r/P)$ to the left of $t$ that lie above the curve $H/P$.

\begin{lemma}[Counting above a monotone path]\label{lem:counting}
There is a random variable $\Delta_P\ge0$, which depends only on the arrival times of the ordinary items and satisfies $\E[\Delta_P]\le9\,P^{3/4}$, such that for every nondecreasing function $H\colon[0,1]\to[0,P]$ and every $t\in[0,1]$,
\[
  \Bigl|\,Q_H(t)-\int_0^t\bigl(P-H(u)\bigr)\,\dd u\,\Bigr|\;\le\;\Delta_P .
\]
\end{lemma}

We stress that $\Delta_P$ bounds the error for all paths $H$ at once.
We may therefore apply the lemma to a path that depends on the arrival times in an arbitrarily complicated way, such as $F$.

\begin{proof}
Let $k:=\lceil P^{1/4}\rceil$, and divide the square $(0,1]^2$ into the $k^2$ cells
\[
  C_{ij}:=\bigl(\tfrac{j-1}{k},\tfrac jk\bigr]\times\bigl(\tfrac{i-1}{k},\tfrac ik\bigr],\qquad i,j\in[k] .
\]
For a set $A\subseteq(0,1]^2$, let $\nu(A)$ be the number of $r\in[P]$ for which the point $(T_r,r/P)$ lies in $A$, and let $\lambda(A)$ be $P$ times the area of $A$.
We define
\[
  \Delta_P\;:=\;\sum_{i,j\in[k]}\bigl|\nu(C_{ij})-\lambda(C_{ij})\bigr|+\frac{4P}{k} .
\]

Let $H$ and $t$ be given, and let $A$ be the set of all $(u,x)\in(0,1]^2$ with $u\le t$ and $x>H(u^-)/P$.
Then $\nu(A)=Q_H(t)$, and $\lambda(A)=\int_0^t(P-H(u))\,\dd u$ because $H$ has at most countably many discontinuities.
Let $A^-$ be the union of the cells that are contained in $A$, and $A^+$ the union of the cells that intersect $A$.
Since $A^-\subseteq A\subseteq A^+$,
\[
  \nu(A^-)-\lambda(A^-)-\lambda(A^+\setminus A^-)\;\le\;\nu(A)-\lambda(A)\;\le\;\nu(A^+)-\lambda(A^+)+\lambda(A^+\setminus A^-) ,
\]
and as $A^-$ and $A^+$ are unions of cells, both $|\nu(A^-)-\lambda(A^-)|$ and $|\nu(A^+)-\lambda(A^+)|$ are at most $\sum_{i,j}|\nu(C_{ij})-\lambda(C_{ij})|$.
It therefore suffices to show that $A^+\setminus A^-$ consists of at most $4k$ cells, each of which has $\lambda(C_{ij})=P/k^2$.
Consider the cells $C_{ij}$ of a column $j$.
If $\tfrac{j-1}k\ge t$, none of them intersects $A$.
At most one column satisfies $\tfrac{j-1}k<t<\tfrac jk$, and it has $k$ cells.
For each of the remaining columns, let $x_j$ and $y_j$ be the infimum and the supremum of $H(u^-)/P$ over $u\in(\tfrac{j-1}k,\tfrac jk]$.
The cell $C_{ij}$ is contained in $A$ if $\tfrac{i-1}k\ge y_j$, and it intersects $A$ only if $\tfrac ik>x_j$.
So the cells of this column that belong to $A^+\setminus A^-$ have $k\,x_j<i<k\,y_j+1$, and there are at most $k\,(y_j-x_j)+2$ of them.
Since $H$ is nondecreasing with values in $[0,P]$, we have $0\le x_1\le y_1\le x_2\le\dots\le y_k\le1$ and hence $\sum_j(y_j-x_j)\le1$.
Altogether, $A^+\setminus A^-$ has at most $k+k+2k=4k$ cells.

It remains to bound the expectation of $\Delta_P$.
The number $\nu(C_{ij})$ is a sum of independent indicator variables, one for each of the $n_i$ integers $r$ with $\tfrac{i-1}k<\tfrac rP\le\tfrac ik$, and each of them equals $1$ with probability $\tfrac1k$.
Since $|n_i-P/k|<1$ and $k\le P$, the expectation of $\nu(C_{ij})$ differs from $\lambda(C_{ij})=P/k^2$ by at most $\tfrac1k$, and its variance is at most $n_i/k\le2P/k^2$.
Hence $\E\,|\nu(C_{ij})-\lambda(C_{ij})|\le\sqrt{2P}/k+1/k$ by the Cauchy--Schwarz inequality, and
\[
  \E[\Delta_P]\;\le\;k\sqrt{2P}+k+\frac{4P}{k}\;\le\;\bigl(2\sqrt2+2+4\bigr)P^{3/4}\;\le\;9\,P^{3/4},
\]
where we used $P^{1/4}\le k\le2P^{1/4}$.
\end{proof}

We now apply the lemma to the path $F$.
By \cref{cor:dynamics}\ref{cd:counter}, the arrivals that increase $F$ are those of the ordinary items $u_r$ with $r>F$ that are not diverted, and those of the $a$-items that arrive while $F<d$.
Accordingly, we call an $a$-item a \emph{deposit} if it fills an ordinary buyer, and we call a diverted item $u_r$ a \emph{withdrawal} if $r$ exceeds the number of full ordinary buyers at its arrival, so that $u_r$ would have filled an ordinary buyer had it not been diverted.
Let $\mathcal D$ and $\mathcal W$ be the sets of arrival times of the deposits and of the withdrawals, respectively, and let $\mathcal D_t:=\mathcal D\cap[0,t]$ and $\mathcal W_t:=\mathcal W\cap[0,t]$.

\begin{lemma}[Deposits and withdrawals]\label{lem:bank}
For every $t\in[0,1]$,
\[
  \Bigl|\,F(t)-P\,(1-e^{-t})-\sum_{s\in\mathcal D_t}e^{s-t}+\sum_{s\in\mathcal W_t}e^{s-t}\,\Bigr|\;\le\;2\Delta_P .
\]
In particular, since $g(s)=e^{s-1}$,
\[
  \Bigl|\,F(1)-\gamma P-\sum_{s\in\mathcal D}g(s)+\sum_{s\in\mathcal W}g(s)\,\Bigr|\;\le\;2\Delta_P .
\]
\end{lemma}

\begin{proof}
The items counted by $Q_F(t)$ are the ordinary items $u_r$ that arrive by time $t$ and whose rank exceeds the number of full ordinary buyers at their arrival.
By \cref{cor:dynamics}\ref{cd:counter}, each of them increases $F$ by one unless it is diverted, that is, unless it is a withdrawal, and the only other arrivals that change $F$ are the deposits.
Hence $F(t)=Q_F(t)+|\mathcal D_t|-|\mathcal W_t|$.
By \cref{lem:counting} with $H=F$, the function $\rho(t):=Q_F(t)-\int_0^t(P-F(u))\,\dd u$ satisfies $|\rho(t)|\le\Delta_P$ for all $t$, and
\begin{equation}\label{eq:volterra}
  F(t)\;=\;\int_0^t\bigl(P-F(u)\bigr)\,\dd u+N(t)\qquad\text{for all }t\in[0,1],
\end{equation}
where $N(t):=|\mathcal D_t|-|\mathcal W_t|+\rho(t)$.
We solve this equation for $F$.
The function $I(t):=\int_0^tF(u)\,\dd u$ is Lipschitz, and by~\eqref{eq:volterra} it satisfies $I'(t)=Pt-I(t)+N(t)$ for almost every $t$.
Thus $\frac{\dd}{\dd t}\bigl(e^tI(t)\bigr)=e^t\bigl(Pt+N(t)\bigr)$ and $I(t)=\int_0^te^{u-t}\bigl(Pu+N(u)\bigr)\,\dd u$.
Inserting this into~\eqref{eq:volterra}, which reads $F(t)=Pt-I(t)+N(t)$, and using $\int_0^tu\,e^{u-t}\,\dd u=t-1+e^{-t}$, we obtain
\[
  F(t)\;=\;P\,(1-e^{-t})+N(t)-\int_0^te^{u-t}N(u)\,\dd u .
\]
A deposit at a time $s\le t$ contributes $1-\int_s^te^{u-t}\,\dd u=e^{s-t}$ to the last two terms, a withdrawal at time $s\le t$ contributes $-e^{s-t}$, and the contribution of $\rho$ is at most $(1+\int_0^te^{u-t}\,\dd u)\,\Delta_P\le2\Delta_P$ in absolute value.
\end{proof}

Thus a unit that is added to the triangle at time $s$ is worth only $g(s)$ at time $1$, because a fuller triangle fills more slowly, and for the same reason a unit that is removed at time $s$ costs only $g(s)$.
Two immediate consequences will be useful.
First, there are at most $m$ deposits, so
\begin{equation}\label{eq:crude}
  F(1)\;\le\;\gamma P+m+2\Delta_P .
\end{equation}
Second, there are at most $m$ deposits and at most $2m$ withdrawals, and $0\le U\le2m$, so that $|F(1)+U-\gamma P|\le3m+2\Delta_P$.
The pairs can therefore change the outcome by $O(m)$ only, which is why we need a number of pairs proportional to $P$ in order to lower the ratio of \Greedy{} by a constant.

\subsection{The typical event}\label{sec:good}

Let
\[
  w:=10\,\alpha\qquad\text{and}\qquad\eta:=P^{-1/8} .
\]
We call the time interval $(\tau,\tau+w]$ the \emph{window}; it is long enough for the final items to fill the pairs after the release, and $\tau+w<1$.
The number $\eta$ is a margin of error for the release time, which tends to $0$, but slowly enough to dominate the fluctuations of $F$.
Let $\calG$ be the event that the following three conditions hold.
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=*,itemsep=1pt,topsep=3pt]
  \item\label{G:gate} $\tau-\eta<\sigma\le\tau+\eta$.
  \item\label{G:prefix} $F(1)<3d$.
  \item\label{G:final} At least $2m$ final items arrive during the interval $(\tau+\eta,\tau+w]$.
\end{enumerate}

\begin{lemma}\label{lem:good-prob}
$\Pr[\calG^{\,c}]\to0$ as $P\to\infty$.
\end{lemma}

\begin{proof}
For $t\in[0,1]$ let $X_t:=\sum_{i:\,\Tz i\le t}e^{\Tz i-t}$.
This is a sum of $m$ independent random variables with values in $[0,1]$, so its variance is at most $m$, and $\E[X_t]=m\int_0^te^{s-t}\,\dd s=m\,(1-e^{-t})$.
Let
\[
  \Xi\;:=\;2\Delta_P+\bigl|X_{\tau-\eta}-\E[X_{\tau-\eta}]\bigr|+\bigl|X_{\tau+\eta}-\E[X_{\tau+\eta}]\bigr| .
\]
Then $\E[\Xi]\le18\,P^{3/4}+2\sqrt m$ by \cref{lem:counting}, while $\eta P=P^{7/8}$, so $\Pr[\Xi\ge\eta P/4]\to0$ by Markov's inequality.
Let $P$ be so large that $\eta\le\alpha/4$ and $\eta P\ge60$.
We show that~\ref{G:gate} and~\ref{G:prefix} hold whenever $\Xi<\eta P/4$.

For the lower bound in~\ref{G:gate}, let $t:=\tau-\eta$.
Every deposit is the arrival of an $a$-item, so \cref{lem:bank} gives $F(t)\le P(1-e^{-t})+X_t+2\Delta_P\le(P+m)(1-e^{-t})+\Xi$.
As $e^{-t}=\tfrac34e^{\eta}\ge\tfrac34(1+\eta)$, this yields
\[
  F(\tau-\eta)\;<\;\frac{P+m}{4}-\frac34\,\eta P+\frac14\,\eta P\;\le\;\frac{P+m}{4}-1\;<\;d ,
\]
and hence $\sigma>\tau-\eta$.
For the upper bound, suppose that $\sigma>t:=\tau+\eta$.
Then the gate is not full until time $t$, so until then no item is diverted by \cref{cor:dynamics}\ref{cd:shield}, and every $a$-item is a deposit by \cref{lem:dynamics}\ref{dyn:open}.
Now \cref{lem:bank} gives $F(t)\ge P(1-e^{-t})+X_t-2\Delta_P\ge(P+m)(1-e^{-t})-\Xi$.
As $e^{-t}=\tfrac34e^{-\eta}\le\tfrac34(1-\tfrac\eta2)$, we get $F(\tau+\eta)>\tfrac{P+m}4+\tfrac38\eta P-\tfrac14\eta P\ge d$, which contradicts $\sigma>\tau+\eta$.

For~\ref{G:prefix}, note that $2\Delta_P\le\Xi<\eta P/4<P/100$ because $\eta\le\alpha/4\le\tfrac1{80}$, and that $P\ge\eta P\ge60$.
Together with~\eqref{eq:crude}, $\gamma<0.64$ and $m\le P/20$, this gives $F(1)<0.7\,P\le\tfrac34(P+m)-3<3d$.

For~\ref{G:final}, recall that the final items are the $P-3d$ items $u_r$ with $r>3d$.
The number of them that arrive during $(\tau+\eta,\tau+w]$ is binomially distributed with mean
\[
  (P-3d)(w-\eta)\;\ge\;\frac{P-3m}{4}\cdot\frac{39\,\alpha}{4}\;\ge\;\frac{17\cdot39}{320}\,\alpha P\;>\;2m+0.07\,\alpha P
\]
and with variance at most $P$.
By Chebyshev's inequality, it is less than $2m$ with probability at most $P/(0.07\,\alpha P)^2$, which tends to $0$.
\end{proof}

\subsection{The pairs}\label{sec:pairs}

We now describe the fate of the pairs on the event $\calG$ in terms of two random variables that depend only on the arrival times of the items $h_i$, $\ell_i$, and $z_i$.
Let $J:=(\tau-\eta,\tau+w]$, an interval that on $\calG$ contains all times from the release to the end of the window, and let
\begin{align*}
  S&:=\bigl|\{i\in[m]:\ \Th i<\Tl i<\tau-\eta\}\bigr| ,\\
  K&:=\bigl|\{i\in[m]:\ \Th i\le\tau+w\}\bigr|+\bigl|\{i\in[m]:\ \Tl i\in J\}\bigr|+\bigl|\{i\in[m]:\ \Tz i\in J\}\bigr| .
\end{align*}
The first counts pairs that are \emph{stranded} before the release: their buyer $b_i$ is marked after its heavy item has arrived.
The second bounds the number of pair buyers that are filled without diverting an item from the triangle: in the idealized calculation of \cref{sec:calc} these are the buyers filled by the heavy items that arrive before the release, and $K$ allows in addition for one such buyer for every item $h_i$, $\ell_i$, or $z_i$ that arrives while the pairs are being filled.

\begin{lemma}[The pairs]\label{lem:pairs}
On the event $\calG$ the following hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt,topsep=3pt]
  \item\label{pairs:dep} Every deposit is an $a$-item that arrives by time $\tau+\eta$.
  \item\label{pairs:U} $U\le2m-S$.
  \item\label{pairs:div} At least $U-K$ items are diverted, and every diverted item is a withdrawal that arrives after time $\tau-\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{pairs:dep}
By \cref{cor:dynamics}\ref{cd:counter}, a deposit arrives while $F<d$, hence not after time $\sigma\le\tau+\eta$.

\ref{pairs:U}
Let $i$ be a pair with $\Th i<\Tl i<\tau-\eta$; these two arrivals precede the release by~\ref{G:gate}.
By \cref{cor:dynamics}\ref{cd:shield}, until the release the buyers $a_i$ and $b_i$ are affected by $h_i$ and $\ell_i$ only.
So $h_i$ finds both buyers empty and fills $a_i$, and then $\ell_i$ marks $b_i$, by \cref{lem:dynamics}\ref{dyn:heavy} and~\ref{dyn:light}.
From then on $b_i$ remains marked: its heavy item has arrived, $a$-items are not adjacent to it, and no ordinary item fills it by \cref{cor:dynamics}\ref{cd:strand} and~\ref{G:prefix}.
Thus each of these $S$ pairs has a buyer that is not full at time $1$.

\ref{pairs:div}
Call a pair buyer \emph{open} if it is empty, or if it is a marked $a$-buyer.
A buyer that is not open never becomes open, since levels do not decrease.
Moreover, a final item that arrives after the release while some buyer is open fills an open buyer.
Indeed, it is adjacent to all pair buyers, so by \cref{lem:dynamics}\ref{dyn:supply} it fills the first empty pair buyer if there is one; otherwise it chooses the first buyer among the marked pair buyers and possibly $v_{F+1}$, and since $F\ge d$, the marked $a$-buyers precede all other candidates.
By~\ref{G:gate} and~\ref{G:final}, at least $2m$ final items arrive during $(\sigma,\tau+w]$, and each of them lowers the number of open buyers by one as long as there are any.
As there are only $2m$ pair buyers, from time $\tau+w$ on no buyer is open: all $a$-buyers are full, and every $b$-buyer is full or marked.

Every pair buyer that is full at time $1$ was filled exactly once, by a heavy item, by an $a$-item, or by a diverted item.
We claim that at most $K$ pair buyers are filled by heavy items and $a$-items, which implies that at least $U-K$ items are diverted.
An $a$-item $z_i$ that fills an $a$-buyer arrives after the release, as it would fill a gate buyer otherwise, and not after time $\tau+w$, from which on all $a$-buyers are full; so $\Tz i\in J$.
A heavy item fills at most one buyer.
Suppose that $h_i$ fills a buyer although $\Th i>\tau+w$.
At its arrival $a_i$ is full and $b_i$ is marked, and $b_i$ was already marked at time $\tau+w$, so $\Tl i\le\tau+w$.
When $\ell_i$ marked $b_i$, the buyer $a_i$ was not empty and therefore full, although $h_i$ had not arrived.
By \cref{cor:dynamics}\ref{cd:shield} this is impossible before the release, so $\sigma<\Tl i\le\tau+w$ and hence $\Tl i\in J$.
This proves the claim.

Finally, let $u_r$ be a diverted item, and let $x$ be the number of full ordinary buyers at its arrival.
By \cref{cor:dynamics}\ref{cd:shield} it arrives after the release, hence after time $\tau-\eta$, and $r>d$ because $u_r$ is adjacent to a pair buyer.
If $u_r$ fills an $a$-buyer, then some $a$-buyer has not been full since the release, so no reserve buyer has been filled by \cref{cor:dynamics}\ref{cd:stay}, and $x=d<r$.
If $u_r$ fills a $b$-buyer, it is a final item, and $r>3d>x$ by~\ref{G:prefix}.
In both cases $u_r$ is a withdrawal.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:deficit}}{the Deficit Theorem}}\label{sec:proof-deficit}

Let $Y:=\sum_{i:\,\Tz i\le\tau+\eta}g(\Tz i)$.
On the event $\calG$, \cref{lem:bank,lem:pairs} and the monotonicity of $g$ give
\[
  F(1)\;\le\;\gamma P+\sum_{s\in\mathcal D}g(s)-\sum_{s\in\mathcal W}g(s)+2\Delta_P\;\le\;\gamma P+Y-g(\tau-\eta)\,(U-K)+2\Delta_P ,
\]
and adding $U$, which is at most $2m-S$, we obtain
\[
  F(1)+U\;\le\;\Phi\;:=\;\gamma P+Y+\bigl(1-g(\tau-\eta)\bigr)(2m-S)+g(\tau-\eta)\,K+2\Delta_P .
\]
In general, $F(1)+U\le\gamma P+3m+2\Delta_P$ by~\eqref{eq:crude}, while $\Phi\ge\gamma P+2\Delta_P$.
Hence $\E[F(1)+U]\le\E[\Phi]+3m\cdot\Pr[\calG^{\,c}]$, and the last term is $o(m)$ by \cref{lem:good-prob}.
The random variables $Y$, $S$, and $K$ are sums over the pairs of functions of independent uniform arrival times, so that, as $\eta\to0$,
\[
  \E[Y]=m\int_0^{\tau+\eta}g(t)\,\dd t=m\int_0^{\tau}g(t)\,\dd t+o(m),\qquad
  \E[S]=m\,\frac{(\tau-\eta)^2}{2}=m\,\frac{\tau^2}{2}-o(m),
\]
and $\E[K]=m\,(\tau+3w+2\eta)=m\,(\tau+3w)+o(m)$.
Moreover, $g(\tau-\eta)=g(\tau)-o(1)$, and $\E[\Delta_P]\le9P^{3/4}=o(m)$.
Therefore
\begin{align*}
  \E\bigl[F(1)+U\bigr]
  &\le\gamma P+m\Bigl[\int_0^\tau g(t)\,\dd t+\bigl(1-g(\tau)\bigr)\Bigl(2-\frac{\tau^2}{2}\Bigr)+g(\tau)\,(\tau+3w)\Bigr]+o(m)\\
  &=\gamma P+m\Bigl[2\gamma-D(\tau)+\frac{40\,\alpha}{e}\Bigr]+o(m),
\end{align*}
where the equality uses the identity~\eqref{eq:D-alt} and $3w\,g(\tau)=30\,\alpha\cdot\tfrac4{3e}=40\alpha/e$.
Since $\gamma V=\gamma P+2\gamma m$, this is the claim of \cref{thm:deficit}.\qed

\subsection{Removing ties}\label{app:ties}

To free \cref{thm:greedy} from the priority order, we let the weights themselves enforce it.
Let $\tilde\calI=\tilde\calI(P,m,\eps)$ be the following perturbation of $\calI=\calI(P,m,\eps)$.
Choose numbers $\xi_y\in(0,\eps/4)$, one for each buyer $y$, that are strictly decreasing along the priority order~\eqref{eq:priority}.
A heavy edge into a buyer $y$ receives the new weight $1+2\xi_y$ if $y$ is a gate buyer or a pair buyer, and $1-\eps+\xi_y$ if $y$ is a reserve buyer.
A light edge into a buyer $y$ receives the new weight $\eps+\xi_y$.
The weights of $\tilde\calI$ are at least as large as those of $\calI$, so that $\OPT(\tilde\calI)\ge\OPT(\calI)$, and the weight of every heavy edge is still determined by its buyer.

\begin{lemma}[Removing ties]\label{lem:ties}
Run \Greedy{} on $\tilde\calI$ with an arbitrary tie-breaking rule, and \Greedy{} on $\calI$ with the priority order~\eqref{eq:priority}, using the same arrival order.
Then \Greedy{} on $\tilde\calI$ never faces a tie between two positive marginal gains, and the two runs assign every item to the same buyer.
In particular, $\ALG(\tilde\calI)\le\ALG(\calI)+\eps V/2$.
\end{lemma}

\begin{proof}
By induction over the arrivals, every buyer $y$ is in the same state in both runs, and its level in $\tilde\calI$ is $0$ if it is empty, $\eps+\xi_y$ if it is marked, and the new weight of its heavy edges if it is full.
In $\tilde\calI$, the marginal gain of a heavy edge into $y$ is therefore $1+2\xi_y$ if $y$ is an empty gate buyer or an empty pair buyer, $1-\eps+\xi_y$ if $y$ is an empty reserve buyer or a marked pair buyer, and $0$ if $y$ is full; the marginal gain of a light edge into $y$ is $\eps+\xi_y$ if $y$ is empty, and $0$ otherwise.
Since $0<\xi_y<\eps/4$ and $\eps\le\tfrac14$, these three kinds of positive gains lie in the disjoint intervals $(1,\,1+\tfrac\eps2)$, $(1-\eps,\,1-\tfrac34\eps)$, and $(\eps,\,\tfrac54\eps)$, and within each kind they are strictly decreasing along the priority order.
Hence the positive gains of an arriving item are pairwise distinct, and the largest is attained at the first buyer of the best available kind.
This is precisely the buyer that \Greedy{} chooses on $\calI$, where the three kinds of gains are $1$, $1-\eps$, and $\eps$, and ties are broken by priority.
Finally, the level of a buyer $y$ in $\tilde\calI$ exceeds its level in $\calI$ by at most $2\xi_y<\eps/2$.
\end{proof}

\section{Below \texorpdfstring{$3/5$}{3/5}}\label{app:strong}

This appendix is devoted to \cref{thm:greedy-strong}.
It has three parts.
\Cref{sec:d-bank,sec:d-pair,sec:d-many} describe the instances and compute the ratio of \Greedy{} on them in an idealized model of the limit of large instances; the result is a number $R(\mu)$ that depends on a \emph{profile} $\mu$, the distribution of the planted pairs over their parameters.
\Cref{sec:d-profile} gives an explicit profile with $R(\mu)<0.5998$.
\Cref{sec:d-test,sec:d-graph,sec:d-outline} explain how the idealized ingredients are realized by finite edge-weighted graphs in random order, and outline the proof that these graphs attain the limit.
As announced in the introduction, this last part is an outline and not a complete proof.

We keep the conventions of \cref{sec:greedy}: arrival times, levels, the function $g(t)=e^{t-1}$, and $\gamma=1-1/e$.
Otherwise the notation of this appendix is self-contained; in particular, the letters $u$, $p$, $v$, and $s$ now denote times.

\subsection{The triangle as a bank}\label{sec:d-bank}

The instances again consist of a triangle and of pairs, but now the pairs are planted everywhere in the triangle.
The triangle has $N$ buyers and $N$ items, which we call \emph{native}.
Unless stated otherwise, the native item of \emph{rank} $r\in[N]$ is adjacent to the native buyers of rank at most $r$, and among those that are not full it prefers the one of smallest rank.
The first native buyer that is not full is the \emph{frontier buyer}.
We say that the frontier has \emph{passed} the ranks before it, that it \emph{reaches} a buyer at the moment at which it passes the preceding rank, and we write $x(t)$ for the fraction of the native ranks that it has passed by time $t$, in the limit $N\to\infty$.
A native item fills the frontier buyer if its rank has not been passed, so $x'=1-x$ in the bare triangle.

Pairs interfere with this process in two ways.
A \emph{deposit} is a unit by which the frontier advances without using a native item: the frontier reaches a native buyer that is already full, or an item that is not native fills the frontier buyer.
A \emph{withdrawal} is a native item whose rank has not been passed and which nevertheless does not fill the frontier buyer.
If deposits and withdrawals occur at rates $f^+(t)\,N$ and $f^-(t)\,N$, then
\begin{equation}\label{eq:d-bank}
  x'=1-x+f^+-f^-,\quad x(0)=0,\qquad\text{and hence}\qquad x(1)\;=\;\gamma+\int_0^1g(t)\,\bigl(f^+(t)-f^-(t)\bigr)\,\dd t .
\end{equation}
This is the accounting rule~\eqref{eq:bank-heuristic}, which we proved for the instance of \cref{sec:greedy} in \cref{lem:bank}: a unit that is added to or removed from the triangle at time $t$ changes the final number of full native buyers by $g(t)$.
Two features of the rule drive the construction.
First, a deposit is booked when the frontier \emph{reaches} the buyer, not when the buyer was filled.
Second, $g$ is increasing, so \Greedy{} benefits from deposits that are booked late and from withdrawals that are booked early; the adversary wants the opposite.

It is useful to have a yardstick for $1-1/e$.
Suppose that we add to the triangle one item and one buyer that behave ``fairly'': the item, if it arrives at a time $t<s$, fills the frontier buyer, which is a deposit booked at time $t$, and the buyer is filled at time $s$ by a native item, which is a withdrawal.
Then $\OPT$ grows by $1$, and by~\eqref{eq:d-bank} the expected value of \Greedy{} grows by
\begin{equation}\label{eq:d-yardstick}
  \int_0^sg(t)\,\dd t+\bigl(1-g(s)\bigr)\;=\;\gamma\qquad\text{for every }s\in[0,1] .
\end{equation}
This is the credit argument of \cref{sec:gadget} in another guise, with $g(t)$ for the item and $1-g(s)$ for the buyer.
Every pair below adds one unit to $\OPT$, and it is designed to return less than $\gamma$ to \Greedy.

\subsection{One pair}\label{sec:d-pair}

A pair consists of two buyers and two items, and it has a \emph{label} $s\in[0,T]$, where $T<1$ is fixed.
\begin{itemize}[leftmargin=*,itemsep=1pt,topsep=3pt]
\item The \emph{final buyer} $a$ is a native buyer: the one that the frontier reaches at time $s$.
\item The \emph{partner} $b$ is a new buyer, and the \emph{heavy item} $h$ is a new item.
\item $z$ denotes the native item that has the same rank as $a$.
\end{itemize}
The optimum can match $z$ to $a$ and $h$ to $b$, so every pair adds one unit to $\OPT$.
A pair may also have an \emph{early buyer} $a'$, a native buyer that the frontier reaches at a time $u<s$.
No native buyer is the final or early buyer of two pairs; we call these buyers \emph{designated}.
A pair has three parameters besides its label, and we call
\[
  \theta=(u,p,v,s),\qquad 0\le u\le p\le v\le s\le T,
\]
its \emph{type}.
The type determines the neighbors of $h$ and $z$, and their preferences among the neighbors that are not full, as follows.
\begin{itemize}[leftmargin=*,itemsep=1pt,topsep=3pt]
\item The heavy item $h$ prefers, in this order: its early buyer $a'$, if the pair has one ($u>0$); the native buyers that the frontier reaches by time $p$, smallest rank first; its final buyer $a$; the other native buyers of rank below that of $a$, smallest rank first; and last its partner $b$.
\item The item $z$ is adjacent to the native buyers that the frontier reaches by time $v$, with the usual preference for small ranks, and to $a$, which it prefers least.
For $v=s$ this is the row of an ordinary native item.
\end{itemize}
The partner $b$ is in addition adjacent to certain native items, its \emph{supplies}, which are described in \cref{sec:d-many}.
Finally, every pair carries a \emph{test}: a gadget of light items that raises the level of $b$ to a value $J$ just before time $s$ if $a$ is full at that moment, and at time $u$ if $a'$ is full at that moment.
We then say that $b$ is \emph{blocked}.
The level $J$ is small, but it is large enough that no supply ever fills a blocked partner.
The heavy item does fill its blocked partner if all its other neighbors are full.
The test is constructed in \cref{sec:d-test}.

\paragraph{The idealized model.}
Throughout \cref{sec:d-pair,sec:d-many,sec:d-profile} we compute in the limit $N\to\infty$, in which all proportions follow their expectations, and we make three assumptions, whose realization is the subject of \cref{sec:d-test,sec:d-graph,sec:d-outline}: every test gives the correct answer and takes no time; a partner with label $s$ that is not blocked is filled by one of its supplies at time $s$; and the frontier reaches the designated buyers $a'$ and $a$ of a pair at the times $u$ and $s$, in each case immediately after the test.

\begin{figure}[t]
\centering
% Figure: what the two items h and z of a pair of type (u,p,v,s) do, by their arrival time.
% Drawn for u = 0.14, p = 0.38, v = 0.60, s = 0.80.
\begin{tikzpicture}[x=10.6cm,y=1cm,font=\footnotesize,
  seg/.style={draw=black!55,line width=0.4pt},
  lab/.style={font=\footnotesize,align=center,inner sep=1pt}]
\def\u{0.14}\def\p{0.38}\def\v{0.60}\def\s{0.80}
\def\hh{0.8}  % bar height
\newcommand{\bseg}[6]{% x0, x1, y, fill, text, text style
  \fill[#4] (#1,#3) rectangle (#2,#3+\hh);
  \draw[seg] (#1,#3) rectangle (#2,#3+\hh);
  \node[lab,#6] at ({(#1+#2)/2},#3+\hh/2) {#5};
}
% ---------- guide lines (drawn first, so that the bars cover them) ----------
\foreach \x in {\u,\p} {\draw[black!45,densely dotted,line width=0.4pt] (\x,0.42) -- (\x,2.95);}
\draw[black!45,densely dotted,line width=0.4pt] (\v,0.42) -- (\v,1.9);
\draw[black!70,densely dashed,line width=0.5pt] (\s,0.42) -- (\s,3.1);
% ---------- the heavy item ----------
\node[anchor=east,font=\small] at (-0.02,2.4) {$h$};
\bseg{0}{\u}{2.0}{lightc!35}{fills $a'$}{}
\bseg{\u}{\p}{2.0}{unitc!12}{fills the\\[-1pt]frontier buyer}{}
\bseg{\p}{\s}{2.0}{unitc!30}{fills $a$\\[-1pt]{\scriptsize (falls back if $z$ has filled $a$)}}{}
\bseg{\s}{1}{2.0}{partc!22}{fills $b$ if $b$\\[-1pt]is blocked}{}
\draw[lightc!80!black,line width=1.8pt] (\u,2.0+\hh) -- (\p,2.0+\hh);
% ---------- the native item z ----------
\node[anchor=east,font=\small] at (-0.02,1.4) {$z$};
\bseg{0}{\v}{1.0}{unitc!12}{fills the frontier buyer}{}
\bseg{\v}{\s}{1.0}{badc!22}{fills $a$,\\[-1pt]or is lost}{}
\bseg{\s}{1}{1.0}{wastec}{wasted}{text=black!60}
\draw[badc,line width=1.8pt] (\v,1.0) -- (\s,1.0);
% ---------- axis ----------
\draw[-{Stealth[length=1.6mm]},black!65,line width=0.5pt] (0,0.35) -- (1.03,0.35);
\foreach \x/\l in {0/0,\u/u,\p/p,\v/v,\s/s,1/1} {
  \draw[black!65] (\x,0.42) -- (\x,0.28);
  \node[below=1pt] at (\x,0.28) {$\l$};
}
\node[anchor=west,text=black!65] at (1.035,0.35) {arrival time};
\node[anchor=south,font=\scriptsize,align=center,text=black!75] at (\s,3.08) {time $s$: the test reads $a$, the sweep\\[-1pt]reaches $b$, the frontier reaches $a$};
% ---------- annotations at the right ----------
\node[anchor=west,align=left,text=lightc!60!black] at (1.035,2.4) {\textbf{ordinary window}\\[-1pt]$(u,p)$ of $h$};
\node[anchor=west,align=left,text=badc!85!black] at (1.035,1.4) {\textbf{private window}\\[-1pt]$(v,s)$ of $z$};
\end{tikzpicture}
\caption{What the items $h$ and $z$ of a pair of type $(u,p,v,s)$ do, as a function of their arrival times. The two marked stretches are the \emph{ordinary window} of $h$, in which $h$ behaves like a native item, and the \emph{private window} of $z$, in which $z$ can only go to $a$. For $u=p=0$ and $v=s$ the pair is \emph{plain}: $h$ fills $a$ if it arrives before $s$, and $z$ is an ordinary native item.}
\label{fig:pair-windows}
\end{figure}

\paragraph{What the two items do.}
Let $H$ and $Z$ be the arrival times of $h$ and $z$; see \cref{fig:pair-windows}.
Before the frontier arrives, a designated buyer can only be filled by an item of its own pair: every other item that is adjacent to it prefers the frontier buyer.
\begin{itemize}[leftmargin=*,itemsep=1pt,topsep=3pt]
\item If $H<u$, then $h$ fills $a'$.
From time $u$ on, $a'$ is full.
If $u<H<p$, the frontier buyer is among the buyers of the second group on the list of $h$, and $h$ fills it, like a native item.
We call $(u,p)$ the \emph{ordinary window} of $h$.
If $p<H<s$, then $h$ fills $a$; if $z$ has filled $a$ before, $h$ \emph{falls back} to the frontier buyer.
If $H>s$, all native neighbors of $h$ are full, and $h$ fills $b$ unless $b$ is full.
\item If $Z<v$, then $z$ fills the frontier buyer, like every native item.
If $v<Z<s$, all neighbors of $z$ other than $a$ have been passed; $z$ fills $a$ if $a$ is not full, and is lost otherwise.
We call $(v,s)$ the \emph{private window} of $z$, and write $\nu:=1-(s-v)$ for the probability that $z$ misses it.
If $Z>s$, then $z$ is wasted, like every native item whose rank has been passed.
\end{itemize}
The condition $p\le v$ ensures that an item $h$ that arrives during the private window of $z$ tries $a$ first.
\Cref{tab:d-cases} lists the eight cases.
Three probabilities enter the calculation:
\begin{equation}\label{eq:d-probs}
\begin{aligned}
  \pi_w(\theta)&:=\Pr\bigl[b\text{ is filled by a supply}\bigr]&&=\;(1-s+p-u)\,\nu,\\
  \pi_b(\theta)&:=\Pr\bigl[b\text{ is full at time }1\bigr]&&=\;1-s+(p-u)\,\nu,\\
  \pi_a(\theta)&:=\Pr\bigl[a\text{ is full when the frontier reaches it}\bigr]&&=\;1-(1-s+p)\,\nu .
\end{aligned}
\end{equation}
Indeed, $b$ is not blocked at time $s$ exactly if $H\in(u,p)\cup(s,1)$ and $Z\notin(v,s)$; it ends up full if it is not blocked, or if $H>s$; and $a$ is full at time $s$ exactly if $H\in(p,s)$ or $Z\in(v,s)$.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{6.3cm}>{\raggedright\arraybackslash}p{6.9cm}@{}}
\toprule
 & $Z\notin(v,s)$ \quad (probability $\nu$) & $Z\in(v,s)$ \quad (probability $1-\nu$)\\
\midrule
$H<u$ & $h$ fills $a'$. The partner $b$ is blocked and remains stranded. & $h$ fills $a'$, and $z$ fills $a$. $b$ is blocked and remains stranded.\\
$u<H<p$ & $h$ fills the frontier buyer. $b$ is not blocked and is filled by a supply. & $h$ fills the frontier buyer, and $z$ fills $a$. $b$ is blocked and remains stranded.\\
$p<H<s$ & $h$ fills $a$. $b$ is blocked and remains stranded. & The first of the two fills $a$; the other is lost ($z$) or fills the frontier buyer ($h$). $b$ is blocked and remains stranded.\\
$H>s$ & $b$ is not blocked and is filled by a supply. $h$ is wasted. & $z$ fills $a$. $b$ is blocked, and $h$ fills it.\\
\bottomrule
\end{tabular}
\caption{The fate of a pair of type $(u,p,v,s)$, by the arrival times $H$ and $Z$ of its items $h$ and $z$. A buyer $a$ that is not filled by $h$ or $z$ is filled when the frontier reaches it, at time $s$.}
\label{tab:d-cases}
\end{table}

\paragraph{The return of a pair.}
By~\eqref{eq:d-bank}, the expected contribution of a pair to the final value of \Greedy{} is
\begin{equation}\label{eq:d-G}
  G(\theta)\;:=\;\underbrace{u\,g(u)}_{\text{deposit at }a'}
  +\underbrace{\int_u^pg(t)\,\dd t}_{h\text{ as an ordinary item}}
  +\underbrace{(\pi_a-\pi_w)\,g(s)}_{\substack{\text{deposit at }a,\\\text{withdrawal for }b}}
  -\underbrace{\int_v^s(1-t+v)\,g(t)\,\dd t}_{\text{the row of }z}
  +\underbrace{\pi_b\vphantom{\int}}_{\text{the partner}} ,
\end{equation}
where $\int_u^pg=g(p)-g(u)$ and $\int_v^s(1-t+v)\,g(t)\,\dd t=(1+\nu)\,g(s)-2\,g(v)$.
The first three terms are bookings in the sense of \cref{sec:d-bank}: $a'$ is full when the frontier reaches it, at time $u$, with probability $u$; an item $h$ that arrives during its ordinary window makes a deposit that is booked on arrival; $a$ is full when the frontier reaches it, at time $s$, with probability $\pi_a$; and the supply that fills $b$, with probability $\pi_w$, is withdrawn at time $s$.
The fourth term accounts for the shortened row of $z$.
An ordinary native item of this rank that arrives at a time $t\in(v,s)$ would fill the frontier buyer, and $z$ does not: this is a withdrawal at time $t$.
In return, an item $h$ that arrives at time $t\in(v,s)$ falls back to the frontier buyer if $z$ has arrived during $(v,t)$, which has probability $t-v$: this is a deposit at time $t$.
We call
\[
  \delta(\theta)\;:=\;\gamma-G(\theta)
\]
the \emph{deficit} of the pair.
The accompanying script \checkscript{verify_profile.py} compares~\eqref{eq:d-G} with a direct integration of the gains of \Greedy{} over the eight cases of \cref{tab:d-cases}.

\paragraph{What the parameters do.}
For a \emph{plain} pair, $\theta=(0,0,s,s)$, we get $G=s\,g(s)+(1-s)(1-g(s))$ and
\begin{equation}\label{eq:d-plain}
  \delta(0,0,s,s)\;=\;\underbrace{s\,\bigl(1-g(s)\bigr)}_{\text{loss from stranded partners}}\;-\;\underbrace{\int_0^st\,g(t)\,\dd t}_{\text{gain from early heavy items}} .
\end{equation}
This is the deficit~\eqref{eq:D} of \cref{sec:calc} with the time $s$ in place of $\tau$ and the stranding probability $s$ in place of $\tau^2/2$: the partner is now stranded whenever $h$ arrives before time $s$, and not only if a single light item happens to arrive in between.
The loss is now linear in $s$ whereas the gain is still quadratic, and the deficit is as large as $0.142$, at $s\approx0.41$; it is positive up to $s\approx0.74$.
The second term of~\eqref{eq:d-plain} is what \Greedy{} gains from the fact that the deposit of an early $h$ is booked late, at time $s$ instead of the arrival time of $h$.
The other three parameters attack this term, each at a price.
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item \emph{The early buyer.}
An item $h$ that arrives before $u$ makes its deposit at $a'$, where it is booked at time $u$.
For $\theta=(u,u,s,s)$ this lowers the return by $u\,(g(s)-g(u))$; for example, the deficit of a pair with $s=0.7$ rises from $0.036$ to $0.113$ for $u=0.38$.
The price is a native rank: the buyer $a'$ cannot be the final buyer of another pair.
\item \emph{The private window of $z$.}
If $h$ fills $a$ and $z$ arrives during its window, \Greedy{} loses an item as well as a buyer.
In exchange, if $z$ fills $a$ and $h$ arrives after time $s$, then $b$ is blocked without need, and $h$ fills it.
To first order in the length of the window, the return changes by $(1-2s)\,g(s)\,(s-v)$, so a private window pays at the labels $s>\frac12$; for $s=0.7$ and $v=0.55$ the deficit rises from $0.036$ to $0.064$.
\item \emph{The ordinary window of $h$.}
An item $h$ that arrives during $(u,p)$ makes a deposit that is booked at once.
But it leaves no trace at $a'$ or $a$, so the test does not block $b$ on its account.
On this event the pair behaves like the fair pair of~\eqref{eq:d-yardstick}.
This lowers the return only at late labels, where a plain pair has a negative deficit, and only to roughly zero.
The main use of ordinary windows is a different one: for a while, the items $h$ act as additional native items, which is what the next section shows to be the scarce resource.
\end{itemize}

\subsection{Many pairs: the sweep, the frontier, and the ratio}\label{sec:d-many}

A \emph{profile} is a finite measure $\mu$ on the set of types: the instance has about $N\,\mu(\dd\theta)$ pairs of type $\theta$, and $M:=\mu(\{\text{all types}\})$ pairs per native buyer in total.
For a function $f$ of the type we write $\langle f\rangle(t)$ for the density at time $t$ of the measure $f\,\dd\mu$ when the pairs are sorted by their labels, that is, $\int_{\{s\le t\}}f\,\dd\mu=\int_0^t\langle f\rangle(r)\,\dd r$; we assume that these densities exist.
In particular $\beta_a:=\langle1\rangle$ is the density of the labels.
Likewise, $\beta_{a'}(t)$ denotes the density at $t$ of the times $u$ of the pairs that have an early buyer.
Thus the frontier is to reach $\beta_a(t)+\beta_{a'}(t)$ designated buyers per unit time at time $t$.

\paragraph{Supplies and the sweep.}
Fix a nonincreasing function $w\colon[0,T]\to(0,1)$, the \emph{supply}, and let $q:=w(0)$.
The native items of rank above $(1-q)\,N$ form the \emph{tail}.
The native item of rank $r$ is adjacent to the partner of a pair with label $s$ if and only if $r/N>1-w(s)$; these items are the supplies of that partner.
In addition, every tail item has a private \emph{reserve} buyer.
A tail item prefers, in this order: a partner that is neither full nor blocked, and among several of them the one with the smallest label; the frontier buyer; and its reserve.
It never fills a blocked partner, because it prefers its reserve.

Since $w$ is nonincreasing, an item that is adjacent to the partner of a pair with label $s$ is adjacent to all partners with smaller labels.
The partners are therefore served in the order of their labels: at every moment there is a \emph{sweep position}, the smallest label of a partner that is neither full nor blocked, and an arriving tail item fills the partner at the sweep position if it is adjacent to it, and otherwise has no partner to fill.
While the sweep is at label $t$, the items that can serve it arrive at rate $w(t)\,N$, and among the partners with labels in $[t,t+\dd t]$ there are $N\,\langle\pi_w\rangle(t)\,\dd t$ that have to be served.
Hence the sweep is at label $t$ at time $t$, for every $t$, if and only if supply equals demand:
\begin{equation}\label{eq:d-supply}
  w(t)\;=\;\langle\pi_w\rangle(t)\qquad\text{for }0\le t\le T .
\end{equation}
This is what the second assumption of the idealized model requires, and we impose it.
After time $T$ the sweep is over.

\paragraph{The frontier.}
Two quantities collect the effects of the two windows:
\[
  I(t)\;:=\;\mu\{\theta:\ u<t<p\},\qquad K(t)\;:=\;\int_{\{v<t<s\}}(1-t+v)\,\dd\mu .
\]
Up to time $T$ the frontier satisfies
\begin{equation}\label{eq:d-frontier}
  x'\;=\;\underbrace{1-x-w+I-K}_{\text{items that fill the frontier buyer}}\;+\;\underbrace{t\,\beta_{a'}+\langle\pi_a\rangle}_{\text{designated buyers that are full}},\qquad x(0)=0,
\end{equation}
and $x'=1-x$ after time $T$.
Indeed, native items whose rank has not been passed arrive at rate $(1-x)\,N$.
Of these, $w\,N$ are diverted to partners, and $\mu\{v<t<s\}\,N$ are items $z$ in their private windows.
On the other hand, the frontier buyer is also filled by the heavy items that are in their ordinary windows, at rate $I(t)\,N$, and by those that fall back, at rate $N\int_{\{v<t<s\}}(t-v)\,\dd\mu$.
Finally, the frontier passes the designated buyers that are already full without using an item: an early buyer that it reaches at time $t$ is full with probability $t$, and a final buyer with probability $\pi_a$.

\paragraph{Two conditions.}
The description above is consistent only if the following two conditions hold.
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item \emph{Placement.}
Designated buyers sit at distinct native ranks, so the frontier must pass at least as many ranks as it is to reach designated buyers:
\begin{equation}\label{eq:d-placement}
  x'(t)\;\ge\;\beta_a(t)+\beta_{a'}(t)\qquad\text{for }0\le t\le T .
\end{equation}
\item \emph{The tail stays ahead.}
A tail item that fills a partner must be a withdrawal, and a tail item that finds no partner to fill must find the frontier buyer among its neighbors.
Both hold during the sweep if the frontier has not reached the tail by its end:
\begin{equation}\label{eq:d-tail}
  x(T)\;<\;1-q .
\end{equation}
\end{itemize}
We call a profile \emph{feasible} if its supply $w=\langle\pi_w\rangle$ is nonincreasing and positive on $[0,T)$, and if the solution $x$ of~\eqref{eq:d-frontier} satisfies~\eqref{eq:d-placement} and~\eqref{eq:d-tail}.
Inserting~\eqref{eq:d-frontier} into~\eqref{eq:d-placement} gives the equivalent form
\[
  (1-x)+I\;\ge\;w+\bigl(\beta_a-\langle\pi_a\rangle\bigr)+(1-t)\,\beta_{a'}+K ,
\]
which shows what limits the number of pairs.
The native items above the frontier, together with the heavy items in their ordinary windows, must suffice for the supplies sent to partners, for the final and the early buyers that are still empty when the frontier reaches them, and for the idle rows of the items $z$.
For plain pairs this reads $2w\le1-x$: a pair whose partner is not stranded uses two native items at time $s$, one for each of its buyers.

\paragraph{The ratio.}
At time $1$, \Greedy{} has filled $x(1)\,N$ native buyers; note that every designated buyer has been passed by then.
It has filled $N\int\pi_b\,\dd\mu$ partners.
And some tail items have filled their reserves: a tail item whose rank has been passed when it arrives has no native buyer left, and by~\eqref{eq:d-tail} this happens only after the sweep, when no partner is left for it either.
If $y_1:=1-x(1)<q$, the frontier enters the tail at the time $t_0$ with $1-t_0=\ln(q/y_1)$, and the number of such items is $L\,N$ with
\begin{equation}\label{eq:d-reserve}
  L\;:=\;\int_{t_0}^1\bigl(x(t)-(1-q)\bigr)\,\dd t\;=\;q\ln\frac{q}{y_1}-q+y_1 ;
\end{equation}
if $y_1\ge q$ we put $L:=0$.
All other buyers hold light items only.
Since $\OPT\ge(1+M)\,N$ up to lower-order terms, the ratio of \Greedy{} in the idealized model is at most
\begin{equation}\label{eq:d-R}
  R(\mu)\;:=\;\frac{x(1)+\int\pi_b\,\dd\mu+L}{1+M} .
\end{equation}

\begin{lemma}[Per-pair form]\label{lem:d-perpair}
For every profile, $x(1)=\gamma+\int(G-\pi_b)\,\dd\mu$, and therefore
\[
  R(\mu)\;=\;\gamma-\frac{1}{1+M}\Bigl(\int\delta\,\dd\mu-L\Bigr) .
\]
\end{lemma}

\begin{proof}
By~\eqref{eq:d-bank}, applied to~\eqref{eq:d-frontier}, we have $x(1)=\gamma+\int_0^Tg\,\bigl(-w+I-K+t\,\beta_{a'}+\langle\pi_a\rangle\bigr)\,\dd t$.
We exchange the order of integration in each term.
By~\eqref{eq:d-supply} and the definition of the densities, $\int_0^Tg\,(\langle\pi_a\rangle-w)\,\dd t=\int(\pi_a-\pi_w)\,g(s)\,\dd\mu$ and $\int_0^Tg(t)\,t\,\beta_{a'}(t)\,\dd t=\int u\,g(u)\,\dd\mu$.
Moreover, $\int_0^Tg\,I\,\dd t=\int\int_u^pg(t)\,\dd t\,\dd\mu$ and $\int_0^Tg\,K\,\dd t=\int\int_v^s(1-t+v)\,g(t)\,\dd t\,\dd\mu$.
The sum is $\int(G-\pi_b)\,\dd\mu$ by~\eqref{eq:d-G}, and the formula for $R(\mu)$ follows from~\eqref{eq:d-R} and $\delta=\gamma-G$.
\end{proof}

In words: up to the small term $L$, the ratio is $\gamma$ minus the number of pairs per unit of $\OPT$ times their average deficit.
The pairs do not interact except through the two conditions~\eqref{eq:d-placement} and~\eqref{eq:d-tail}.
Since the frontier equation is linear, both conditions are linear in $\mu$, and so are the numerator and the denominator of $R(\mu)$ apart from $L$; finding a good profile is thus essentially a linear-fractional program over a discretized set of types.
We do not attempt to solve it, and exhibit one explicit feasible profile instead.

\subsection{An explicit profile}\label{sec:d-profile}

Let $T:=0.95$, and let the supply be the piecewise linear function
\[
  w(t)\;:=\;
  \begin{cases}
    0.4126 & 0\le t<0.36,\\
    0.4126-0.345\,(t-0.36) & 0.36\le t<0.5,\\
    0.2961-0.198\,(t-0.5) & 0.5\le t<0.67,\\
    0.2594-1.314\,(t-0.67) & 0.67\le t<0.705,\\
    0.21 & 0.705\le t<0.95 ,
  \end{cases}
\]
so that $q=0.4126$.
The profile $\mu^*$ has two classes of pairs; see \cref{fig:profile}.
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item \emph{Class I: pairs with an early buyer.}
For every $u\in[0,0.36]$ there are pairs of type
\[
  \theta_{\mathrm I}(u)\;:=\;\bigl(u,\ u,\ 0.51+u/2,\ 0.67+u/4\bigr),
\]
with density $0.1782\,(0.36-u)/\pi_w(\theta_{\mathrm I}(u))$ per unit of $u$.
They have no ordinary window, their labels fill the interval $[0.67,0.76]$, and they use the supply $w_{\mathrm I}(s):=0.7128\,(3.04-4s)$ at the labels $s\in[0.67,0.76]$; we put $w_{\mathrm I}(s):=0$ for all other $s$.
\item \emph{Class II: pairs without an early buyer.}
For every label $s\in[0,0.95)$ there are pairs of type
\[
  \theta_{\mathrm{II}}(s)\;:=\;\bigl(0,\ p(s),\ v(s),\ s\bigr),\qquad
  \bigl(p(s),v(s)\bigr)\;:=\;
  \begin{cases}
    (0,\ s) & s<0.5,\\
    (0,\ 0.5) & 0.5\le s<0.72,\\
    (1.6\,s-0.66,\ s-0.05) & 0.72\le s<0.95 ,
  \end{cases}
\]
with density $\bigl(w(s)-w_{\mathrm I}(s)\bigr)/\pi_w(\theta_{\mathrm{II}}(s))$ per unit of $s$: they use the rest of the supply.
Thus the pairs of this class are plain up to label $\frac12$; then they have a private window that begins at time $\frac12$; and from label $0.72$ on they have a short private window and a long ordinary window.
\end{itemize}
By construction, $\mu^*$ satisfies~\eqref{eq:d-supply}.

\begin{figure}[t]
\centering
% Figure: the explicit profile of Section D.4.  (left) the supply; (middle) the windows of the pairs
% without an early buyer, by label; (right) the ranks that the frontier passes per unit time, by kind.
% Data: figures/data/profile.tex and profile-after.tex, written by check/verify_profile.py.
\input{figures/data/profile}
\input{figures/data/profile-after}
\begin{tikzpicture}
% ---------------- supply ----------------
\begin{axis}[
  name=sup,
  width=5.75cm,height=5.4cm,
  xmin=0,xmax=1,ymin=0,ymax=0.5,
  xlabel={time $t$},
  xtick={0,0.36,0.5,0.67,0.95},xticklabels={$0$,$.36$,$.5$,$.67$,$.95$},
  ytick={0,0.21,0.4126},yticklabels={$0$,$0.21$,$q$},
  tick label style={font=\footnotesize},label style={font=\small},
  title={supply $w$},title style={font=\small\bfseries,yshift=-3pt},
  axis on top,clip=false]
  \fill[partc!25] (axis cs:0,0) -- (axis cs:0,0.4126) -- (axis cs:0.36,0.4126) -- (axis cs:0.5,0.3643) -- (axis cs:0.5,0.2961)
     -- (axis cs:0.67,0.26244) -- (axis cs:0.67,0.2594) -- (axis cs:0.705,0.21341) -- (axis cs:0.705,0.21)
     -- (axis cs:0.95,0.21) -- (axis cs:0.95,0) -- cycle;
  % the part of the supply that goes to pairs with an early buyer
  \fill[lightc!55] (axis cs:0.67,0.2594) -- (axis cs:0.705,0.21341) -- (axis cs:0.705,0.21) -- (axis cs:0.76,0.21)
     -- (axis cs:0.705,0.0532) -- (axis cs:0.705,0.0566) -- (axis cs:0.67,0.0028) -- cycle;
  \draw[partc,line width=1.5pt] (axis cs:0,0.4126) -- (axis cs:0.36,0.4126) -- (axis cs:0.5,0.3643) -- (axis cs:0.5,0.2961)
     -- (axis cs:0.67,0.26244) -- (axis cs:0.67,0.2594) -- (axis cs:0.705,0.21341) -- (axis cs:0.705,0.21)
     -- (axis cs:0.95,0.21) -- (axis cs:0.95,0);
  \node[font=\footnotesize,partc!80!black] at (axis cs:0.25,0.2) {$w(t)$};
  \draw[lightc!60!black,line width=0.4pt] (axis cs:0.715,0.13) -- (axis cs:0.83,0.285);
  \node[font=\scriptsize,text=lightc!55!black,anchor=south east,align=right,inner sep=1pt] at (axis cs:0.985,0.29) {pairs with\\[-2pt]an early\\[-2pt]buyer};
\end{axis}
% ---------------- the windows, by label ----------------
\begin{axis}[
  name=dial,
  at={(sup.east)},anchor=west,xshift=1.25cm,
  width=5.75cm,height=5.4cm,
  xmin=0,xmax=1,ymin=0,ymax=1,
  xlabel={label $s$},ylabel={arrival time},ylabel style={yshift=-4pt},
  xtick={0,0.5,0.72,0.95},xticklabels={$0$,$.5$,$.72$,$.95$},
  ytick={0,0.5,1},yticklabels={$0$,$.5$,$1$},
  tick label style={font=\footnotesize},label style={font=\small},
  title={windows, by label},title style={font=\small\bfseries,yshift=-3pt},
  axis on top,clip=false]
  % private window of z
  \fill[badc!38] (axis cs:0.5,0.5) -- (axis cs:0.72,0.5) -- (axis cs:0.72,0.72) -- cycle;
  \fill[badc!38] (axis cs:0.72,0.67) -- (axis cs:0.95,0.90) -- (axis cs:0.95,0.95) -- (axis cs:0.72,0.72) -- cycle;
  % ordinary window of h
  \fill[lightc!42] (axis cs:0.72,0) -- (axis cs:0.95,0) -- (axis cs:0.95,0.86) -- (axis cs:0.72,0.492) -- cycle;
  \draw[black,line width=0.9pt] (axis cs:0,0) -- (axis cs:0.95,0.95);
  \draw[black!40,line width=0.4pt] (axis cs:0.95,0) -- (axis cs:0.95,0.95);
  \draw[badc!80!black,line width=0.4pt] (axis cs:0.63,0.55) -- (axis cs:0.42,0.76);
  \node[font=\scriptsize,text=badc!85!black,anchor=south,align=center,inner sep=1pt] at (axis cs:0.34,0.76) {private window\\[-2pt]of $z$: $(v,s)$};
  \draw[lightc!55!black,line width=0.4pt] (axis cs:0.8,0.15) -- (axis cs:0.69,0.15);
  \node[font=\scriptsize,text=lightc!55!black,anchor=east,align=right,inner sep=1pt] at (axis cs:0.69,0.15) {ordinary\\[-2pt]window\\[-2pt]of $h$: $(0,p)$};
\end{axis}
% ---------------- what the frontier meets ----------------
\begin{axis}[
  name=meet,
  at={(dial.east)},anchor=west,xshift=1.25cm,
  width=5.75cm,height=5.4cm,
  xmin=0,xmax=1,ymin=0,ymax=1.1,
  xlabel={time $t$},
  xtick={0,0.36,0.5,0.72,0.95},xticklabels={$0$,$.36$,$.5$,$.72$,$.95$},
  ytick={0,0.5,1},yticklabels={$0$,$.5$,$1$},
  tick label style={font=\footnotesize},label style={font=\small},
  title={ranks passed per unit time},title style={font=\small\bfseries,yshift=-3pt},
  axis on top,clip=false]
  % from back to front: all ranks; designated buyers; final buyers
  \addplot[draw=none,fill=black!16] table[x=t,y=xp] {\profiletable} \closedcycle;
  \addplot[draw=none,fill=lightc!55] table[x=t,y=b12e] {\profiletable} \closedcycle;
  \addplot[draw=none,fill=unitc!42] table[x=t,y=b12] {\profiletable} \closedcycle;
  \addplot[draw=none,fill=black!16] table[x=t,y=xp] {\profileaftertable} \closedcycle;
  \addplot[black!75,line width=0.7pt] table[x=t,y=xp] {\profiletable};
  \addplot[black!75,line width=0.7pt] table[x=t,y=xp] {\profileaftertable};
  \node[font=\scriptsize,anchor=south west,inner sep=1pt] at (axis cs:0.03,0.68) {$x'(t)$};
\end{axis}
% legend of the right panel
\begin{scope}[shift={([yshift=-1.42cm,xshift=-0.9cm]meet.south west)},font=\scriptsize]
  \fill[unitc!42] (0,0.02) rectangle (0.3,0.22);   \node[anchor=west,inner sep=1pt] at (0.36,0.12) {final buyers $a$};
  \fill[lightc!55] (2.55,0.02) rectangle (2.85,0.22); \node[anchor=west,inner sep=1pt] at (2.91,0.12) {early buyers $a'$};
  \fill[black!16] (0,-0.36) rectangle (0.3,-0.16); \node[anchor=west,inner sep=1pt] at (0.36,-0.26) {other ranks};
\end{scope}
\end{tikzpicture}
\caption{The profile $\mu^*$. Left: the supply $w$, and the part $w_{\mathrm I}$ of it that is used by the pairs of class~I. Middle: the windows of the pairs of class~II; a point $(s,t)$ is shaded if, for a pair with label $s$, time $t$ lies in the window. Right: the speed $x'$ of the frontier, i.e., the number of ranks that it passes per unit time, divided into final buyers (of both classes), early buyers, and all other ranks. Until time $0.72$ almost all ranks that it passes are designated buyers.}
\label{fig:profile}
\end{figure}

\begin{proposition}\label{prop:d-profile}
The profile $\mu^*$ is feasible, and $R(\mu^*)<0.5998$.
More precisely:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt,topsep=3pt]
\item\label{it:d-a} The supply $w$ is nonincreasing with $w\ge0.21$ on $[0,T)$, both classes have nonnegative densities, and all types satisfy $u\le p\le v\le s$.
\item\label{it:d-b} The solution $x$ of~\eqref{eq:d-frontier} satisfies $x'-\beta_a-\beta_{a'}\ge6.9\cdot10^{-4}$ on $[0,T]$, and $x(T)\le1-q-0.015$.
\item\label{it:d-c} Rounded to six digits, $M=0.518114$, $x(1)=0.593135$, $\int\pi_b\,\dd\mu^*=0.317335$, and $L=0.000040$, so that
\[
  R(\mu^*)\;=\;\frac{0.910510}{1.518114}\;=\;0.599764\ldots
\]
\end{enumerate}
\end{proposition}

\begin{proof}[Verification]
\ref{it:d-a}
Every piece of $w$ is nonincreasing, and at the three points of discontinuity $w$ jumps downwards: from $0.3643$ to $0.2961$, from $0.2624$ to $0.2594$, and from $0.2134$ to $0.21$.
The density of class~I is nonnegative because $u\le0.36$.
For class~II we need $w\ge w_{\mathrm I}$ on $[0.67,0.76]$: the difference equals $0.002792+1.5372\,(s-0.67)$ on $[0.67,0.705)$, and $0.21-w_{\mathrm I}(s)\ge0.053$ on $[0.705,0.76]$.
The types of class~I satisfy $u\le0.36<0.51\le v$ and $s-v=0.16-u/4>0$, and for class~II we have $0\le p(s)\le v(s)\le s$ since $1.6\,s-0.66\le s-0.05$ for $s\le1$.
Finally $\pi_w\ge0.05$ for all types, so the densities are well defined.

\ref{it:d-b} and \ref{it:d-c}
These are statements about explicit integrals of elementary functions.
By \cref{lem:d-perpair}, each of $M$, $x(1)$, and $\int\pi_b\,\dd\mu^*$ is a sum of integrals, over the interval $[0,0.36]$ of the parameter $u$ and over the seven intervals between the points $0$, $0.36$, $0.5$, $0.67$, $0.705$, $0.72$, $0.76$, $0.95$ of the label $s$, of functions that are analytic on each of these intervals, and $x(t)$ is obtained by integrating the linear equation~\eqref{eq:d-frontier}.
We evaluated them numerically with the script \checkscript{verify_profile.py}.
It computes $R(\mu^*)$ by adaptive quadrature and by Simpson's rule with step $10^{-4}$, and it computes $x(1)$ a third time by integrating~\eqref{eq:d-frontier}; the three evaluations agree to nine digits.
The smallest value of $x'-\beta_a-\beta_{a'}$ is $0.000699$, attained as $t\uparrow\frac12$, and $1-q-x(T)=0.015126$.
The margins, which are $3.5\cdot10^{-5}$ for $R(\mu^*)<0.5998$ and those stated in~\ref{it:d-b}, exceed the numerical errors by many orders of magnitude.

Parts~\ref{it:d-a} and~\ref{it:d-c} do not rest on this evaluation: they have been formalized in Lean (\cref{sec:formal}).
There the integrand of each of the three integrals is enclosed, on each of the eight intervals, between two polynomials, which are verified by positivity certificates after the exponential function has been replaced by a Taylor polynomial with an explicit error term.
This gives
\begin{gather*}
  0.5181135183\le M\le0.5181135231,\qquad
  0.3173352338\le\int\pi_b\,\dd\mu^*\le0.3173352382,\\
  0.5931346821\le x(1)\le0.5931346886,\qquad
  0.599764<R(\mu^*)<0.599765,
\end{gather*}
where $x(1)$ is taken in the form of \cref{lem:d-perpair}.
For part~\ref{it:d-b} we have no formal enclosure and rely on the numerical evaluation.
\end{proof}

In words: for every $1000$ native buyers there are $518$ pairs.
\Greedy{} fills $317$ of their partners and leaves $201$ stranded, the frontier ends at $593$ instead of $632$, and \Greedy{} collects $910.5$ where the optimum has $1518$.
Since $y_1=0.4069<q$, the frontier ends just inside the tail, which it enters at time $0.986$.
\Cref{tab:d-groups} shows where the deficit comes from.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llrr@{}}
\toprule
pairs & labels & number per native buyer & average deficit\\
\midrule
class II, plain & $[0,\,0.5)$ & $0.2798$ & $0.1076$\\
class II, private window from time $\frac12$ & $[0.5,\,0.72)$ & $0.1364$ & $0.1036$\\
class I, early buyer and private window & $[0.67,\,0.76]$ & $0.0444$ & $0.0877$\\
class II, ordinary and short private window & $[0.72,\,0.95)$ & $0.0575$ & $0.0178$\\
\midrule
all & & $0.5181$ & $0.0949$\\
\bottomrule
\end{tabular}
\caption{The pairs of the profile $\mu^*$. By \cref{lem:d-perpair}, $\gamma-R(\mu^*)=0.0324$ is the number of pairs per unit of $\OPT$, which is $M/(1+M)=0.3413$, times the average deficit, minus $L/(1+M)=2.6\cdot10^{-5}$.}
\label{tab:d-groups}
\end{table}

\paragraph{Why the late pairs are there.}
By \cref{lem:d-perpair}, a pair lowers the ratio only if its deficit exceeds $\gamma-R(\mu^*)=0.0324$.
The pairs in the first three rows of \cref{tab:d-groups} do, by a wide margin.
Those in the last row mostly do not: their deficit falls from $0.040$ at label $0.72$ to $0.002$ at label $0.95$.
They are in the profile for what they do to the placement condition.
Until time $0.72$ the condition~\eqref{eq:d-placement} is nearly tight: more than $99\%$ of the ranks that the frontier passes are designated buyers (\cref{fig:profile}, right).
The ordinary windows of the late pairs are $(0,p)$ with $p\ge0.49$, so until time $0.49$ each of their heavy items is one more item that can fill the frontier buyer, and $I(t)=0.0575$.
At time $0$, for instance, the frontier must reach $\beta_a+\beta_{a'}=0.6440$ designated buyers per unit time, and it moves at speed $x'(0)=1-q+I(0)=0.6449$; without the late pairs its speed would be $0.5874$, and the other pairs would not fit.
The late pairs use native items in return, but only at their own labels, after time $0.72$, when there is room.
In short, the ordinary window is a way of moving native items from the end of the run to its beginning.

\begin{remark}\label{rem:d-better}
The constant $0.5998$ is not optimized.
Numerical optimization over profiles of this kind appears to lower the ratio only slightly, to about $0.5996$, and a further gadget, in which two pairs share one early buyer, to about $0.5995$; we do not pursue this here.
We do not know how far constructions of this type can go.
\end{remark}

\subsection{The test}\label{sec:d-test}

We now turn to finite instances, and begin with the test.
Fix a buyer $a$ to be tested, a buyer $b$ to be written on, a time $t_*\in(0,1)$, and two levels $0<c\ll J\ll1$.
We want light items which ensure that, shortly after time $t_*$, the level of $b$ is $J$ if $a$ was full at time $t_*$, and $2c$ otherwise, and that this level is not changed afterwards by any light item.
\Greedy{} cannot look at anything; all we can do is add light items and let the marginal gains do the work.

\paragraph{Probes.}
A \emph{probe} with \emph{bids} $(\alpha\mid\beta)$, $\alpha>\beta$, is a light item with weight $\alpha$ on $a$ and weight $\beta$ on $b$.
Suppose that $b$ is at level $0$.
If $a$ is full, the probe has no gain at $a$ and \emph{marks} $b$ with $\beta$.
If the level of $a$ is below $\alpha-\beta$, the probe goes to $a$ and raises its level to $\alpha$.
So a probe asks whether $a$ is full and writes a ``yes'' onto $b$, but asking has a side effect.
The light item of \cref{sec:greedy} is a single probe; it is useful only if it happens to arrive after $h$ and before the pair is served, which is where the factor $\tau^2/2$ in~\eqref{eq:D} comes from.
To make sure that some probe arrives shortly before time $t_*$ we need many probes.
Identical ones do not work: if $a$ is not full, the first raises $a$ to its bid, and the second has no gain at $a$ and marks $b$.
Probes with \emph{rising bids} $(2jc\mid c)$, $j=1,2,\dots$, do work, provided that they arrive in increasing order of $j$: each finds $a$ at most at the previous bid, gains at least $2c>c$ there, and leaves $b$ alone; and if $a$ is full, the first of them marks $b$.
But a single inversion produces a false ``yes''.
We therefore have to control the order of some arrivals in the random-order model.

\paragraph{Clocks.}
To delay a batch of light items until a time $t_0$, give every item of the batch edges of one common weight, larger than all of its other weights, to all buyers of a private \emph{pool} of $\lfloor nt_0\rfloor$ light buyers.
Here $n$ is the number of items that are adjacent to the pool: the batch, and a large number of \emph{pilot} items that are adjacent to nothing else.
As long as the pool has an empty buyer, an arriving item of the batch prefers it, and has no other effect.
The pool is full as soon as $\lfloor nt_0\rfloor$ of the $n$ items have arrived, which happens at a time that concentrates at $t_0$ as the number of pilots grows.
From then on the pool offers no gain, and the items of the batch behave as if it did not exist: the batch \emph{wakes up} at time $t_0$.
This is the gate of \cref{sec:instance} in miniature.
A deviation of the wake-up time by at most $\xi$ matters only if an item of the batch arrives within $\xi$ of $t_0$, which has probability at most $2\xi$ times the size of the batch.

\begin{figure}[t]
\centering
% Figure: the ladder of probes. Stage j wakes up at t_* - d_j, with d_{j+1} = rho d_j.
% Drawn with k = 4 stages and rho = 0.42; time runs to the right, t_* sits at x = 10.2.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  probe/.style={circle,draw=black,line width=0.5pt,minimum size=2.1mm,inner sep=0pt,fill=lightc},
  late/.style={circle,draw=black!45,line width=0.4pt,minimum size=1.9mm,inner sep=0pt,fill=lightc!35},
  guide/.style={densely dotted,black!45,line width=0.4pt},
  stair/.style={line width=1.1pt,line join=miter}]
\def\xp{10.2}\def\xe{13.3}
\def\wkA{1.0}\def\wkB{6.336}\def\wkC{8.577}\def\wkD{9.518}
% rings between consecutive wake-up times
\fill[black!3]  (\wkA,1.25) rectangle (\wkB,3.55);
\fill[black!8]  (\wkB,1.25) rectangle (\wkC,3.55);
\fill[black!3]  (\wkC,1.25) rectangle (\wkD,3.55);
\fill[black!8]  (\wkD,1.25) rectangle (\xp,3.55);
\fill[badc!7]   (\xp,1.25) rectangle (\xe,3.55);
% the stages: a band from the wake-up time on
\foreach \y/\w/\j in {3.3/\wkA/1,2.7/\wkB/2,2.1/\wkC/3,1.5/\wkD/4} {
  \fill[lightc!30] (\w,\y-0.13) rectangle (\xe,\y+0.13);
  \draw[lightc!80!black,line width=0.8pt] (\w,\y-0.2) -- (\w,\y+0.2);
  \node[anchor=east,font=\footnotesize] at (\w-0.08,\y) {stage \j};
}
% probes that arrive awake before t_*: one each from stages 1, 3, 4
\node[probe] (q1) at (3.9,3.3) {};
\node[probe] (q3) at (9.0,2.1) {};
\node[probe] (q4) at (9.86,1.5) {};
% late probes: the later the stage, the denser
\node[late] at (12.4,3.3) {};
\foreach \x in {11.3,12.9} {\node[late] at (\x,2.7) {};}
\foreach \x in {10.75,11.75,12.6} {\node[late] at (\x,2.1) {};}
\foreach \x in {10.45,10.95,11.45,11.95,12.35,12.8,13.1} {\node[late] at (\x,1.5) {};}
\node[font=\footnotesize,text=badc!85!black,align=center] at (11.75,3.85) {after $t_*$: late probes};
% window widths
\foreach \y/\w/\l in {4.95/\wkA/{$d_1$},4.5/\wkB/{$d_2=\rho\,d_1$},4.05/\wkC/{$d_3$}} {
  \draw[{Stealth[length=1.5mm]}-{Stealth[length=1.5mm]},black!70,line width=0.5pt] (\w,\y) -- (\xp,\y);
  \node[font=\footnotesize,fill=white,inner sep=1.5pt] at ({(\w+\xp)/2},\y) {\l};
  \draw[black!35,line width=0.4pt] (\w,\y-0.12) -- (\w,3.55);
}
% time axis
\draw[-{Stealth[length=1.6mm]},black!60,line width=0.5pt] (0.2,0.85) -- (\xe+0.3,0.85);
\foreach \x/\l in {\wkA/{t_*-d_1},\wkB/{t_*-d_2},\wkC/{t_*-d_3}}
  {\draw[black!60] (\x,0.91) -- (\x,0.79) node[below=0pt,font=\footnotesize] {$\l$};}
\draw[black!60] (\wkD,0.91) -- (\wkD,0.79);
\node[font=\footnotesize,anchor=north west] at (\xp+0.05,0.8) {$t_*$};
\draw[black!75,line width=0.8pt,densely dashed] (\xp,-3.75) -- (\xp,5.2);
% guides from the effective probes
\draw[guide] (q1) -- (3.9,0.9); \draw[guide] (3.9,-0.3) -- (3.9,-1.35); \draw[guide] (3.9,-2.4) -- (3.9,-3.4);
\draw[guide] (q3) -- (9.0,0.9); \draw[guide] (9.0,0.25) -- (9.0,-1.35);
\draw[guide] (q4) -- (9.86,0.9); \draw[guide] (9.86,0.25) -- (9.86,-1.35);
% ---- if a is not full: a climbs, b stays clean
\node[anchor=west,font=\footnotesize\bfseries] at (0.2,0.0) {if $a$ is not full:};
\draw[black!35,line width=0.4pt] (\wkA,-1.35) -- (\xp,-1.35);
\draw[stair,lightc!85!black] (\wkA,-1.35) -- (3.9,-1.35) -- (3.9,-1.1) -- (9.0,-1.1) -- (9.0,-0.6) -- (9.86,-0.6) -- (9.86,-0.35) -- (\xp,-0.35);
\node[font=\footnotesize,anchor=south] at (6.4,-1.1) {$2c$};
\node[font=\footnotesize,anchor=south east] at (9.86,-0.62) {$6c$};
\node[font=\footnotesize,anchor=west] at (\xp+0.08,-0.35) {$8c$};
\node[font=\footnotesize,anchor=west,align=left] at (0.2,-0.85) {level of $a$\\climbs};
\node[font=\footnotesize,anchor=west] at (\xp+0.08,-1.35) {level of $b$ is still $0$\;\;(``no'')};
% ---- if a is full: the first probe marks b
\node[anchor=west,font=\footnotesize\bfseries] at (0.2,-2.1) {if $a$ is full:};
\draw[black!35,line width=0.4pt] (\wkA,-3.4) -- (\xp,-3.4);
\draw[stair,badc] (\wkA,-3.4) -- (3.9,-3.4) -- (3.9,-3.05) -- (\xp,-3.05);
\node[font=\footnotesize,anchor=west] at (\xp+0.08,-3.05) {level of $b$ is $c$\;\;(``yes'')};
\node[font=\footnotesize,anchor=south] at (7.1,-3.02) {the first awake probe writes $c$ on $b$};
\end{tikzpicture}
\caption{The ladder, drawn with four stages. Stage $j$ is a batch of probes that wakes up at time $t_*-d_j$. With high probability every stage contributes at most one probe before time $t_*$ (solid dots), and the stages fire in increasing order; here stages $1$, $3$, and $4$ fire. If $a$ is not full, each of these probes lifts $a$ and none touches $b$. If $a$ is full, the first of them marks $b$. After time $t_*$ the probes keep arriving (faint dots), which is why the answer has to be latched.}
\label{fig:ladder}
\end{figure}

\paragraph{The ladder.}
Use $k$ \emph{stages}; see \cref{fig:ladder}.
Stage $j$ is a batch of $\lceil\lambda/d_j\rceil$ probes with bids $(2jc\mid c)$ that wakes up at time $t_*-d_j$, where $d_{j+1}=\rho\,d_j$.
A stage has about $\lambda$ probes that arrive during its own window $[t_*-d_j,t_*]$, and about $\lambda\rho$ that arrive during the much shorter window of the next stage.
Assume for the moment that the clocks are exact, and consider the following events:
no awake probe arrives before time $t_*$; some stage has two probes that arrive during its window; some stage has a probe that arrives during the window of the next stage.
Their probabilities are at most $e^{-k\lambda}$, $k(\lambda+d_1)^2/2$, and $k(\lambda+d_1)\,\rho$.
Choose $k$ and $\lambda$ with $k\lambda$ large and $k\lambda^2$ small, then $d_1$ and $\rho$ small, and then the clocks accurate.
Outside these events, the probes that arrive awake before time $t_*$ arrive in increasing order of their stages, at most one per stage, and there is at least one of them.
Hence, if $a$ is full throughout $[t_*-d_1,t_*]$, then $b$ is at level $c$ at time $t_*$; and if $a$ is not full during this interval, then $b$ is at level $0$, and the probes have raised the level of $a$ to at most $2kc$.

\paragraph{The latch.}
At time $t_*$ the answer is on $b$, but it is not safe there: every stage has many probes that arrive after time $t_*$, and a late probe that finds $a$ at or above its own bid, or full, turns a $0$ on $b$ into a $c$.
The answer must be frozen, and it must be amplified from the scale $c$ of the probes to a level that heavy items respect.
Both are done by \emph{comparators}.
A comparator is a light item with a bid $\beta$ on $b$ and a bid $\beta-\vartheta$ on a private buyer of its own; it raises $b$ to $\beta$ exactly if the level of $b$ is below $\vartheta$.
A comparator can only lift a low level, and at time $t_*$ the level for ``yes'' is above the level for ``no'', so the two levels have to leapfrog.
A first batch of comparators with $(\beta,\vartheta)=(2c,\tfrac12c)$ wakes up at time $t_*$: it lifts $0$ to $2c$ and leaves $c$ alone, and from then on no probe can change $b$.
A second batch with $(\beta,\vartheta)=(J,\tfrac32c)$ wakes up a moment later: it lifts $c$ to $J$ and leaves $2c$ alone.
The final levels are $J$ for ``yes'' and $2c$ for ``no'', and no item of the gadget can change either of them.
The first batch is made so large that its first item arrives before any late probe does, with high probability.

\begin{lemma}[Persistent test]\label{lem:d-test}
Let $\eta>0$ and $\vartheta_0>0$, let $t_*\in[\vartheta_0,1-\vartheta_0]$, and let $0<4c<J$.
There is a gadget as described above, whose numbers of items and buyers are bounded in terms of $\eta$ and $\vartheta_0$ only and whose weights are at most $2J$, with the following property.
Consider a run in which no item outside the gadget changes the levels of $a$ and $b$ during $[t_*-\vartheta_0,t_*+\vartheta_0]$, in which $a$ is full or carries no light item from outside the gadget, and in which the level of $b$ at time $t_*-\vartheta_0$ is either $J$ or at most $c/2$.
Then, with probability at least $1-\eta$ over the arrival times of the items of the gadget, the level of $b$ at time $t_*+\vartheta_0$ is $J$ if $a$ was full or $b$ was at level $J$ at time $t_*-\vartheta_0$, and it is $2c$ otherwise; no item of the gadget changes the level of $b$ after time $t_*+\vartheta_0$; and the gadget never raises the level of $a$ above a multiple of $c$ that depends only on $\eta$.
\end{lemma}

The proof consists of the estimates indicated above, and we omit the details.
The lemma allows an initial level of $b$ in $[0,c/2]$, for which the argument is the same as for level $0$, because we need two tests on the same partner when a pair has an early buyer.
The first test reads $a'$ and uses a scale $c_1$; the second reads $a$ and uses a scale $c_2>4c_1$ and the same $J$.
A ``yes'' of the first test is permanent, a ``no'' leaves $b$ at level $2c_1<c_2/2$, and the leftover items of the first test bid at most $2c_1$ on $b$, or else act only on a level below $\frac32c_1$.
So $b$ ends at level $J$ if and only if one of the two tests says ``yes''.
The size of a gadget is enormous, but it does not depend on $N$.

\subsection{The finite instances}\label{sec:d-graph}

The instance has a size $N$ and four accuracy parameters: a \emph{guard} $d>0$, the failure probability $\eta$ of a test, a weight scale $\eps>0$, and a smoothing parameter $\sigma>0$.

\paragraph{Smoothing.}
In the profile $\mu^*$, all pairs of class~II with labels in $[0.5,0.72)$ have the same $v=\frac12$, so the rows of their items $z$ end at the same rank.
The argument of \cref{sec:d-outline} needs these ranks to be spread out.
We therefore replace $v=\frac12$ by $\frac12+\sigma\,(s-\frac12)/0.22$ for these pairs and rescale their density so that~\eqref{eq:d-supply} still holds.
This changes $K$, the frontier, and $R$ by $O(\sigma)$.

\paragraph{The schedule.}
In the idealized model the test of a pair, the service of its partner, and the arrival of the frontier at $a$ all happen at time $s$.
In a finite instance each of the three has a random error, and their order matters, so we separate them by the guard.
For a pair of type $(u,p,v,s)$ the plan is the following: the test of $a$ reads at time $s-2d$ and is complete at time $s-d$; the sweep reaches $b$ at time $s$; the frontier reaches $a$ at time $s+d$.
If the pair has an early buyer, its test is complete at time $u$, and the frontier reaches $a'$ at time $u+d$.
The second group of buyers on the list of $h$ ends at the rank that the frontier passes at time $p+d$, and the row of $z$ at the rank that it passes at time $v+d$.
Pairs whose labels or early times are too close to $0$ for a test to fit are left untested.

The guard changes the probabilities~\eqref{eq:d-probs} by $O(d)$.
For instance, for a pair without an early buyer and without an ordinary window, the partner is not blocked exactly if $h$ arrives after the test has read and $z$ has not filled $a$ before, so $\pi_w=(1-s)\,\nu$ becomes $(1-s+2d)\,(1-(s-v-3d)^+)$.
We recompute the three probabilities of every type in this way, from the case analysis of \cref{sec:d-pair} with the planned times, and multiply the density of every type by the ratio of the old and the new value of $\pi_w$, which is $1+O(d)$.
Then the supply $w$, the tail, and the edges between tail items and partners are exactly those of the profile.
The \emph{designed path} $X$ is the solution of the frontier equation~\eqref{eq:d-frontier} with the planned times and the new probabilities; it differs from $x$ by $O(d+\sigma)$.
By \cref{prop:d-profile}\,\ref{it:d-b} the designed path satisfies the placement condition~\eqref{eq:d-placement} with positive slack, and $X(T+2d)<1-q$, for all sufficiently small $d$ and $\sigma$.

\paragraph{The graph.}
The labels of the pairs are the quantiles of the rescaled profile, one pair for every $1/N$ of its mass.
The final buyer of a pair is the native buyer of rank $N\,X(s+d)$, its early buyer the one of rank $N\,X(u+d)$, the list of $h$ and the row of $z$ end at the ranks $N\,X(p+d)$ and $N\,X(v+d)$, and all of these are rounded to integers in such a way that designated buyers are distinct, which the slack in the placement condition permits.
Every pair gets its tests, with failure probability $\eta$ and with windows that are short compared with $d$.
All ranks, edges, and weights are fixed before the random order is drawn.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll@{}}
\toprule
edge & weight\\
\midrule
native item (including $z$) $\to$ native buyer of rank $j$ & $1+\eps\,(2-j/N)$\\
tail item $\to$ the partner of the pair with the $i$th smallest label & $1+\eps\,\bigl(5-i/(m+1)\bigr)$\\
tail item $\to$ its reserve & $1+\eps/2$\\
$h\to$ its early buyer $a'$ & $1+7\eps$\\
$h\to$ native buyer of rank $j\le N\,X(p+d)$ & $1+\eps\,(6-j/N)$\\
$h\to$ its final buyer $a$ & $1+4\eps$\\
$h\to$ other native buyer of rank $j$ below $a$ & $1+\eps\,(2-j/N)$\\
$h\to$ its partner $b$ & $1$\\
\midrule
the level $J$ of a blocked partner & $8\eps$\\
all bids of probes, and the levels $2c_1$ and $2c_2$ & less than $\eps/\bigl(10\,(N+m+1)\bigr)$\\
\bottomrule
\end{tabular}
\caption{Weights that implement the preferences; $m$ is the number of pairs. All heavy weights are within $7\eps$ of $1$, and all light weights are at most $16\,\eps$.}
\label{tab:d-weights}
\end{table}

\paragraph{Weights.}
All heavy weights are close to $1$, and the preferences are encoded in corrections of order $\eps$; see \cref{tab:d-weights}.
A buyer that is not full holds light marks only, which are smaller than the differences between any two distinct heavy weights of an item, with one exception: a blocked partner is at level $8\eps$.
One checks the following directly.
An item that has a neighbor that is not full is assigned to such a neighbor, since its gain at a full buyer is at most $6\eps$.
A native item chooses the smallest rank.
A tail item chooses an unblocked partner with the smallest label if there is one, with a gain above $1+4\eps$; otherwise the frontier buyer, with a gain between $1+\eps/2$ and $1+2\eps$; otherwise its reserve, with gain $1+\eps/2$; and never a blocked partner, where its gain would be at most $1-3\eps$.
The heavy item of a pair follows the list of \cref{sec:d-pair}, and it fills its partner, blocked or not, when nothing else is left.
The early buyer needs no separate mechanism to make $h$ switch to its other neighbors at time $u$: once the frontier has reached $a'$, this buyer is full.
All of these comparisons are strict.
Ties can occur only between two buyers that are already full, or between interchangeable buyers, such as the empty buyers of one pool.
However such a tie is broken, the same native buyers, partners, and reserves are full afterwards; this is why the result holds for every tie-breaking rule.

The value of the optimum is at least $N+m$, since every native item can be matched to its own buyer and every heavy item to its partner.
The value of \Greedy{} is at most $1+7\eps$ times the number of full native buyers, full partners, and full reserves, plus the total weight of the light edges.
The latter is at most $16\,\eps$ times the number of light items, which is $m$ times the size of a gadget, and this size depends only on $\eta$ and $d$.
So for small $\eps$ the ratio of \Greedy{} is governed by the number of buyers that it fills.

\subsection{Why finite instances attain the limit: an outline}\label{sec:d-outline}

\begin{theorem}[Realization]\label{thm:d-real}
For every $\vartheta>0$ there is a finite edge-weighted bipartite graph, all of whose positive weights are within $\vartheta$ of $0$ or of $1$, on which the ratio $\E[\ALG]/\OPT$ of \Greedy{} in the random-order model is at most $R(\mu^*)+\vartheta$, whatever its tie-breaking rule.
\end{theorem}

\Cref{thm:greedy-strong} follows from \cref{thm:d-real} and \cref{prop:d-profile}.
The graphs are those of \cref{sec:d-graph}, with $N\to\infty$ first, then $\eta\to0$, then $d\to0$, and then $\sigma\to0$, and with $\eps$ sufficiently small in terms of the other parameters.
We do not give a complete proof of \cref{thm:d-real} in this version of the paper.
In the remainder of this section we explain what has to be shown and outline the argument.
Its tools are those of \cref{app:greedy}, a law of large numbers that is uniform over monotone paths and the linearity of the triangle, but the structure is more involved.

\paragraph{The difficulty.}
In the instance of \cref{sec:greedy} the pairs were shielded by the gate, and what happened to a pair before the release depended on its own items only.
Here the windows of a pair begin and end when the frontier passes certain ranks, the tests decide which partners the sweep has to serve, the sweep decides which items the triangle loses, and those determine the frontier.
Every part of the process depends on every other part.
The argument does not order these dependencies.
It shows that each of them is Lipschitz in a suitable sense, and closes the circle with Gr\"onwall's inequality.

Let $Y(t)$ be the fraction of the native ranks that the frontier has passed by time $t$ in a run of \Greedy, and for $y\in[0,1]$ let $V_X(y)$ and $V_Y(y)$ be the times at which the designed and the realized frontier pass rank $yN$.

\begin{enumerate}[label=\arabic*.,leftmargin=*,itemsep=4pt,topsep=4pt]
\item \emph{Private stories.}
The gadgets of a pair are private.
By \cref{lem:d-test}, as long as the schedule is respected, i.e., as long as no item reaches the buyers of a pair before the planned time by more than a fraction of the guard, the tests of the pair fail with probability at most $2\eta$, on an event that depends only on the arrival times of the items of the pair and of its gadgets; this includes the event that $h$ or $z$ arrives during the short window of a test.
With high probability all but $O(\eta N)+o(N)$ pairs are \emph{good} in this sense.

\item \emph{Counting, uniformly over all frontiers.}
What a good pair does is determined by comparing the arrival times of $h$ and $z$ with each other, with the fixed times of its tests, and with the passage times of at most four ranks.
If the realized passage times $V_Y$ are replaced by a fixed nondecreasing function $V$, the number of pairs with a given behavior is a sum of independent indicators, and it concentrates.
By the grid argument in the proof of \cref{lem:counting}, it does so for all nondecreasing $V$ simultaneously, with an error of $o(N)$: a monotone curve meets only a vanishing fraction of the cells of a fine grid in the plane of ranks and arrival times.
Uniformity is what allows us to substitute $V_Y$, which depends on all arrivals.
The same holds for the numbers of native items and of tail items that arrive above a monotone path, as in \cref{lem:counting}.

\item \emph{One area, sliced in two ways.}
It remains to compare the counts for $V_Y$ with those for $V_X$.
They differ only in pairs that have an arrival time between the planned and the realized passage time of one of their ranks.
Since these ranks are spread over the native ranks with bounded density, which is the purpose of the smoothing, the number of such pairs up to time $t$ is at most a constant times $N$ times
\begin{equation}\label{eq:d-area}
  \int_0^1\Bigl|\min\{t,V_Y(y)\}-\min\{t,V_X(y)\}\Bigr|\,\dd y\;=\;\int_0^t\bigl|Y(r)-X(r)\bigr|\,\dd r .
\end{equation}
Both sides are the area between the two paths up to time $t$, sliced horizontally into errors of passage times and vertically into errors of position.
Consequently every count that involves a window is correct up to $N\,\Delta(t)$ pairs, where $\Delta(t)=O(\eta)+o(1)+C\int_0^t|Y-X|$.

\item \emph{The sweep.}
The partners that have to be served form a list that is known up to $N\,\Delta(t)$ entries.
For a fixed list, let $U(s)$ be the time at which the sweep passes label $s$.
Since the items that can serve label $r$ arrive at rate $w(r)\,N$, uniformly in the sense of step~2, we get $\int_0^sw\,\dd U=\int_0^sw(r)\,\dd r$ up to the error of the list, and since $w$ is monotone and bounded away from zero, $U(s)=s+O(\Delta)$.
The actual sweep is sandwiched between the sweeps for the lists in which the pairs that are not good are all served, or all skipped.
So the sweep passes label $s$ at time $s+O(\Delta)$, and by time $t$ it has used $N\,(\int_0^tw+O(\Delta(t)))$ tail items.

\item \emph{The frontier.}
Every rank that the frontier has passed was either filled by an item that came to the frontier, or was a designated buyer that was full before the frontier arrived.
The number of items that came to the frontier by time $t$ consists of the native items that arrived above the frontier, minus the tail items used by the sweep and the items $z$ that arrived in their private windows, plus the heavy items that acted as native items.
By steps 2--4, these numbers for the paths $X$ and $Y$ differ by at most $N\,(\int_0^t|Y-X|+O(\Delta(t)))$.
A designated buyer is not full before time $t$ if both items of its pair arrive after time $t$, which has probability at least $(1-t)^2$.
Hence the number of ranks passed minus the number of designated buyers among them that were full in advance increases with the position of the frontier at a rate of at least $(1-t)^2$ per rank, and a bound on the difference of the counts turns into a bound on the difference of the positions:
\[
  (1-t)^2\,\bigl|Y(t)-X(t)\bigr|\;\le\;C'\int_0^t|Y-X|+O(\eta)+o(1)\qquad\text{for }t\le T+2d .
\]
Since $T+2d<1$, Gr\"onwall's inequality gives $\sup_{t\le T+2d}|Y(t)-X(t)|=O(\eta)+o(1)$.
The speed of $X$ is bounded away from zero, so the passage times of the frontier are off by the same order, and so is the sweep by step~4.

\item \emph{A stopping argument.}
Steps 1--5 presuppose that the schedule is respected: every test is complete before the sweep reaches the partner, and the sweep reaches the partner before the frontier reaches the final buyer.
We stop the estimates at the first moment at which the sweep or the frontier deviates from the plan by more than $d/3$.
Up to that moment the schedule is respected, the estimates apply, and they show that the deviations are $O(\eta)+o(1)$.
Taking $\eta$ small compared with $d$, and then $N$ large, we conclude that with high probability the stopping moment never comes.
Moreover $Y(T+2d)<1-q$, so the tail stays ahead of the frontier during the sweep, as~\eqref{eq:d-tail} requires.

\item \emph{Conclusion.}
After time $T+2d$ no designated buyer is left, and the frontier follows $Y'=1-Y$ by \cref{lem:counting}.
With high probability, \Greedy{} therefore ends with $N\,(X(1)+O(\eta)+o(1))$ full native buyers, with the number of full partners predicted by the guarded versions of~\eqref{eq:d-probs} up to $O(\eta N)+o(N)$, and with the number of full reserves given by~\eqref{eq:d-reserve} for the path $X$, up to the same error.
As $d\to0$ and $\sigma\to0$, these numbers, divided by $N$, converge to the three terms in the numerator of~\eqref{eq:d-R}.
Since the value of \Greedy{} is $O(N)$ in every run, the bound also holds in expectation.
\end{enumerate}

A complete proof has to carry out these steps with explicit error terms, as we did for the simpler instance in \cref{app:greedy}.
In particular, it has to make precise the notion of a good pair in step~1 for the two kinds of tests, the comparison of the sweep with the two extreme lists in step~4, and the stopping argument in step~6.

\end{document}